\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\setlist{leftmargin=*,itemsep=2pt}
\title{\bfseries\color{ink}The Arithmetic of Exact Attainment in Index Coding\\[5pt]\large Which block lengths attain the optimal rate?}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={The Arithmetic of Exact Attainment in Index Coding},pdfsubject={Eventual divisors across characteristics and exact widths over finite local rings}}
\begin{document}
\maketitle
\begin{abstract}
The same graph can have a fixed optimal linear broadcast rate over all fields but different attaining block lengths in different characteristics. We classify the gcd of the attaining widths, which determines all sufficiently large successes. At rate three a function $D$ on zero and the primes occurs exactly when the pairs $(p,j)$ with $p$ prime, $j>0$ and $D(p)\mid j$ are computably enumerable and, if $D(0)>0$, all but finitely many $D(p)$ divide $D(0)$. The divisor zero means that no positive width attains the rate. One undirected graph with at most four interferers per receiver realizes the prescription over all fields and gives the same divisors for unrestricted codes over prime alphabets. For linear codes at any rational rate above two, the only further factor is the reduced denominator.

The construction allows a computation to report arbitrarily many candidate divisors. A second simulation converts the selected output into a dimension constraint while two consecutive dimension factors remove the cost of the computation from the gcd. When characteristic zero has no success, one can prescribe a computable lower bound on the ratio of first widths over each attaining prime field and its algebraic closure while keeping all divisors fixed. We also classify exact width monoids over finite lists of finite local rings for directed graphs. Even rings with identical additive groups, characteristics and residue fields can support independent prescriptions from any fixed finite menu of nonzero monoids.
\end{abstract}

\section{An arithmetic question at a fixed optimum}\label{main:intro}

Suppose that the infimum of broadcast length divided by message width is three. At width $100$ the sender might need $301$ letters. At width $101$ the sender might manage with $303$. A successful width can be repeated, and two successful widths can be added. Thus two consecutive successes force success at all sufficiently large widths. The obstruction to eventual success is a common divisor, unless there is no success at all.

Keep the graph fixed and vary the alphabet. Can all sufficiently large successful widths over the prime alphabet $p$ be precisely the multiples of $p$? Can they be the multiples of $p$ when a specified computation never halts, and all sufficiently large integers when it does halt? Can the set of primes at which the computation halts be undecidable even if every prime admits an optimal finite code? All three answers are yes.

A finite graph $G$ has one independent message per vertex. Receiver $i$ knows the words at its out-neighbors, wants its own word, and lacks the other words indexed by $J_i$. We call these other messages its \emph{interferers}. For undirected $G$ the graph of interference is its simple complement. A width-$t$ word consists of $t$ letters. A single broadcast of length $l$ must allow every receiver to recover the demanded word for every assignment of the messages. Throughout, the rate is the cost $l/t$, so smaller is better. The optimum is an infimum over positive widths.

Write $L_F(G,t)$ for the minimum length with linear encoding over a field $F$ and $\ell_q(G,t)$ for the minimum length with arbitrary encoding and decoding over an alphabet of cardinality $q\ge2$. Let
\[
 W_F(G,r)=\{0\}\cup\{t\ge1:rt\in\mathbb Z,\ L_F(G,t)\le rt\}
\]
and define $W^{\rm all}_q(G,r)$ by replacing $L_F$ by $\ell_q$. At a known optimum $r$ the inequality is equality. Elsewhere the notation describes feasibility at a prescribed budget. We write $\delta(W)=\gcd W$ with $\delta(\{0\})=0$. Then $t\in W$ for all sufficiently large positive multiples of $\delta(W)$ and no other positive $t$ can occur. We use $0\mid0$, and $0\nmid j$ for $j>0$.

\subsection{The classification}

Let $\mathcal P$ be the set of primes and $\mathbb N_0$ the nonnegative integers. Call $D:\{0\}\cup\mathcal P\to\mathbb N_0$ admissible when
\begin{enumerate}[label=\textup{(\roman*)}]
\item the single set $\{(p,j):p\in\mathcal P,\ j\ge1,\ D(p)\mid j\}$ is computably enumerable,
\item if $D(0)>0$, then $D(p)\mid D(0)$ for all but finitely many primes $p$.
\end{enumerate}
An enumeration may run forever, repeat a report or produce no report at a prime. The uniformity in (i) matters when the values are unbounded.

\begin{mainthm}[Simultaneous attainment at three]\label{main:a}
Precisely the admissible functions occur as
\[
 \delta(W_F(G,3))=D(\operatorname{char} F)
\]
for a single finite undirected graph of limiting linear rate three over every field. One can require at most four interferers per receiver and a triangle of interference through every vertex. The same graph has unrestricted rate three for every alphabet and
\[
 \delta(W^{\rm all}_p(G,3))=D(p)
 \quad\text{for every prime }p.
\]
\end{mainthm}

The restriction to characteristic profiles is part of the question. Fields of the same characteristic can have different divisors on other graphs. We will give explicit examples. On the realizing graph the two sets of prime-alphabet widths agree outside a finite set at each prime. The exceptional widths need not have a uniform bound in the prime.

\begin{mainthm}[The denominator law]\label{main:b}
Fix a rational number $r>2$ with reduced denominator $b$. Among finite undirected graphs with limiting linear rate $r$ over every field, the possible functions of characteristic giving the eventual divisors at $r$ are exactly $bD$ for admissible $D$. The realizing graphs can also have unrestricted limiting rate $r$.
\end{mainthm}

Here the unrestricted conclusion concerns the infimum. The transformation used to prove Theorem~\ref{main:b} at nonintegral $r$ recovers linear codes at equality from a family of subspaces. We do not infer a corresponding extraction of arbitrary nonlinear codes.

\begin{mainthm}[Finite lists of coefficient rings]\label{main:c}
Let $R_1,\ldots,R_l$ be nonzero finite commutative local rings with identity. Let $W_i$ be additive submonoids of $\mathbb N_0$. A single directed instance has precisely the respective $W_i$ as widths feasible at length three times the width, with linear encoding and decoding over each $R_i$, if and only if
\[
  sW_i\subseteq W_j\quad\text{whenever a unital map of rings }
  R_i\longrightarrow M_s(R_j)\text{ exists},\quad s\ge1 .
\]
An undirected instance with at most four interferers per receiver realizes the same monoids up to finitely many omissions per ring.
\end{mainthm}

This time the classification for directed graphs is exact down to width one. Finiteness of the list lets us present all needed coefficient rings at once. Locality ensures that the images of matrix idempotents have well-defined free ranks.

\subsection{What the divisor records}

The three monoids $6\mathbb N_0,\langle 6,10\rangle,\langle 6,10,15\rangle$ have the same first positive width and respective divisors $6,2,1$. On the other hand, $\langle6,10\rangle$ and $2\mathbb N_0$ have the same divisor and disagree at small widths. A theorem about the divisor cannot decide whether a particular short broadcast exists.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.345cm,y=.72cm]
\foreach \i in {0,...,30}{
 \foreach \j in {0,1,2}{\fill[black!17] (\i,\j) circle (1.3pt);}
}
\foreach \i in {0,6,...,30}{\fill[ink] (\i,2) circle(2.3pt);}
\foreach \i in {0,6,10,12,16,18,20,22,24,26,28,30}{\fill[sea] (\i,1) circle(2.3pt);}
\foreach \i in {0,6,10,12,15,16,18,20,21,22,24,25,26,27,28,30}{\fill[ink] (\i,0) circle(2.3pt);}
\foreach \i in {0,5,...,30}{\node[below,font=\small] at (\i,-.18){$\i$};}
\node[left] at (-.5,2){$6$};
\node[left] at (-.5,1){$6,10$};
\node[left] at (-.5,0){$6,10,15$};
\end{tikzpicture}
\caption{The row labels give generators. A dark dot indicates membership. The last row misses $29$ but contains every integer from $30$ on.}
\end{figure}

Put $D(0)=0$ and choose any computably enumerable set $S$ of primes. At each prime $p$ let the first candidate be $p$. If $p$ enters $S$, offer the further candidate $1$. Enumerating the multiples of the candidates gives condition (i), with
\[
 D(p)=\begin{cases}1&p\in S,\\p&p\notin S.\end{cases}
\]
Every prime is admitted. When $S$ is undecidable, computing the eventual divisor is impossible, and the values on the complement of $S$ are unbounded. No common positive width can succeed at every prime. A characteristic-zero success is impossible by condition (ii).

\subsection{How the proof works}

The computation can take much longer than the number it reports. A simulation in which a report $j$ after time $T$ merely produces dimension $2^{T+1}j$ would impose a large spurious power of two. First we force every simple constituent carrying this report to have dimension divisible by $j$. Then we supply models with two different dimension factors whose gcd is one. We do so separately for each report, without ever testing that the report was the last one.

The next difficulty is loss of divisibility under a change of alphabet. A reduction to prime fields need not preserve widths over larger fields. The converse for linear codes will retain the original field. In the other direction, when an extension is needed to put a code on an undirected graph, two consecutive extension degrees suffice to recover the divisor.

Theorem~\ref{main:a} follows from Theorems~\ref{clk:main} and~\ref{cod:main} and the necessity argument below. Theorem~\ref{rat:class} proves Theorem~\ref{main:b}. Section~\ref{main:local} proves Theorem~\ref{main:c}. The arguments for the arithmetic hierarchy in Section~\ref{main:logic} require only the effective form with $D(0)=0$.

\subsection{Following a single report}

Fix a prime and suppose that a computation offers $6$ and $10$, with no other offers. Let their accepting runs halt at $T_6$ and $T_{10}$. At a prime field the construction supplies, for $j=6,10$, the four dimensions
\[
 j a_j m,\quad j a_j(m+1),\quad
 j(a_j+1)m,\quad j(a_j+1)(m+1),
 \qquad a_j=2^{T_j+1},
\]
for any sufficiently large $m$. Their gcd is $j$, regardless of the two time costs. Every solution has dimension a sum of multiples of the reports. Thus the gcd is exactly two, even if there is no two-dimensional solution. A later offer of $15$ changes the gcd to one. Even a very late offer changes the set of successful widths at infinitely many integers.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
 stage/.style={draw=ink!80,fill=ink!3,rounded corners=2pt,
 align=center,text width=5.55cm,minimum height=13mm,inner sep=3pt},
 flow/.style={->,thick,sea}]
\node[stage] (a) at (0,0) {Accept a report $j$\\at halt time $T$};
\node[stage] (b) at (7,0) {Two runs with the same clock\\force multiplicity $jm'$};
\node[stage] (c) at (7,-2.1) {Dimensions from the two options\\$2^{T+1}jm'$ and $(2^{T+1}+1)jm'$};
\node[stage] (d) at (0,-2.1) {Admit consecutive values of $m'$\\to leave gcd $j$};
\node[stage] (e) at (0,-4.2) {Combine all reports at $p$\\by direct sums};
\node[stage] (f) at (7,-4.2) {Symmetric graph at rate three\\with divisor $D(p)$};
\draw[flow] (a)--(b);
\draw[flow] (b)--(c);
\draw[flow] (c)--(d);
\draw[flow] (d)--(e);
\draw[flow] (e)--(f);
\end{tikzpicture}
\caption{The positive-characteristic part of the construction. The two options remove the halt-time factor. The symmetric graph may omit small widths even when it preserves the gcd.}
\end{figure}

Further applications appear in Sections~\ref{main:delay}, \ref{main:logic} and~\ref{net:section}.

\clearpage
\tableofcontents

\section{Prior results and the scope of the classification}

\subsection{From a rate to the widths giving that rate}

For scalar linear broadcasts the fitting matrix of Bar-Yossef, Birk, Jayram and Kol \cite{BY} reduces the coding problem to minimizing rank. For blocks, the analogous quantity on an undirected graph, divided by the block size and minimized by taking an infimum, is the fractional Haemers bound in the formulation of Bukh and Cox \cite{Bukh}. We use the convention that missing edges prescribe zero blocks. Reversing the graph convention replaces the graph by its complement in this description.

The distinction between using a block once and repeating many independent instances appears in the broadcast problems of Alon et al.\ \cite{Alon}. Small-instance exact results, for example those of Ong \cite{Ong}, and the linear programming bounds of Blasiak, Kleinberg and Lubetzky \cite{BKL} address related questions about achievable lengths. Lubetzky and Stav \cite{LS} show why results for linear encoders should be separated from unrestricted conclusions. The common graphs in Theorem~\ref{main:a} have a special property in this respect. Equality forces algebraic structure on a fiber even when nobody has required linearity of the broadcast.

The linear language used here also belongs to the interference alignment approach of Maleki, Cadambe and Jafar \cite{MCJ} and Jafar \cite{Jafar}. One convention in this literature measures a symmetric rate as the number of message letters per broadcast letter. In that convention our rate three is $1/3$ as in \cite{KL}. The change of units matters when discussing a threshold or a denominator.

\subsection{Network coding, representation dimensions and fields}

The correspondence between linear network codes and systems of polynomial equations was developed by Dougherty, Freiling and Zeger \cite{DFZ}. Relations between networks, index codes and matroidal representations are developed in \cite{ERS,Effros}. Here the variables in a polynomial system take matrix values, and their order in a product is part of the input. A substitution of commuting scalars for the matrices would discard the dimensions to be controlled.

Field dependence has several forms. Characteristic-dependent rank inequalities give network bounds \cite{DFZrank}. Das and Rai investigate fractional solvability at specified dimensions, the realization of finite and cofinite characteristic sets, and changes of the characteristic set with the message dimension \cite{DRfirst,DRfrac,DRdim}. Prescribing $D(p)$ specifies which lengths work \emph{eventually} at each prime. It allows infinitely many distinct divisors.

Representability problems for matroids provide close parallels. Matrix versions of incidence constructions appear in work of K\"uhne, Pendavingh and Yashfe \cite{KPY}. Undecidability phenomena occur for subspace arrangements \cite{KYa}, and the difference between exact and approximate representability is substantial \cite{KY,GanzM}. The stability of matrix equations in normalized rank is studied in \cite{Bauer}. Our argument for a common limiting cost uses an explicit bounded error in length. It makes no general assertion that approximate representations can be perturbed to exact ones.

The comparison of alphabets via modules in Connelly and Zeger \cite{CZone,CZtwo,RATCZ} is especially relevant to Theorem~\ref{main:c}. A matrix representation of one ring over another transports a solution in one direction. The converse for a finite list here is simultaneous realization of \emph{every} collection of monoids respecting these transports. For example, multiplying a width by an extension degree on restriction of scalars is an actual constraint on the monoids, even when it disappears in the normalized rate.

\subsection{Exact overlap with the attainment results}

Li \cite{Li} establishes undecidability for network coding and related information problems. Yashfe \cite{Yash} studies recognition in the closure of the entropic cone. Here a rate is supplied in advance and, on the graphs used in our complexity reductions, is guaranteed to be the optimum. To compare two graphs we ask about their tails of successful lengths. This is a different test from deciding a limiting inequality.

We give more precise comparisons with the constructions used below.
\begin{enumerate}
\item In \cite{GanzG}, attaining widths over a fixed field can be arbitrary additive submonoids. The same work treats the one-symbol penalty, characteristic sets and the complexity of attainment over all finite fields. The construction of \cite{GanzF} controls prime supports for unrestricted broadcast at four and for linear broadcast at three, using an abelian group recovered from a fiber. Prescribing a support determines where a divisor is nonzero.
\item Nunley \cite[Theorems~1--2]{NunP} attains arbitrary enumerable prime supports at three with unrestricted codes. Examples in that work prescribe a progression from a stopping time or keep the first width fixed and make the period undecidable. In particular, undecidable periods alone are already known.
\item Nunley's Theorem~3 in \cite{NunP} fixes a common positive first width $a$. It gives the criterion $D(p)\mid a$ for all $p$, together with enumerability for each test $D(p)\mid j$. The finitely many divisors of $a$ permit a finite list of tests. His Theorems~4 and~5 give symmetric versions and classify support in all characteristics including zero. We use his symmetric construction. Our question allows first widths to vary without a bound and includes characteristics where there is no success. A test for each fixed $j$ without a uniform procedure can now fail to suffice.
\item The threshold result of \cite{NunT} concerns deciding an optimal rate comparison. Its transformation above two provides the anchors used here. We track equality at each individual width in the reverse direction, including over rings with nilpotents. The proof of the general nonlinear limiting lower bound uses the same demand inequalities as the linear proof.
\item The network length sets in \cite{NunN} arise from three saturated cuts. In particular a prescribed finite part of a length set, or a complexity result for length sets encoded by finite formulas, has different quantifiers from equality of eventual divisors over all primes.
\end{enumerate}

\begin{example}[Uniformity cannot be dropped]
Take a set $A$ of primes that is not computably enumerable, put $D(0)=0$, and put $D(p)=p$ on $A$ and $p^2$ elsewhere. For any fixed $j>0$ only the finitely many prime factors of $j$ can satisfy $D(p)\mid j$. Each separate set is decidable. Yet the slice $j=p$ of the relation of pairs is exactly $A$. This function cannot arise even from a directed graph over prime fields.
\end{example}

\section{Widths, certificates and the boundary at two}

\subsection{The elementary arithmetic of a width set}

We include the elementary monoid arguments because they distinguish existence of a period from any effective bound on the beginning of periodic behavior. For the numerical semigroup background see \cite{Ros}.

\begin{lemma}\label{main:gcd}
An additive submonoid $W$ of $\mathbb N_0$ is finitely generated and differs from $\delta(W)\mathbb N_0$ by finitely many omissions. For $j>0$, the relation $\delta(W)\mid j$ holds precisely when a finite nonempty list of positive members of $W$ has gcd dividing $j$.
\end{lemma}
\begin{proof}
For $W=\{0\}$ both statements follow by convention. Otherwise take one positive element and successively take gcds with elements outside the multiples of the current gcd, whenever this is possible. Strict decrease must stop. The final value divides every member and is a gcd of a finite list, proving the certificate claim.

Divide by that final value. Choose a positive member $m$ of the resulting monoid. The residues attained modulo $m$ are closed under addition and contain zero. They are a subgroup since the ambient group is finite. They generate the entire cyclic group by the gcd condition. In each residue take its least representative in the monoid. Every larger integer in the same class is obtained by adding copies of $m$. This also gives the promised finite generating set.
\end{proof}

For an actual code, juxtaposing the words, applying the two encoders separately and concatenating the broadcasts proves addition. In the linear setting the same operation is a direct sum with a reordering of coordinates. If $W$ has positive gcd, the least positive shift preserving its tail is that gcd. If $W=\{0\}$, the least positive shift is one while our divisor is zero. Keeping zero as a distinct value is necessary for Theorem~\ref{main:a}.

\subsection{Linear fits and specialization}

A linear broadcast has the form $\sum_i E_i x_i$ with $E_i:F^t\to F^l$. A decoder can subtract the known terms. It must distinguish $x_i$ for all values of the unknown words. This requires $E_i$ to be injective with image disjoint from $\sum_{j\in J_i}\operatorname{im}E_j$. Otherwise a nonzero change in $x_i$ can be concealed by changing the other unknown words. Conversely under these conditions a linear map on the sum sending $E_i x$ to $x$ and killing the interfering images is well-defined. Extend it by any complement to a decoder $D_i$. Thus linear encoding permits arbitrary decoding without any gain in length over a \emph{fit}
\begin{equation}\label{main:fit}
 D_i E_i=I_t,\qquad D_i E_j=0\quad (j\in J_i).
\end{equation}
Over rings we use \eqref{main:fit} as the definition, with both maps linear. We do not assume splittings of arbitrary submodules there.

Stacking the $D_i$ and juxtaposing the $E_j$ gives a block matrix of rank at most $l$ with the specified identity and zero blocks. Conversely a rank factorization over a field gives the fit. In particular, this identifies the linear optimum with the fractional Haemers bound under the convention above.

\begin{proposition}\label{main:necessary}
For any directed or undirected graph and $r=a/b>0$ in lowest terms, put
\[
 D(0)=\delta(W_{\mathbb Q}(G,r))/b,\qquad
 D(p)=\delta(W_{\mathbb F_p}(G,r))/b .
\]
Then $D$ is admissible, whether or not $r$ is optimal.
\end{proposition}
\begin{proof}
Every width is a multiple of $b$. For each $p,s$ we can check the finite list of all matrices in \eqref{main:fit} for width $bs$ and length $as$ over $\mathbb F_p$. Interleaving these tests on all primes and all finite lists of positive $s$ gives an enumeration of the divisibility relation by Lemma~\ref{main:gcd}.

If $D(0)>0$, choose a finite list of rational fits whose scaled widths have gcd $D(0)$. Reduce the entries of these finitely many fits modulo any prime avoiding all their denominators. Identity and zero blocks survive. Thus $D(p)$ divides every scaled width in the list and hence divides $D(0)$.
\end{proof}

The necessity proof only inspects prime fields and the rationals. To realize the profile on \emph{all} fields we must also exclude smaller divisors appearing upon field extension. Two elementary rules explain the issue. For a finite extension $K/F$ of degree $s$,
\[
 W_F(G,r)\subseteq W_K(G,r),\qquad sW_K(G,r)\subseteq W_F(G,r).
\]
The second inclusion uses the matrices of multiplication in an $F$-basis of $K$. As a result the ratio of nonzero divisors $\delta(W_F)/\delta(W_K)$ divides $s$. Knowing that some width succeeds over both fields gives no such control on its own.

\subsection{Why two is an endpoint}

For undirected graphs the sharp change at two has a short proof using the alignment principle \cite{BKL,MCJ,NunT}. We record a quantitative version to explain why a limiting rate of two leaves no room for the arithmetic in Theorem~\ref{main:b}.

\begin{proposition}\label{main:endpoint}
If the interference graph contains an odd cycle of length $2k+1$, every linear broadcast over every field and every unrestricted finite-alphabet broadcast has rate at least $2+1/k$. If the interference graph is bipartite with at least one edge, every positive width attains rate two in both models.
\end{proposition}
\begin{proof}
For a length-$l$ broadcast at width $t$, let $h(A)$ be the dimension of the sum of the encoding images on vertices $A$, divided by $t$. In the unrestricted case take independent uniform messages and use the entropy of the broadcast conditioned on all messages outside $A$, divided by $t\log q$. In either case $h$ is monotone, submodular, zero on the empty set, and bounded by $l/t$. For entropy, write the conditional entropy as the joint entropy with the complementary messages minus the modular entropy of those messages. Submodularity follows by taking complements. For $A\subseteq J_i$,
\[
 h(A\cup\{i\})=h(A)+1
\]
by decoding after providing the additional messages, or by disjointness of the linear images. In particular singletons have value one.

Two neighbors $x,z$ of $y$ in the interference graph satisfy $h(\{x,z\})\le l/t-1$. Write $d(x,z)=h(\{x,z\})-1$. Submodularity on two intersecting pairs and monotonicity imply the triangle inequality for $d$. Adjacent vertices have distance one. Moving by steps of two around an odd cycle reaches a neighbor in $k$ steps. Consequently $1\le k(l/t-2)$.

In a bipartition each part consists of mutually informed receivers. Broadcast one sum per part, using a cyclic group on the letters for the unrestricted version. An edge forces rate at least two by fixing all other words and recovering both unknowns.
\end{proof}

A nonempty graph without interference requires just one word. Hence for undirected graphs every attainable limiting optimum at most two is attained already at width one. The discontinuity in arithmetic occurs even when the rational number above two is chosen arbitrarily close to two.

\section{Which dimension divisors occur for matrix equations?}\label{clk:sec}

Consider the unital associative algebra
\[
 {\cal A}=\mathbb Z\langle X_1,\ldots,X_k\rangle/
              (f_1,\ldots,f_h)
\]
for a finite list $\mathcal E$ of noncommutative integral polynomial
equations $f_i=0$. We use left modules and compose operators from right
to left. Put
\[
 {\cal M}_F(\mathcal E)=\{0\}\cup
 \{n\ge1:\text{the equations hold for some }X_i\in M_n(F)\}.
\]
In size $n$ the unit must be $I_n$. Direct sums make this an additive
monoid. The gcd detects the subgroup of $\mathbb Z$ generated by
dimensions of finite-dimensional unital representations over $F$.
The monoid can change on extension of scalars even if the subgroup
stays fixed.

\begin{theorem}\label{clk:main}
Let $D$ take nonnegative integer values on zero and the rational primes.
There is a finite system $\mathcal E$ with
\[
 \gcd{\cal M}_F(\mathcal E)=D(\operatorname{char}F)
 \qquad\text{for every field }F
\]
if and only if the following conditions hold.
\begin{enumerate}
\item The set $\{(p,j): p\text{ prime},\ j\ge1,\ D(p)\mid j\}$
is computably enumerable.
\item If $D(0)>0$, then $D(p)\mid D(0)$ for all but finitely many primes.
\end{enumerate}
Here $\gcd\{0\}=0$ and zero divides no positive integer.
The system can be constructed effectively from an enumerator, the
integer $D(0)$, and, when this integer is positive, a finite set of
primes containing all exceptions in the second condition. One may
arrange that in characteristic zero the entire monoid is
$D(0)\mathbb Z_{\ge0}$. In each characteristic $p>0$ with $D(p)>0$,
all sufficiently large multiples of $D(p)$ are realized already over
$\mathbb F_p$.
\end{theorem}

\begin{proof}[Necessity]
Over $\mathbb F_p$ one can test each dimension by finite search.
For each prime, maintain the running gcd of the successful dimensions
found, starting at zero. Whenever it is positive, enumerate all its
positive multiples, dovetailing over primes and search stages. Every
reported integer is divisible by the final gcd. Conversely, if there
is a positive successful dimension then the running gcd eventually
stabilizes at the final gcd, since a strictly decreasing chain of
positive integers is finite.

If $D(0)>0$, take finitely many rational models with dimensions
of gcd $D(0)$. Such a finite list exists by the same stabilization
argument. Reduce their entries modulo any prime avoiding their
denominators. These are unital models over the prime field, so $D(p)$
divides every dimension in the list. This proves the second condition.
\end{proof}

\subsection{Why a single stopping time does not suffice}

The necessity argument suggests a difficulty in the converse.
An enumerator need never announce that it has finished revising a
gcd. Even when a first positive value is known, later reports can
reduce the gcd at times that depend on further computations. For
example, reporting $6$ at every prime and $10$ only when a given
test terminates gives a choice between $6$ and $2$. First success
does not distinguish them. The situation becomes more complicated
when the initial value itself varies without bound.

We allow a different stopping choice in each simple constituent of
a representation. Within that constituent the choice will be shared
by two copies of a simulation, one acting on a subspace of the other.
A marked subspace records the numerical value printed at the chosen
stop. The resulting dimension contains that value as a factor. We
then remove all unwanted common factors contributed by the time
taken to print it.

The construction uses the characteristic test, multiplicative register
encoding and paired maps in \cite[Sections 9--10]{GanzF}, and the
sharp dimension count and nested simulations of
\cite[Lemmas 15 and 17 and Section 8]{NunP}. We give the equations
and their verification because we need compatibility of the choice
of report under compression, and divisibility over fields that need
not be finite. In particular we will compute the full dimension
monoid of the construction before passing to its gcd.

\subsection{A program that can accept any report}\label{clk:program}

We first allow an arbitrary computably enumerable relation
$\mathcal R$ on pairs $(p,j)$ of a prime and a positive integer.
For the theorem we shall take the relation of the first condition.
Our program has finitely many states and finitely many registers
holding nonnegative integers. It starts in state $s_0$ with all
registers zero at time zero. At a step from time $t$ to time $t+1$
it can inspect the following data.
\begin{itemize}
\item It sees all equalities among the current register values and
the constant zero.
\item It sees whether $(t+1)1_F=0$. This test is always false in
characteristic zero.
\end{itemize}
The new value of each register is a copy of a current register or of
zero, optionally incremented by one. Copies are simultaneous. Thus
every register value at time $t$ is in $[0,t]$. The finite control
specifies one next state and one update for each table of answers,
apart from a designated report state $s_{\rm rep}$ where it offers a
choice of two instructions. There is one halt state $s_{\rm h}$.

\begin{lemma}\label{clk:programmable}
A program of this kind can be constructed effectively with the
following properties.
\begin{enumerate}
\item In characteristic zero it never halts. In characteristic $p$
the run that always continues visits $s_{\rm rep}$ with exactly the
values $j$ such that $(p,j)\in\mathcal R$, allowing repetition.
\item Accepting a report of $j$ causes a visit to a distinguished state
$s_{\rm out}$ exactly $j$ times in the entire run, followed by a halt.
Every halt occurs in this way, at a time $T\ge p$.
\end{enumerate}
\end{lemma}

\begin{proof}
Increment a register at every step until the first true answer to the
characteristic test. At that update the register becomes $p$ and the
program leaves this initial loop. Preserve the value $p$ henceforth.
There is no exit in characteristic zero.

For the rest of the program we explain why a finite register list
and these instructions suffice. There is a primitive recursive test
$R(p,j,z)$ whose existential quantification over $z$ gives the report
relation. For example, $z$ can encode a finite accepting computation
of the procedure waiting for the enumerator to print $(p,j)$.
This is the usual normal form for computably enumerable predicates
\cite{CLKrecursive}. Its test uses bounded verification of the
initial configuration, successive transitions and final condition.
The effective construction of the test only requires the description
of the enumerator.

Zero, projections and successor have immediate register implementations
that preserve their inputs. Composition uses distinct temporary
registers and copies results before the final call. For primitive
recursion at a given argument $b$, initialize an accumulator at
the base value and a counter at zero. Until the counter equals $b$,
compute the step function using the counter and the accumulator,
copy the result to the accumulator and increment the counter. Each
subroutine can start by resetting its temporary registers. Inlining
the finitely many subroutines in the recursive definition gives
finite control. Consequently we can loop over successive bounds $k$,
testing all $1\le j\le k$ and $0\le z\le k$ for $R(p,j,z)$.
For example a loop through $0,\ldots,k$ processes the current entry
and exits on equality with $k$. All other steps preserve its index.

On success enter $s_{\rm rep}$ with $j$ available. Continuing resumes
the loops. Accepting starts a counter at zero, visiting $s_{\rm out}$
once per increment until it reaches $j$, then entering $s_{\rm h}$.
Use distinct states for this final routine. Thus no earlier visit to
$s_{\rm out}$ contributes to the count. All runs leading to a halt
have performed the initial $p$ updates.
\end{proof}

Write $\mathcal H_p$ for the list of triples $(t_*,j,T)$ obtained by
accepting a report at time $t_*$ after continuing past every earlier
report, with output $j$ and halt time $T$. In particular $t_*<T$.
We use actual times in the chosen finite program, including its
control steps.

\subsection{Three operations on systems of equations}\label{clk:corners}

We record the conventions for passing between polynomial identities
and operations on subspaces. These apply over every field, including
in characteristic two.

\paragraph{Compression.}
For an idempotent $E$ impose $X=EXE$ on every private variable of
a system and replace its unit by $E$. In particular a constant integer
$k$ in a polynomial becomes $kE$. The equations then act on
$\operatorname{im}E$ and impose no extra condition on its complement.
A model on the image gives the displayed operators by extension by
zero on $\ker E$. If an ambient parameter $U$ commutes with $E$, its
compressed version is $EUE$. This convention permits dimension zero.

\paragraph{Identification.}
For idempotents $E,F'$ one may identify their images by adjoining
$X,Y$ with
\[
 X=F'XE,\quad Y=EYF',\quad YX=E,\quad XY=F'.
\]
Restriction gives inverse linear isomorphisms. Conversely such
isomorphisms can be extended by the projected formulas. The images
may intersect. If additional commutation with parameters is required,
these isomorphisms must intertwine their actions. Our constructions
will choose them linear over a common scalar extension.

\paragraph{Independent options.}
To add the dimension monoids of two systems, impose the first on
$E$ and the second on $I-E$, for a variable idempotent $E$. Use
disjoint lists of private operators. Restriction gives a decomposition
of the dimensions, and direct sum gives the reverse inclusion.
This operation adds the monoids even when one system has no positive
dimension. We will distinguish this operation from running a second
program \emph{inside} a first one, where its space contributes no
additional ambient dimension.

\begin{lemma}[Central parameters]\label{clk:central}
Suppose $U,V$ are variables commuting with every variable of a
finite polynomial system. In any finite-dimensional model over $F$,
the dimension is a sum of dimensions of models on which $U,V$ act as
scalars in finite extension fields of $F$. A model of dimension $n$
over such a field $K$ contributes $[K:F]n$ to that sum.
\end{lemma}

\begin{proof}
Take a composition series of the module for the unital $F$-algebra
generated by all the operators. The equations hold on each successive
quotient. On a simple quotient the commutative algebra generated by
$U,V$ over $F$ is a field. Indeed the kernel of any of its elements
is invariant, so a nonzero element acts injectively and hence
invertibly. Its inverse belongs to the same algebra by its minimal
polynomial. This field $K$ is finite-dimensional over $F$ and all
the operators are $K$-linear. The dimension formula follows by
additivity. No splitting of the composition series is needed.
\end{proof}

We must apply this lemma to the system \emph{including} every
identification and every compressed copy. A compressed space need
not be simple for the operators of the compressed system. The
important fact is that it inherits the same two scalars.

\section{A clock with a selectable report}\label{clk:clock}

Here we construct one system, denoted $\mathcal S$, with central
parameters $U,V$. In a constituent over a field $K$ where these act
as scalars $u,v$, the value $u$ will advance a multiplicative clock
and $v$ will select the time of acceptance. The order of $u$ must be
strictly greater than the halt time. We use the convention that an
element of infinite order satisfies every such lower bound.

\subsection{Equations for one run}

The following finite instructions stand for polynomial equations in
the unital algebra of operators. Use an inverse variable for $U$ and
require both inverse identities. Require $U,V$ to commute with all
operators, including auxiliary ones.

\paragraph{States and registers.}
Use an idempotent $Q$, and pairwise orthogonal idempotents $P_s$ for
the states, with $\sum_s P_s=I$ and $P_sQ=QP_s$. Put $E_s=P_sQ$.
Introduce a multiplicative clock $C$, additive time $A$, and
register variables $Z_1,\ldots,Z_k$. Put $Z_0=I$ for the constant
zero register. We may impose pairwise commutation within the list
\[
 Q,\quad (P_s)_s,\quad C,\quad A,\quad (Z_i)_{1\le i\le k}.
\]
There is no such commutation requirement on the forward maps.
The intended values on a time space are $u^t,t1_K,u^{r_i(t)}$ for
$C,A,Z_i$, where $r_i(t)$ is the ordinary integer in register $i$.

\paragraph{Initial space.}
Use two maps $J_0,J_1$ with auxiliary maps $R_0,R_1$ satisfying
\[
 R_0J_0+R_1J_1=I.
\]
For either $J=J_d$ require
\[
 E_{s_0}J=J,\qquad CJ=J,\qquad AJ=0,\qquad Z_iJ=J
 \quad(1\le i\le k).
\]
This encodes an injection into two copies of the initial space.

\paragraph{Transition labels.}
For each nonhalting state $s$ list the possible instructions $\lambda$
including their full test tables. At $s_{\rm rep}$ include both choices
for each table. Each instruction has a destination $s'$ and register
updates
\[
 r_i\longleftarrow r_{\sigma(i)}+\epsilon_i,\qquad
 0\le\sigma(i)\le k,\quad \epsilon_i\in\{0,1\}.
\]
The indices $\sigma(i)$ and bits $\epsilon_i$ are fixed by $\lambda$.
For each instruction use two maps $L_{\lambda,0},L_{\lambda,1}$.
With private auxiliary maps $R_{\lambda,d}$ require
\begin{equation}\label{clk:inj}
 \sum_{\lambda\text{ at }s}\sum_{d=0}^1
 R_{\lambda,d}L_{\lambda,d}=E_s
 \qquad(s\ne s_{\rm h}).
\end{equation}
For either $L=L_{\lambda,d}$ impose the support and transition identities
\begin{align}
 L&=E_{s'}LE_s, &
 CL&=ULC, & AL&=L(A+I),\label{clk:state}\\
 Z_iL&=U^{\epsilon_i}LZ_{\sigma(i)}
       &&(1\le i\le k).\label{clk:update}
\end{align}
We also require a private map $H_L$ with
\begin{equation}\label{clk:return}
                 L=H_L(C-I)L.
\end{equation}
This excludes a return to the initial clock value in the destination.

\paragraph{Tests.}
An assertion that a difference $\Delta$ vanishes is implemented by
$L\Delta=0$. An assertion that it does not vanish is implemented by
$L=H\Delta$ with a fresh variable $H$ for this map and this assertion.
Use the differences
\[
 Z_i-Z_{i'},\qquad A+I,\qquad C-V
\]
for register equalities, the characteristic test and the report choice,
respectively. The last difference is used only in the report state,
with equality for accepting and inequality for continuing.
For a vector $x$ on which $\Delta$ acts as a scalar, either incorrect
assertion forces $Lx=0$. In the inequality case this needs no
invertibility assumption on $\Delta$ away from $x$.

\paragraph{The spare space.}
Adjoin maps $Y,Y'$ with
\begin{equation}\label{clk:spare}
 Y=(I-Q)YE_{s_{\rm h}},\qquad
 Y'=E_{s_{\rm h}}Y'(I-Q),\qquad
 Y'Y=E_{s_{\rm h}}.
\end{equation}
These embed the halting space into $\ker Q$.

\paragraph{The mark.}
Finally use an idempotent $B=QBQ$ commuting with $P_s,C,A,Z_i$
for all states and registers. Impose
\begin{equation}\label{clk:marked}
 BE_{s_{\rm h}}=E_{s_{\rm h}},\qquad
 L_{\lambda,0}B=BL_{\lambda,0},\qquad L_{\lambda,1}B=0
\end{equation}
for every instruction. The output idempotent is $O=BE_{s_{\rm out}}$.
The equations use only coefficients in $\mathbb Z$ and finitely many
variables determined by the finite program. In particular no running
time, register value or printed integer is a parameter of the list of
equations.

\subsection{Every nonzero solution records a single accepted report}

\begin{lemma}\label{clk:run}
Suppose $\mathcal S$ has a model of dimension $n>0$ over $K$ with
$U=uI$ and $V=vI$. Then $K$ has positive characteristic $p$ and
there exists $(t_*,j,T)\in\mathcal H_p$ with $v=u^{t_*}$ and
$\operatorname{ord}(u)>T$. This run is determined by $K,u,v$.
For some positive integer $m$ one has
\begin{equation}\label{clk:record}
 n=2^{T+1}m,\qquad
 \dim\ker Q=m,\qquad
 \operatorname{rank}O=jm.
\end{equation}
Conversely, for any such triple and scalars satisfying these
conditions, there is a model for each $m\ge1$ over $K$.
\end{lemma}

\begin{proof}
Execute the program using the characteristic of $K$ and accepting
at a report exactly when $u^t=v$. Until halting, let $s(t)$ be the
state and $r_i(t)$ the ordinary register values, including $r_0(t)=0$.
Include the final configuration if it is reached. Define
\[
 W_t=\{x:E_{s(t)}x=x,\ Cx=u^t x,\ Ax=tx,\
                 Z_ix=u^{r_i(t)}x\ \text{for all }i\}.
\]
Write $n_t=\dim_K W_t$. The initial injection gives $n\le2n_0$.
Suppose that $W_t$ is nonzero, that the state is nonhalting and
that $t<\operatorname{ord}(u)$. Since $0\le r_i(t)\le t$,
two register powers agree precisely when the register values agree.
The additive clock implements the characteristic bit even beyond
time $p$. At a report the two choices are separated by $u^t-v$.
Consequently every instruction at $s(t)$ except the actual one has
both maps zero on $W_t$.

For the actual instruction \eqref{clk:state} and \eqref{clk:update}
give a map
\[
 \Phi_t: W_t\longrightarrow W_{t+1}\oplus W_{t+1},\qquad
 x\longmapsto (L_{\lambda,0}x,L_{\lambda,1}x).
\]
It is injective by \eqref{clk:inj}, so $0<n_t\le 2n_{t+1}$.
If $u^{t+1}=1$ then \eqref{clk:return} makes both components zero,
a contradiction. Induction therefore precludes reaching the order
of $u$ when finite. If the order is infinite and the run continues
forever, the $W_t$ are nonzero subspaces of distinct eigenspaces of
$C$. Their direct sum would have infinite dimension. Thus a halt
occurs at $T<\operatorname{ord}(u)$ in every case.
Lemma~\ref{clk:programmable} gives the assertion about $p$ and the
report. In particular characteristic zero is excluded directly.

All the $W_t$ for $0\le t\le T$ lie in $\operatorname{im}Q$ and
form a direct sum. By \eqref{clk:spare} the additional space $YW_T$
has dimension $n_T$ and lies in $\ker Q$. Hence
\begin{align*}
 n&\ge \sum_{t=0}^T n_t+n_T\\
  &=2n_0+\sum_{t=0}^{T-1}(2n_{t+1}-n_t)\\
  &\ge 2n_0\ge n .
\end{align*}
This is the dimension identity of \cite[Lemma 17]{NunP}. Every
inequality is an equality, so $\operatorname{im}Q=\bigoplus_t W_t$,
$\ker Q=YW_T$ and each $\Phi_t$ is an isomorphism. Taking $m=n_T$
gives $n_t=2^{T-t}m$ and $n=2^{T+1}m$. This argument excludes
additional subspaces on which the tests might fail to describe the
values of the intended registers.

The operator $B$ preserves every $W_t$ by commutation and is the
identity on $W_T$. On $W_t$ for $t<T$, equation \eqref{clk:marked}
says precisely that
\[
 \Phi_t B|_{W_t}\Phi_t^{-1}
       =\begin{pmatrix}B|_{W_{t+1}}&0\\0&0\end{pmatrix}.
\]
By descending induction its rank on each $W_t$ is $m$. The state
projection $E_{s_{\rm out}}$ selects exactly the $j$ time spaces at
which the program visits the output state. This proves
$\operatorname{rank}O=jm$. The equality is an integer rank count
even if the characteristic divides $j$.

\medskip
\noindent\emph{Construction of a model.}
Take spaces $W_t$ of dimensions $2^{T-t}m$ and an extra copy $W'$ of
$W_T$. Put $Q$ equal to the projection onto the sum of the $W_t$.
On each $W_t$ give the clocks and registers the indicated scalar
values and let the state be $s(t)$. Assign $W'$ to the halt state
and set its clocks and register operators to zero (keeping $Z_0=I$).
The central parameters are scalar on the entire space. Use any
isomorphism from the entire space to $W_0\oplus W_0$ for the pair
of initial maps, with the components of its inverse for the return
maps. Choose $Y,Y'$ by identifying $W_T$ and $W'$.

For each $t<T$ choose an isomorphism $\Phi_t$ as above. On $W_t$
define the two maps of the actual instruction by its components,
and set all other forward maps to zero there. All forward maps
vanish on $W_T$ and $W'$. A fixed instruction can occur many times.
For each occurrence use the components of $\Phi_t^{-1}$ on the
destination $W_{t+1}$ for $R_{\lambda,d}$, setting them zero on
unused destinations. Distinct times have distinct destination
summands, so these prescriptions are compatible. This proves
\eqref{clk:inj}. The transition identities hold on each summand by
the updates of the run.

For an inequality assertion, define $H$ on each active source
$W_t$ by dividing the corresponding $L$ there by the nonzero
scalar for $\Delta$. Set it zero elsewhere. For \eqref{clk:return}
use the scalar inverse of $u^{t+1}-1$ on each active destination,
zero elsewhere. This verifies both kinds of factorization. Finally
choose $B$ backwards from $I_{W_T}$ using the displayed block
formula and set $B=0$ on $W'$. It is an idempotent commuting with
the data on every time summand. The equations for inactive
instructions hold because $B$ preserves each summand. This verifies
all equations over $K$.
\end{proof}

\subsection{Transferring the marked rank into the ambient dimension}

The mark in \eqref{clk:record} has the desired factor $j$, but the
ambient dimension could be coprime to $j$. We next force that factor
into the terminal multiplicity $m$. This is where the common stopping
choice matters.

Form a system $\mathcal B$ by taking a first copy of $\mathcal S$ and
a second copy on a variable idempotent $E$. The second copy uses
$EUE,EVE$ as its central parameters. All other variables of the second
copy are private. Write $O'$ for its output idempotent. Identify
$\operatorname{im}O'$ with $\ker Q$ for the \emph{first} copy,
using the identification equations of Section~\ref{clk:corners} with
$O'$ and $I-Q$. Require $U,V$ to commute with every variable in the
combined system, including $E$ and the identification maps.

\begin{lemma}\label{clk:nested}
On a nonzero model of $\mathcal B$ over $K$ with scalar parameters,
the report $(t_*,j,T)$ of the first copy satisfies
\[
 \dim_K\mathcal B=2^{T+1}j m',\qquad
 \dim_K\ker Q=j m'
\]
for some $m'\ge1$, where $\dim_K\mathcal B$ denotes the dimension of
the given model. Conversely, for each eligible report, all these
dimensions occur over $K$ whenever $u$ has order greater than $T$
and $v=u^{t_*}$. 
\end{lemma}

\begin{proof}
By Lemma~\ref{clk:run} the first spare space has dimension $m>0$.
The second output is isomorphic to this space, so the second model
is nonzero. Both programs start with the same zero registers. Their
characteristic bits agree, and they accept at a report by the same
scalar test. They therefore have the same time of acceptance,
printed value and halt time. Let $m'$ be the second terminal
multiplicity. The second mark has rank $jm'$, hence $m=jm'$.

Conversely take $j$ copies of the model of Lemma~\ref{clk:run} with
terminal multiplicity $m'$. Use their direct sum for the first
simulation. Use the projection onto one of them for $E$ and run
the second simulation there. Its output and the total spare space
have the common dimension $jm'$. Any isomorphism over $K$ between
them supplies the required two maps. All operators commute with the
scalar parameters, as required.
\end{proof}

If the two simulations were allowed independent reports, the size
of the second simulation could depend on a different time parameter.
We need the converse for \emph{each} report with control of the scalar
extension and the whole dimension monoid. Common parameters give the
following two realizations with consecutive time factors.

For $\delta=0$ put $\mathcal B_0=\mathcal B$. For $\delta=1$ take a
new idempotent $D_*$, run $\mathcal B$ on $D_*$ and identify the
image of $I-D_*$ with the first spare space inside the compressed
copy, whose idempotent is $D_*-Q$. Denote the resulting system by
$\mathcal B_1$. In this version keep the ambient $U,V$ central and
compress them to $D_*$, requiring also that $U$ be invertible on
the whole space. A zero active summand forces $I-D_*=0$ by the
identification. Thus on a nonzero scalar-parameter model the
dimensions of the two options take the form
\begin{equation}\label{clk:two}
              (2^{T+1}+\delta)jm',\qquad \delta\in\{0,1\}.
\end{equation}
Conversely the construction in Lemma~\ref{clk:nested} extends to
$\delta=1$ by taking a copy of the spare space with $U,V$ acting by
the same scalars.

Let $\mathcal E_{\mathcal R}$ be the independent sum of the options
$\mathcal B_0,\mathcal B_1$, each now with its own parameters in its
own corner. Adding the dimensions of two models corresponds to
taking a direct sum within each option. In particular an arbitrary
finite list of reports may contribute in a single model.

\section{Exact dimension monoids and the arithmetic classification}
\label{clk:arith}

\subsection{The contribution of a field extension}

For $F$ a field and $T\ge1$ put
\[
 \mathcal L_F(T)=
 \{[F(u):F]:u\in\overline F^\times,\ 
                    \operatorname{ord}(u)>T\}.
\]
The order is multiplicative. For a set $S$ of positive integers
write $\langle S\rangle_+$ for its additive monoid of finite sums,
including the empty sum. This convention gives $\langle\varnothing
\rangle_+=\{0\}$.

\begin{theorem}[Exact monoid before adjoining the rational option]
\label{clk:exact}
In characteristic zero $\mathcal M_F(\mathcal E_{\mathcal R})=\{0\}$.
In characteristic $p>0$ it is precisely
\begin{equation}\label{clk:formula}
 \left\langle
    (2^{T+1}+\delta)j d
    \ \middle|\
    \begin{array}{l}
     (t_*,j,T)\in\mathcal H_p,\ \delta\in\{0,1\},\\
     d\in\mathcal L_F(T)
    \end{array}
 \right\rangle_+ .
\end{equation}
For infinite $F$ one may keep only $d=1$. For $F=\mathbb F_q$
one has
\[
          \mathcal L_F(T)=\{d\ge1:q^d-1>T\}.
\]
\end{theorem}

\begin{proof}
First decompose a model by the idempotents of the two independent
options. In each nonzero option apply Lemma~\ref{clk:central} with
all the equations of that option present. On a simple quotient
write $K=F(u,v)$ for the field of central scalars. The first
simulation is nonzero, so by Lemma~\ref{clk:run} the characteristic
is positive and $v=u^{t_*}$ for its report. In particular
$K=F(u)$ has degree $d\in\mathcal L_F(T)$. Equation \eqref{clk:two}
gives the dimension over $K$, hence the dimension over $F$ is a
positive integer multiple of the corresponding generator in
\eqref{clk:formula}. Summing proves inclusion in the displayed
monoid.

Conversely fix a triple and $u$ witnessing a degree $d$ on the
right. Over $K=F(u)$ put $v=u^{t_*}$. The run reaches the indicated
report because all powers $u^t$ for $0\le t\le T$ are distinct.
Take $m'=1$ in \eqref{clk:two} for either option, giving a model
over $K$. Viewing the space and operators over $F$ multiplies the
dimension by $d$. This restriction of scalars preserves every
identity, including the unit, since scalars in the defining
equations are integers. Direct sums realize all finite sums of the
generators.

In an infinite field the union of the sets of roots of $X^i-1$
for $1\le i\le T$ is finite. Thus some nonzero $u$ in the field
itself has order greater than $T$. Every generator with $d>1$ is
a multiple of the generator with $d=1$. In a finite field extension
of degree $d$ the multiplicative group has order $q^d-1$. A
generator of this cyclic group lies in no proper subfield containing
$\mathbb F_q$, since the multiplicative group of such a subfield
has smaller cardinality. Existence of these extensions and cyclicity
are the standard finite field theorems \cite[Chapter 2]{CLKfinite}.
This proves both directions of the finite-field formula.
\end{proof}

\begin{corollary}\label{clk:singlegcd}
For every field $F$ of characteristic $p>0$,
\[
       \gcd\mathcal M_F(\mathcal E_{\mathcal R})
        =\gcd\{j:(p,j)\in\mathcal R\},
\]
where the empty gcd is zero. For each reported $j$, all sufficiently
large multiples of $j$ are realized over $\mathbb F_p$.
\end{corollary}

\begin{proof}
Every generator in \eqref{clk:formula} is divisible by its report.
For the other direction fix a report with halt time $T$ and put
$a=2^{T+1}$. For any sufficiently large $d$ the four integers
\[
  ajd,\qquad aj(d+1),\qquad (a+1)jd,\qquad (a+1)j(d+1)
\]
are dimensions over $\mathbb F_p$. The gcd of the first pair is
$aj$, that of the second is $(a+1)j$, and their common gcd is $j$.
The monoid generated by the four integers therefore contains every
sufficiently large multiple of $j$ by Lemma~\ref{main:gcd}. These
models extend to any field of characteristic $p$. If there are no
reports the monoid is zero by Theorem~\ref{clk:exact}.
\end{proof}

There are two separate uses of consecutive integers here. The two
extension degrees eliminate the cost of realizing the scalar $u$.
The two time factors eliminate the cost of the successive
isomorphisms $\Phi_t$. In particular no fixed prime factor of these
costs survives merely because all accepted computations are long.

\subsection{The characteristic-zero summand}

\begin{proof}[Sufficiency in Theorem~\ref{clk:main}]
Use the relation
$\mathcal R=\{(p,j):j>0,\ D(p)\mid j\}$ with prime first coordinate.
If $D(p)>0$ then $D(p)$ itself occurs as a report, and every other
report is a multiple. If $D(p)=0$ there are none. Thus
Corollary~\ref{clk:singlegcd} gives precisely the desired values
at primes. If $D(0)=0$, Theorem~\ref{clk:exact} completes the proof.

Suppose $c=D(0)>0$. Let $N$ be the product of the given finite set of
exceptional primes, with empty product one. On a new independent
option impose $NX=I$ and the matrix-unit equations
\[
 F_{ij}F_{kl}=\delta_{jk}F_{il}
 \quad(1\le i,j,k,l\le c),\qquad
 \sum_{i=1}^c F_{ii}=I .
\]
If the characteristic divides $N$, the equation for $X$ precludes
positive dimension. Otherwise the diagonal images give a direct sum
of the whole space and $F_{ij}$ identifies the $j$th summand with
the $i$th, with inverse $F_{ji}$ on that image. All dimensions are
multiples of $c$. Conversely any number of copies of the standard
matrix units, with $X=N^{-1}I$, realizes the corresponding multiple.
In characteristic zero this option thus supplies exactly the required
monoid, including over $\mathbb Q$. For each prime where it is
enabled, $D(p)\mid c$ by hypothesis. Adding the option leaves that
gcd unchanged. All other prime monoids are unchanged in their
entirety.

Every instruction used to form the equations is finite and effective.
The enumerator is built into the control program and is never run
to completion in the construction. The only exceptional primes used
are those supplied as input. No running-time bound for the
enumeration and no decision procedure for its range is needed.
\end{proof}

\subsection{First dimension and eventual divisibility}

The monoid formula also locates an effect of the field size that the
gcd alone does not see. For finite $q$ define
\[
       e_q(T)=\min\{d\ge1:q^d-1>T\}.
\]
For an infinite field put $e_\infty(T)=1$. The strict inequality
accounts for the ban on a clock return even on the transition
\emph{into} the halt state.

\begin{corollary}\label{clk:first}
Suppose at least one report occurs at $p$. Over a field $F$ of
characteristic $p$ of size $q$ (using $\infty$ for an infinite
field), the first positive dimension of $\mathcal E_{\mathcal R}$
is
\[
             \min_{(t_*,j,T)\in\mathcal H_p}
                  2^{T+1}j e_q(T).
\]
If there is just one report, the ratio of the first dimension over
$\mathbb F_p$ to that over $\overline{\mathbb F}_p$ is precisely
$e_p(T)$, while the eventual divisors are equal. This ratio can
be made arbitrarily large for any fixed $p$ with the same reported
integer.
\end{corollary}

\begin{proof}
A nonempty set of positive integer generators has a least element,
which is the least positive element of the monoid it generates.
Theorem~\ref{clk:exact} gives the minimum by taking $\delta=0$ and
the smallest available extension degree for each report. To realize
the last assertion, use a program with a single opportunity to
report a fixed $j$ after a prescribed finite delay, entering an
infinite loop on continuing. It meets the program requirements of
Lemma~\ref{clk:programmable}. The delay makes $T$ arbitrarily large
without changing the report or the characteristic, so $e_p(T)$ is
unbounded.
\end{proof}

\begin{example}
For one report $j=1$ and a fixed halt time $T$, write $a=2^{T+1}$.
Over an infinite field of the given positive characteristic the
dimension monoid is exactly $\langle a,a+1\rangle_+$. Its conductor,
the least integer from which onward all integers occur, is $a(a-1)$.
Indeed the smallest representable integer in the residue class
$i\bmod a$ for $0\le i<a$ is $i(a+1)$, since the coefficient of
$a+1$ must itself be congruent to $i$. Each subsequent integer in
that class is obtained by adding copies of $a$. The last missing
integer is therefore $(a-1)(a+1)-a$. Thus even a constant eventual
divisor one can coexist with a long gap before the consecutive tail.
\end{example}

These first dimensions and conductors concern the polynomial system.
To transfer them unchanged to a coding problem one would need
equivalence of attainable sizes at every width. For the classification
of eventual divisors it suffices to preserve divisibility in one
direction and to realize enough multiples in the other. This weaker
requirement is used in the coding constructions below.

\subsection{One directed graph with unbounded field-extension effects}

We state a consequence now to separate the role of the finite-field
clock from the later reduction to undirected side information.
The directed transfer in Theorem~\ref{cod:directed} below is proved
independently of the present construction.

\begin{corollary}\label{clk:extension}
There exists one finite directed single-unicast graph $G$ with
limiting linear rate three over every field, for which the following
statements hold at every prime $p$.
\begin{enumerate}
\item Every sufficiently large width attains the limiting rate over
$\mathbb F_p$, and hence also over its algebraic closure.
\item For any field $F$ of characteristic $p$ let $w_F$ be the first
positive width attaining the limiting linear rate. Then
\[
              \frac{w_{\mathbb F_p}}{w_{\overline{\mathbb F}_p}}>p.
\]
\end{enumerate}
More generally, the lower bound $p$ in this ratio may be replaced by
any prescribed total computable function $g(p)$ with nonnegative
integer values, with a graph depending on the function.
\end{corollary}

\begin{proof}
At each prime allow just one report of $1$ and delay that report
until at least $p^{g(p)}$ steps have elapsed. This is a single finite
program. After saving $p$ one can search successive bounds for a
verified computation of $g(p)$, obtaining the value from that
computation. The bounded tests and extraction are primitive
recursive as in Lemma~\ref{clk:programmable}. Form $p^{g(p)}$ by
primitive recursion and run a counter up to this value before the
report. After the report a decision to continue leads to an endless
loop with no further reports. Write $T_p$ for the halt time on
acceptance. Use $\mathcal E_{\mathcal R}$ without the rational option.
All its positive dimensions in characteristic $p$ are at least
$2^{T_p+1}\ge 2^{p+1}$ by Theorem~\ref{clk:exact}.

Apply Theorem~\ref{cod:directed}. Its two length bounds give limiting
linear rate three in every characteristic. Since the dimension
monoids have no positive elements below three, both directions of
the exact transfer apply to the entire positive monoid. Thus the
attaining widths over $F$ are precisely its positive model dimensions.
The cofiniteness follows from Corollary~\ref{clk:singlegcd}.
By Corollary~\ref{clk:first} the ratio is $e_p(T_p)$, which exceeds
$g(p)$ because $p^{g(p)}-1\le T_p$. Taking $g(p)=p$ proves the
first assertion.
\end{proof}

In fact in this construction the attaining widths over
$\mathbb F_{p^h}$ start at
\[
          2^{T_p+1}\left\lceil\frac{e_p(T_p)}h\right\rceil,
\]
since the least extension degree $d$ satisfying
$p^{hd}-1>T_p$ is the displayed ceiling. The first width over the
algebraic closure is therefore reached over a finite extension of
least degree $e_p(T_p)$. The three quantities consisting of the
eventual divisor, the first width, and the least extension degree
attaining the algebraic-closure first width are distinct pieces of
information.

\begin{corollary}\label{clk:undirectedgap}
For every rational $r>2$ of reduced denominator $b$ and every
total computable function $g$ as above, one finite undirected graph
has limiting linear rate $r$ over all fields, eventual divisor $b$
in every positive characteristic, and
\[
          \frac{w_{\mathbb F_p}}{w_{\overline{\mathbb F}_p}}>g(p)
          \qquad\text{at every prime }p ,
\]
where $w_F$ now denotes the first width attaining $r$ on that graph.
At $r=3$ one can require at most four interferers per receiver.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{rat:sym} to the directed graph in
Corollary~\ref{clk:extension}. Symmetrization preserves the exact
width set over every algebraic closure, which is infinite. Over the
prime field it can only remove widths, so the ratio cannot decrease
provided some widths still succeed there. Proposition~\ref{cod:uniform}
gives two consecutive multipliers of each successful width and a
bounded length excess. The resulting gcd is therefore still one at
each prime, and the limiting rate is three over all fields. Every
vertex belongs to an interference triangle. For $r\ne3$ apply
Theorem~\ref{rat:scale}, which multiplies both first widths and the
gcd by $b$, with limiting rate $r$ by its length estimates.
\end{proof}

\begin{remark}
If the domain of primes with positive attainment is allowed to be
proper, even a computable upper bound on this ratio can be excluded
for a \emph{single} graph. Index all partial computable integer
functions on the primes by primes, writing $\varphi_p$ for the
function at index $p$. Use the preceding program with the instruction
to wait for $\varphi_p(p)$, taking $g(p)$ equal to this value when
it is a nonnegative integer, and never offering a report otherwise.
The argument applies at every reporting prime. At the remaining
primes neither field has positive attainment, by the clock formula
and the two reverse transfers. A total computable nonnegative
integer bound valid on all reporting primes would itself occur as
$\varphi_p$ at some index $p$. That prime would report, with a ratio
strictly larger than the proposed bound there.
\end{remark}

\section{One directed instance for all fields and all alphabets}\label{cod:sec}

We now pass from matrix dimensions to message widths. There is a subtlety about the field in this step. Suppose a converse at a prime alphabet recovers an abelian group of order $p^{et}$ from a linear encoder of width $t$ over $\mathbb F_{p^e}$. The resulting matrix dimension over $\mathbb F_p$ is $et$. Divisibility of $et$ by a prescribed integer need not imply divisibility of $t$. An analogous loss occurs if one first obtains solutions over a number field and then restricts scalars to $\mathbb Q$.

We will keep the field in the converse itself. We use Nunley's three-output construction \cite[Theorem~6 and Sections~2--5]{NunP}, which develops the fiber method of \cite{GanzF} and the defect construction of \cite{GanzG}. We give the details of the transfer with the field tracked throughout. In particular, we need only one directed graph. The extra tests that control nonlinear codes are compatible with extraction of matrices over the original field.

Write $\mathcal M_F(P)$ for zero together with the dimensions of solutions over $F$ of a finite system $P$ of noncommutative polynomial equations with integer coefficients. In dimension $s>0$ the identity is $I_s$. We use $v_p(q)$ for the exponent of $p$ in the integer $q$.

\begin{theorem}[Directed transfer]\label{cod:directed}
One can effectively construct from $P$ a finite directed single-unicast instance $G_P$ with the following properties.
\begin{enumerate}
\item For every field $F$ and $s\ge1$,
\[
 3s\le L_F(G_P,s)\le 3s+1.
\]
Equality on the left implies $s\in\mathcal M_F(P)$. For $s\ge3$ the converse holds.
\item For messages with $q\ge2$ letters, an unrestricted broadcast with at most $q^3$ values implies
\[
 v_p(q)\in\mathcal M_{\mathbb F_p}(P)\qquad(p\mid q).
\]
If these conditions hold and all the indicated exponents are at least three, a broadcast with $q^3$ values exists.
\end{enumerate}
\end{theorem}

The second assertion is Nunley's transfer. In the first assertion we give a field-preserving proof, also obtaining the additive length estimate over infinite fields. We include the nonlinear argument to identify exactly where cardinality enters and how the linear proof can dispense with it.

\subsection{The enlargement that supplies the spare symbol}

Use wires with a distinguished identity wire and equations of the two forms
\[
 C=A+B,\qquad C=BA.
\]
Here $A$ acts first in $BA$. A wire $Z$ satisfying $Z+Z=Z$ is zero. With it we can impose equality and additive inversion by sums. Thus polynomial systems can be written in this form with auxiliary variables and no change of dimensions. In particular the only inhomogeneous requirement is the designation of one wire as the identity.

Rename that wire $D$, remove its designation and introduce a new identity wire $I$. Adjoin
\begin{equation}\label{cod:enlarge}
 ST=TS=I,\quad SX=X^2S,\quad A^2=A,\quad
 AX+XA=X,\quad XB+D=I .
\end{equation}
Use intermediate wires for the products, with $SX$ and $X^2S$ assigned the same output. Denote the resulting system by $\widehat P$. This is \cite[(6) and Lemma~14]{NunP}. For a wire assignment the error of an equation is the left side minus the right side, with the constituent wires taken at their assigned values.

\begin{lemma}\label{cod:enlargeproof}
Over any field, $\mathcal M_F(\widehat P)=\mathcal M_F(P)$. Moreover in every dimension $s>0$ there is an assignment over $F$ with $I$ exact and each gate error of rank at most one.
\end{lemma}
\begin{proof}
In any exact solution, $X$ and $X^2$ are similar. The space of matrices commuting with $X$ is contained in the space commuting with $X^2$. Since conjugation identifies these two finite-dimensional spaces, they coincide. But $AX=X-XA$ gives
\[
 AX^2=X^2-XAX=X^2A.
\]
Thus $AX=XA$. Multiplying $AX+XA=X$ on the left by $A$ yields $AXA=0$, so $AX=0$ by idempotence and commutation. It follows that $X=0$, whence $D=I$. This proof also works in characteristic two. An old solution extends with $S=T=I$ and $X=A=B=0$.

For approximate solutions set the old wires, including $D$, equal to zero. In dimension $s=2m+1$ index the coordinates by residues modulo $s$ represented in $\{0,\ldots,2m\}$. Put
\[
 (Xv)_i=v_{i+1},\quad (Sv)_i=v_{i/2},\quad
 B=X^{-1},\quad T=S^{-1}.
\]
Division by two is in the index group. Take $A$ to retain exactly the even representatives. The permutations give $SX=X^2S$, and $AX+XA-X$ has no nonzero row except possibly row $2m$, since each other step switches parity. All other equations hold exactly. This includes $m=0$.

For even $s$, take the preceding assignments on $s-1$ coordinates and append a coordinate with $S=T=I$ and $X=A=B=D=0$. Here the only failure is $XB+D=I$. The two possible failures are at different equations, so the maximum rank remains one. Intermediate wires can always be assigned by exact multiplication.
\end{proof}

\subsection{Three sites and the tests on them}

We describe the directed graph $H(R)$ of \cite[Sections~2--3]{NunP} for a wire system $R$. Eventually $G_P=H(\widehat P)$. The graph uses three output messages $O_1,O_2,O_3$ and a number of input messages. Call an output index a site. An ordinary input has two or three incident sites and one designated incident site. Another kind of input, called a test, has a hidden list of ordinary inputs and a set of observed sites. The receiver of each message has the following side information.
\begin{itemize}
\item Receiver $O_i$ knows every test and the ordinary inputs incident to $i$. It knows neither of the other outputs.
\item An ordinary receiver knows every other input and the output at its designated site.
\item A test receiver knows all other inputs except its hidden list. It also knows precisely the outputs at its observed sites.
\end{itemize}
Each use of a test introduces a fresh message. In the description below an edge is an ordinary input on two sites. It is separate from the arcs of the side-information graph. Orient the edge with its designated site at the tail. A unit edge comes with a private copy designating the opposite site, and a test hiding the pair and observing their endpoints. Only the main edge is used in further tests. A triangle test hides three unit edges, one on each pair of sites, and observes all three sites.

\paragraph{The comparison tests.}
At a site $i$, order the other two sites as $j,k$. Given a pair $X,Y$ on $ij,ik$ and a second pair $C,D$ on the same respective sides, all unit edges, take a fresh unit edge $Z$ on $jk$ and a fresh input $W$ on all sites designated at $i$. Add the following tests, as in \cite[Figure~1]{NunP}.
\[
\begin{array}{c|c|c}
 &\text{hidden list}&\text{observed sites}\\ \hline
 1&C,Y,Z&i,j,k\\
 2&W,X&i,j\\
 3&W,D&i,k\\
 4&W,Z&j,k
\end{array}
\]
To synchronize two pairs use six comparisons in succession, with five fresh intermediate pairs. A reversal of the order of two arguments at each comparison explains the even number. The particular length six will also permit an exact linear construction.

\paragraph{Units and products.}
For each unit label use a unit edge on each side, directed in increasing site order. A special label $\mathbf 1$ supplies the reference triangle. For every unit label $A$ require triangle tests on the triples
\[
 (\mathbf 1,\mathbf 1,\mathbf 1),\qquad
 (A,\mathbf 1,A),\qquad
 (\mathbf 1,A,A)
\]
in the side order $12,23,13$, omitting duplicates. Require $(A,B,C)$ for each product $BA=C$ of unit labels. At each site of these triangles synchronize the incident pair with the reference pair at the same site, omitting a comparison with itself. Use increasing order of the other two sites. The tests internal to comparisons are not synchronized again.

\paragraph{Sums.}
To impose $A+B=C$ with $C$ a unit label use the edge for $A$ on $12$, for $B$ on $13$ and for $C$ on $13$. Either operand may instead be a plain edge designated at site 1. Introduce an input $H$ incident to all sites designated at 1. The lists and observed sites are
\[
 \begin{array}{c|c}
 H,A &1,2\\
 H,B &1,3\\
 H,C,\mathbf 1_{23}&1,2,3 .
 \end{array}
\]
The subscript in $\mathbf 1_{23}$ specifies an edge of the reference triangle.

\paragraph{From wires to unit labels.}
Use a difference $U_A-V_A$ of two unit labels for each wire $A$. For the distinguished identity wire impose $\mathbf 1+V_I=U_I$. For each gate form two lists of three unit labels using the following table.
\[
\begin{array}{c|ccc|ccc}
 &P_1&P_2&P_3&Q_1&Q_2&Q_3\\ \hline
 C=A+B &U_A&U_B&V_C&V_A&V_B&U_C\\
 C=BA &U_BU_A&V_BV_A&V_C&U_BV_A&V_BU_A&U_C
\end{array}
\]
In the second row the products use fresh unit labels with the corresponding triangle tests. In either row introduce plain edges $L_j$ on $12$ and $R_j$ on $13$ for $j=1,2,3$. With cyclic indices impose six sums
\begin{equation}\label{cod:cycle}
 L_j+R_j=P_j,\qquad L_{j+1}+R_j=Q_j.
\end{equation}
The plain edges allow arbitrary partial sums, including singular maps. Every right side in \eqref{cod:cycle} is a unit label. This ends the description of $H(R)$. The number of vertices is linear in the number of wires and equations of $R$.

\section{Extracting equations at equality}\label{cod:extraction}

\subsection{Linear encoders over the original field}

Suppose that the messages belong to $K=F^s$ and a linear encoder for $H(R)$ has length $3s$. Decoders may be arbitrary. The three output blocks together are injective when all inputs are fixed, since each output receiver can then decode. In particular shorter lengths are impossible. By a change of basis write the broadcast as the three output messages plus a linear function of all inputs, taking values in $K^3$.

A nonincident ordinary input has zero contribution at that site. Otherwise a change in it could be canceled by changing the outputs, contradicting decoding there. For the same reason the component at the designated site is invertible, since a nonzero vector in its kernel would give an ambiguity for the ordinary receiver. These arguments use only the possibility of varying all unknown outputs to keep the broadcast fixed.

For a test observing $r$ sites the hidden list has projected image in $K^r$ of dimension at most $(r-1)s$. Indeed the test's own projected contribution must have dimension $s$ and meet that image trivially. If either condition failed, the hidden inputs and unobserved outputs could conceal a nonzero change in the test. In the particular case of a unit edge the main and copy images together therefore have dimension at most $s$. Each image has dimension $s$ from its designation. They coincide, and project isomorphically on both sites. Using a change of variable at the tail, write the contribution of any two-site edge as
\[
 (x,-Ax).
\]
The slope $A$ is invertible for a unit edge.

For a unit triangle of slopes $A,B,C$ on $12,23,13$, the first two edges have joint image
\[
 \{(x,-Ax+y,-By):x,y\in K\}.
\]
It has dimension $2s$, so it contains the image of the third edge by the triangle test. Setting $y=Ax$ gives $C=BA$. Change the site bases so that the reference edges on $12$ and $23$ have identity slope. Concretely, if their slopes were $A_0,B_0$, use $I,A_0^{-1},(B_0A_0)^{-1}$ on the three coordinates, with the same changes on output letters. The reference third slope is now also $I$. The triangles containing a reference edge force each unit label to have the same slope on all sides. All requested unit products follow.

For a sum test write the three-site input as $(x,-A'x,-B'x)$. Its first two projections, onto $12$ and onto $13$, must coincide as subspaces with the corresponding operand images, by the dimension bound for two observed sites. Hence $A'=A$ and $B'=B$ even for singular operands. The third test hides the edges of slopes $C$ on $13$ and $I$ on $23$. Their joint image is the kernel of
\[
 (u,v,w)\longmapsto w+v+Cu .
\]
The test forces the three-site contribution into this kernel. Consequently $C=A+B$. Summing the three equations in each column of \eqref{cod:cycle} gives $\sum_jP_j=\sum_jQ_j$. Expanding the table, these are the required equations on the differences $U_A-V_A$. The distinguished wire has value $I$.

This proves the following statement independently of any finite-alphabet extraction.

\begin{lemma}\label{cod:linear}
If $H(R)$ admits a linear encoder of length $3s$ over $F$ at width $s$, then $R$ has a solution on $F^s$.
\end{lemma}

In this direction the comparison tests can be ignored. Linearity supplies a single operation of addition at each site from the outset. For unrestricted encoders the operation itself must be recovered.

\subsection{The nonlinear fiber argument}

We record the details of the converse of \cite[Lemmas~7--8 and Proposition~9]{NunP}. Take messages with $q$ letters. Given all inputs, the three outputs must be recovered from the broadcast. At most $q^3$ broadcast values therefore imply exactly $q^3$, with a bijection from output triples for each input tuple. Fix one broadcast value. In its fiber the three outputs are functions of the inputs, denoted by $f_i$. Every input tuple occurs.

Varying one ordinary letter leaves nonincident outputs unchanged and permutes the output at the designated site, in every context. For the first statement the output receiver has unchanged side information. For the second, two choices giving the same designated output would contradict the ordinary receiver's decoder.

In a test with $r$ observed sites fix all inputs except the test and its list. Distinct values of the test give disjoint sets of observed $r$-tuples as the list varies. If for every test value the set has at least $q^{r-1}$ members, each has exactly that many, since there are only $q^r$ possible tuples. Two consequences will be useful.
\begin{enumerate}
\item On the two endpoints of a unit edge the main edge and its copy produce exactly $q$ pairs. Each projection is onto by the opposite designations, so these pairs are the graph of a bijection. Thus either edge alone permutes both endpoints. A two-site test hiding a unit edge and one further input gives the same bijection property for the set of possible pairs.
\item A triangle test gives exactly $q^2$ triples. To see surjectivity on any two sites keep their common edge fixed and vary the remaining two edges, each of which permutes one of the chosen sites without affecting the other. Any two coordinates then determine the third. Fixing one coordinate leaves $q$ possible pairs of the other coordinates. The pairs for distinct fixed coordinates are disjoint. Varying the opposite edge alone realizes all $q$ pairs for the fixed value.
\end{enumerate}

Choose base letters at every input and call the resulting site outputs $0$. For a unit edge incident to site $i$, use as its coordinate the value at $i$ when that edge alone varies. By the preceding observations this parametrizes all its letters. If $X,Y$ are edges on $ij,ik$, denote their joint output at $i$ by $F_{X,Y}(x,y)$ in these coordinates, with all other inputs at base. This operation has two-sided identity $0$ and is separately bijective. We need agreement of these operations even when the corresponding edges differ.

\begin{lemma}[Nunley's comparison]\label{cod:comparison}
For the four comparison tests above,
\[
 F_{X,Y}(x,y)=F_{C,D}(y,x).
\]
\end{lemma}
\begin{proof}
Parametrize $W$ by its designated coordinate at $i$. For $X(x)$ alone and $W(x)$ alone, test 2 gives equality at $j$ because of equality at $i$. Varying $Y$ to $y$ in both settings leaves $j$ unchanged. The bijection property in this new context gives equality at $i$ again. Thus $F_{X,Y}(x,y)$ is the output with $W(x),Y(y)$. Test 3 gives the corresponding description of $F_{C,D}(y,x)$ using $C(y),W(x)$.

For fixed $C,Y$ the set of pairs at $j,k$ obtained by varying $Z$ is independent of $W$. Test 4 bounds the total number by $q$ and $Z$ alone gives $q$ for each $W$. For fixed $W$, test 1 is a triangle test, so two settings of $C,Y$ agree at $i$ exactly when the associated sets of pairs coincide. This agreement therefore persists under changing $W$. The settings $C(y)$ alone and $Y(y)$ alone agree at $i$ at the base value of $W$. They still agree with $W(x)$, as required.
\end{proof}

By six reversals, the operations on all synchronized pairs are the reference operations. Write them as $\cdot,\circ,*$ in site order. Let $a,b,c$ denote transfer of the unary coordinate across the reference edges $12,13,23$ respectively. These are bijections carrying $0$ to $0$. Taking the three tail letters $x,z,y$ on these edges gives the outputs
\[
 (x\cdot z,\ a(x)\circ y,\ b(z)*c(y)).
\]
These formulas hold even with three edges varying because each site is unaffected by its opposite edge. Set the tail letter on $12$ to $0$ and adjust the others to give the same first two outputs. The triangle determines the last output and gives
\begin{equation}\label{cod:reference}
 b(z)*c(y)=b(x\cdot z)*c(a(x)\circ y).
\end{equation}

To see why the operations are groups, let $T_u$ be left multiplication by $u$ for $*$. Putting $z=0$ gives
$T_{b(x)}c(a(x)\circ y)=c(y)$. Substitution in \eqref{cod:reference} and surjectivity yield
\[
 T_{b(x\cdot z)}=T_{b(z)}T_{b(x)},\qquad
 b(x\cdot z)=b(z)*b(x).
\]
The second equation follows by evaluating at $0$. Since $b$ is onto, $T_{u*v}=T_uT_v$. Thus $*$ is associative. It has an identity and bijective translations and is consequently a group. The operation $\cdot$ is its opposite under $b$. Taking $y=z=0$ gives $c(a(x))=b(x)^{-1}$. The equation at $z=0$ now gives $c(u\circ y)=c(u)*c(y)$ for all $u,y$. Hence $a$ and $c$ identify the three groups.

Use multiplicative notation after these identifications. For a tested triangle write the unary contributions on $12,23,13$ as
\[
 (x,A(x)),\quad(y,B(y)),\quad(z,C(z)^{-1}).
\]
The reference maps are identities. Repeating the adjustment of the first two coordinates gives
\[
 C(z)^{-1}B(y)=C(xz)^{-1}B(A(x)y).
\]
With $y=z$ equal to the identity this yields $C=BA$ as maps. With $y$ alone equal to the identity one obtains $C(xz)=C(x)C(z)$. The triangles containing a reference side identify the three maps of each label and make them automorphisms.

In a sum test the input on three sites has unary coordinates $(x,A(x),B(x)^{-1})$. Indeed on each of the first two tests the first output determines the pair, since the three-site input alone gives all $q$ first outputs and hence exhausts the count. This argument also applies to plain operands, parametrized at their designated tails. In the third test the two unit edges alone give all $q^2$ first and second output pairs. For a fixed first and second output, the third is determined. Compare the three-site input alone with letter $x$ on edge $C$ on $13$ and the reference input of letter $A(x)$ on $23$. At site 3 their operation was synchronized on the triangle $(C,\mathbf 1,C)$, giving
\[
 B(x)^{-1}=C(x)^{-1}A(x),\qquad C(x)=A(x)B(x).
\]
In particular the identity requirement forces $U_I(x)=xV_I(x)$. Since both maps are automorphisms, evaluating $U_I(xy)$ also as $U_I(x)U_I(y)$ and canceling shows that $y$ commutes with $V_I(x)$ for all $x,y$. The group is abelian by surjectivity.

Now write the operation additively. Summing \eqref{cod:cycle} pointwise cancels all plain operands. They need not be homomorphisms. The unit differences are endomorphisms of one abelian group of order $q$ and satisfy every wire equation.

\begin{lemma}\label{cod:nonlinear}
An unrestricted code for $H(R)$ with $q$-letter messages and at most $q^3$ broadcast values gives a solution of $R$ over $\mathbb F_p$ of dimension $v_p(q)$ for each prime $p\mid q$.
\end{lemma}
\begin{proof}
On the recovered abelian group $K$ all endomorphisms preserve the subgroups $p^i K$. The induced maps on $p^iK/p^{i+1}K$ satisfy the same equations, including the identity requirement. These quotients are vector spaces over $\mathbb F_p$. The descending chain stabilizes in a group on which multiplication by $p$ is a bijection and whose order is therefore prime to $p$. Taking the direct sum of the quotients up to stabilization gives dimension $v_p(q)$, by multiplication of their orders.
\end{proof}

\section{Broadcasts over the original field}\label{cod:forward}

The converse used arbitrary outputs on the three sites. We now construct linear broadcasts in which the ordinary inputs contribute explicitly to these three blocks. An extra scalar, if needed, can be shared by all tests. The following details implement the construction in \cite[Section~4]{NunP} for an arbitrary field.

\subsection{Choosing unit slopes}

For each wire matrix $X$ in dimension $s\ge2$, choose $X=U-V$ with $U,V$ of determinant one. We recall the proof of \cite[Lemma~11]{NunP}. Seek $X=UT$ with $\det U=\det(I-T)=1$ and set $V=U(I-T)$. If $X$ is singular, choose a nilpotent $T$ with the same kernel as $X$, using one Jordan chain of length $1+\operatorname{rank}X$ and any remaining chains of length one, followed by a change of basis. The map $Tx\mapsto Xx$ between the two images is an isomorphism. Extend it to an invertible map $U$ with determinant one, rescaling the image of a complementary basis vector. Nilpotence gives $\det(I-T)=1$. For invertible $X$, put $a=(-1)^s\det X$ and take a companion matrix with characteristic polynomial $z^s-az+a$. Its determinant is $\det X$ and $\det(I-T)=1$. Thus $U=XT^{-1}$ works.

With these choices the slopes for all unit products are in $\mathrm{SL}_s(F)$, as are their inverses when viewed in reverse orientation. We use Thompson's commutator theorem \cite[Theorem~1]{CODthesis}, \cite{CODcomm}. In the needed form every member of $\mathrm{SL}_s(F)$ for $s\ge2$ is a commutator of two members of $\mathrm{GL}_s(F)$ except possibly when $s=2$ and $F=\mathbb F_2$. The distinction between the two groups in this statement matters. In particular we require no determinant constraint on the two commutator factors.

For $a,b\in\mathrm{SL}_s(F)$ choose invertible $E,F_0$ satisfying
\begin{equation}\label{cod:correction}
 I-baE^{-1}F_0^{-1}EF_0=0
\end{equation}
by applying the theorem to $(ba)^{-1}$. In the exceptional case we merely need the left side to have rank at most one. The general linear group permutes the three nonzero vectors as the full symmetric group on three letters, by faithfulness and order. The identity and the two three-cycles are commutators, as one sees by using two different transpositions for the cycles. For a transposition $ba$ use $E=F_0=I$, since it fixes a nonzero vector.

\subsection{Constructing the tests simultaneously}

Suppose first $s\ge2$. Take an assignment for $R$ with the designated identity exact and with each equation error of rank at most $\delta$, where $\delta=0$ or $1$. When $\delta=0$ assume $s\ge3$. Put $K=F^s$. We will use $K^3\oplus F^\delta$ as broadcast space. The output messages contribute in the corresponding coordinates of $K^3$. All contributions of ordinary inputs are added in $K^3$ and are zero in $F^\delta$.

For a unit edge of slope $A$ the contribution on the two sites is $(x,-Ax)$, with the same rule for its copy. Viewed from the other end the slope is $A^{-1}$ after reparametrization. For each triangle the slopes satisfy $C=BA$ by construction. The map
\[
 (u,v,w)\longmapsto w+Bv+Cu
\]
kills all three contributions. On the unit edge and copy the map $(u,v)\mapsto v+Au$ works. In each case one observed coordinate has coefficient $I$. This is how the test message itself will be inserted.

For \eqref{cod:cycle} use $L_1=0$, $R_j=P_j-L_j$ and $L_{j+1}=Q_j-R_j$ for $j<3$, taking $R_3=P_3-L_3$ as well. Only the closing equation may fail, and its discrepancy has rank at most $\delta$ because it is up to sign the gate error. Use these matrices as slopes of the plain edges. For a sum give its three-site input the contribution
\[
 (x,-Ax,-Bx).
\]
The first two tests use the respective two-site maps $v+Au$ and $w+Bu$. The third uses $w+v+Cu$. The latter kills the two unit contributions and sends the three-site contribution to $(C-A-B)x$. Its image on all the hidden inputs therefore has dimension at most $\delta$.

For completeness consider a comparison at $i$, with coordinates in the order $i,j,k$. Let the starting slopes from $i$ be $a,b$ on $X,Y$, and choose a slope $c$ on $C$. Give $Z$ slope $bc^{-1}$ from $j$ to $k$ and give $W$ the contribution
\[
 (x,-ax,bc^{-1}ax).
\]
The first test uses $w+bu+bc^{-1}v$, killing the triangle on $C,Y,Z$. The second uses $v+au$, the fourth $w+bc^{-1}v$, and the third $w+du$ for the slope $d$ on $D$. The only possible error is in the third test and is $d+bc^{-1}a$ on $W$. Thus the exact step takes
\[
 (a,b)\longmapsto(c,-bc^{-1}a).
\]
Two such steps with successive first slopes $c,d'$ give
$(d',bc^{-1}a(d')^{-1}c)$. Use the successive pairs of first slopes
\[
 (I,I),\qquad (I,E),\qquad(F_0,I).
\]
The right slopes at the ends of the three pairs are $ba$, $baE^{-1}$ and $baE^{-1}F_0^{-1}EF_0$. Replace the final one by the required reference slope $I$. Equation \eqref{cod:correction}, or its rank-one substitute, bounds the resulting error by $\delta$. All intermediate edges are private to the sequence and invertible. The starting slopes for any sequence came from unit labels, so Thompson's theorem applies to their product. Intermediate slopes need not occur as starting slopes of other sequences.

In dimension one for $\delta=1$, use identity slopes for every unit edge and any plain slopes, and give each ordinary input an injective contribution at its designated site, respecting incidence. Every test can use projection to one observed coordinate. The error image then has dimension at most one without any equations.

\paragraph{One common extra block.}
For each test we now have a map $T$ on the observed coordinates with one coefficient equal to $I$. Its image on the hidden ordinary contributions is contained in a subspace $N_T\subseteq K$ of dimension at most $\delta$. Choose a linear map $h_T:K\to F^\delta$ injective on $N_T$ by extending a basis. Give the test input $z$ the contribution $z$ in the coordinate with coefficient $I$ and $h_T(z)$ in the extra block. Sum these contributions over all tests. The maps $h_T$ can be chosen separately even if the sum of the error spaces has large dimension.

The test receiver subtracts the other tests and all known ordinary inputs. On the observed sites it also subtracts the output letters. It obtains $z$ modulo $N_T$ by applying $T$, and receives $h_T(z)$ without interference in the extra block. These determine $z$. Each output receiver subtracts all inputs incident to its site and all tests. An ordinary receiver subtracts the other inputs and its designated output at that site, leaving an invertible image of its own letter. This proves the following.
\begin{lemma}\label{cod:encoder}
Any assignment on $F^s$ with identity exact and gate errors of rank at most one gives a linear code for $H(R)$ of length $3s+1$. If all equations are exact and $s\ge3$, the length can be taken to be $3s$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{cod:directed}]
Use $R=\widehat P$. Lemmas~\ref{cod:linear} and \ref{cod:nonlinear} extract exact solutions for $\widehat P$ in their respective dimensions. Lemma~\ref{cod:enlargeproof} then recovers solutions of $P$. That same lemma extends any exact solution and provides rank-one assignments in all dimensions, so Lemma~\ref{cod:encoder} proves the length claims. For the unrestricted forward direction identify the letter set with
$\prod_{p\mid q}\mathbb F_p^{v_p(q)}$. Run one exact linear code on each component and send the tuple of broadcasts. It has at most $\prod_{p\mid q}p^{3v_p(q)}=q^3$ values.
\end{proof}

\begin{remark}\label{cod:allbases}
For $q=b^s$ one even has at most $b^{3s+1}$ broadcast values on the directed graph without any solvability hypothesis. Use the length bound on each prime component. The resulting product has size at most $q^3\prod_{p\mid b}p\le q^3 b$. This is the extra-symbol conclusion of \cite[Theorem~6]{NunP}. It applies to the directed graph before degree reduction. We shall preserve its limiting rate and eventual divisors in the undirected graph, without making this same finite-width length assertion there.
\end{remark}

\section{Simultaneous eventual divisors at rate three}\label{cod:three}

We next make interference symmetric. Two features matter here. A code attaining equality must pass back to the directed graph with no loss of width. In the other direction we may multiply the width, provided the available multipliers have greatest common divisor one. We will use a uniform version of the forward construction to bound the excess at \emph{every} large width, including widths at which equality is impossible.

\subsection{The nonlinear converse under degree reduction}

Denote by $S(G)$ Nunley's undirected graph for a nonempty directed instance $G$ \cite[Proposition~18]{NunP}, \cite[Section~6]{NunT}. We recall the relevant vertices for the argument. Edges here join mutual interferers. In the first graph retain the original vertices without edges among them. For each original receiver $B$ with interferers $J_B$ add private vertices $U,V,C$ and $X_j,O_j,Y_j,Z_j$ for $j=1,2$. Use the following edges.
\begin{itemize}
\item Join $U$ to $J_B$ and to $C,O_1,O_2$. Join $V$ to $B,C,X_1,X_2$ and add the edge $BC$.
\item Make $X_j,O_j,Z_j$ a triangle and join $Z_j$ to $Y_j$ for $j=1,2$. Make $Y_1,Y_2,C$ a triangle.
\end{itemize}
Then split each vertex into a cycle of positions, one per incidence and one extra. At position $k$ place $M_k,L_k,P_k,Q_k$. The adjacent pair $P_k,Q_k$ is joined to each member of $\{M_k,M_{k+1},L_k\}$, using cyclic indices. Join the two leaves $L$ at the assigned positions for each old edge. This is $S(G)$. Every vertex belongs to a triangle and has at most four neighbors.

\begin{lemma}[Exact recovery from the symmetric graph]\label{cod:symback}
If $S(G)$ has a code for $q$-letter messages using at most $q^3$ broadcast values, so does $G$. For a linear code over any field of width $s$ and length $3s$, the conclusion holds with the same field, width and length.
\end{lemma}
\begin{proof}
We give the entropy argument of \cite[Proposition~18]{NunP} together with its rank version. For independent uniform messages $X_v$ and broadcast $W$ use
\[
 g(A)=\frac{H(W\mid X_{A^c})}{\log q}.
\]
Here and below entropy and logarithms have the same base. This function is increasing, has value zero at the empty set and is submodular. The latter follows by writing the numerator as $H(W,X_{A^c})-|A^c|\log q$. Its total value is at most three. For a linear code use instead the dimension of the sum of the encoder images at $A$, divided by $s$. This has the same properties by the dimension formula.

In both cases singletons have value one. More generally, whenever $A$ is a subset of the neighbors of $v$,
\begin{equation}\label{cod:increment}
 g(A\cup\{v\})-g(A)=1 .
\end{equation}
Indeed the entropy difference is the conditional mutual information with $X_v$, normalized by $\log q$, given the messages outside $A\cup\{v\}$. These include all side information at $v$, and $X_v$ is independent of them. In the linear case the $v$-block has dimension $s$ and intersects the indicated sum trivially. It follows that a triangle has value three and any neighborhood has value at most two.

Say that a set spans a vertex if adding the vertex does not change its value. Submodularity implies that span is monotone and transitive, since any finite collection of spanned vertices may be added without changing the value. The set $\{M_k,M_{k+1},L_k\}$ lies in the neighborhood of $Q_k$ and together with $Q_k$ lies in the neighborhood of $P_k$. By \eqref{cod:increment} this set has value one. Its three members span one another. Their neighborhoods all contain the edge $P_kQ_k$ of value two, so those neighborhoods have the same span. Proceeding around the cycle shows that all the $M,L$ representatives of each old vertex span one another and have neighborhoods of common span.

Select one representative for each old vertex. Its neighborhood spans the representatives of all its old neighbors, by the edges between leaves. The increment on adjoining this representative to a set of represented old neighbors is therefore at least one by \eqref{cod:increment} and submodularity, and at most one by the singleton value. Hence the restricted function on the first graph again has property \eqref{cod:increment}.

The neighborhood of $V$ now shows that $B,C$ span $X_1,X_2$, as it contains the edge $BC$. Likewise $X_j,O_j$ span $Y_j$ by considering $Z_j$. Consequently
\[
 J_B\cup\{C,O_1,O_2,B\}
\]
spans the triangle $Y_1,Y_2,C$ and has value three. Deleting $B$ leaves a subset of the neighborhood of $U$, of value at most two. By submodularity, $B$ adds one even to $J_B$ alone.

In the entropy case this last equality means that the broadcast and messages outside the representatives of $J_B\cup\{B\}$ determine the letter at the representative of $B$. Zero conditional entropy gives determination on every tuple because the input distribution has full support. Fix all messages other than the original representatives to constants. The restricted encoder now solves $G$. In the rank case the final increment says precisely that the demanded column image has full dimension and intersects the sum of interfering images trivially. Keep just the original representative blocks to obtain the claimed linear code.
\end{proof}

\subsection{A uniform bound on the penalty for missing equality}

The forward direction of \cite[Proposition~18]{NunP} supplies every sufficiently large multiplier for each fixed linear code. For quantitative control we use Theorem~\ref{rat:sym} below, which bounds the necessary field size independently of that code.

\begin{proposition}\label{cod:uniform}
Suppose a directed graph $G$ on $n\ge1$ messages has $L_F(G,t)\le 3t+1$ for every field $F$ and $t\ge1$. Choose $m\ge2$ so that $2^m>6n+3$. For every field $F$,
\[
 L_F(S(G),s)\le 3s+6m+3\qquad(s\ge m(m-1)).
\]
For each $F$ and each positive $t\in W_F(G,3)$ one has
\[
 mt,\ (m+1)t\in W_F(S(G),3).
\]
\end{proposition}
\begin{proof}
For $k=m,m+1$ a finite field $F$ has an extension of degree $k$ with more than $6n+3$ elements. Apply Theorem~\ref{rat:sym} over this extension, and restrict scalars to $F$. An infinite field already meets the size bound, so one can use direct sums of $k$ copies over $F$. These operations give the two inclusions for exact widths, since a linear fit extends to any extension field.

For the length estimate, at any width $kt$ the same operations applied with excess one give
\[
 L_F(S(G),kt)\le k(3t+3).
\]
In particular restriction multiplies even the extra length by $k$. Write $s=mu+(m+1)v$ with $u,v\ge0$ by choosing $v$ to be the least nonnegative residue of $s$ modulo $m$. Indeed $\lfloor s/m\rfloor\ge m-1\ge v$, so $u=\lfloor s/m\rfloor-v$ is nonnegative. Concatenate the two codes for widths $mu$ and $(m+1)v$, omitting any zero term. The overhead is at most $3m+3(m+1)$.
\end{proof}

\subsection{The characteristic and the alphabet}

\begin{theorem}\label{cod:main}
Let $D$ satisfy the two conditions of Theorem~\ref{clk:main}. There is a single finite undirected graph $G$ such that each receiver has at most four interferers and each vertex belongs to an interference triangle. The limiting linear rate over every field and the unrestricted rate over every finite alphabet of size at least two are three. Moreover
\[
 \gcd W_F(G,3)=D(\operatorname{char}F)
\]
for every field $F$. For unrestricted codes in base $b\ge2$,
\begin{equation}\label{cod:composite}
 \gcd W^{\mathrm{all}}_b(G,3)
 =\operatorname{lcm}_{p\mid b}
 \frac{D(p)}{\gcd(D(p),v_p(b))}.
\end{equation}
An lcm with a zero term is zero. In particular the prime-alphabet value is $D(p)$. The excess over length $3s$ is bounded uniformly in the width, the field and the alphabet. The construction is effective from the data in Theorem~\ref{clk:main}.
\end{theorem}
\begin{proof}
Take the system $P$ of Theorem~\ref{clk:main}, the directed graph $G_P$ of Theorem~\ref{cod:directed} and $G=S(G_P)$. The triangles give the lower bound for both models by fixing all messages off a triangle. For each field, Proposition~\ref{cod:uniform} supplies the upper bound $3s+6m+3$ at $s\ge m(m-1)$ with $m$ depending only on $G_P$. For smaller widths transmit every message separately, giving a uniform bound since only finitely many widths are involved. For arbitrary base $b$ decompose one letter as a tuple of $v_p(b)$ letters over each $\mathbb F_p$ for $p\mid b$. Use the linear codes at width $s$ separately on each of these components, padding to the same length, and combine each transmitted tuple into one base-$b$ letter. This gives exactly the same overhead bound. In particular all the limiting rates are three.

For any field $F$ the exact linear widths of $G$ belong to $\mathcal M_F(P)$ by Lemma~\ref{cod:symback} and Theorem~\ref{cod:directed}. Conversely if $t>0$ belongs to $\mathcal M_F(P)$, so do $3t$ and $4t$ by block sums. Both give exact widths of $G_P$. Proposition~\ref{cod:uniform} then gives four widths of $G$,
\[
 3mt,\quad 3(m+1)t,\quad 4mt,\quad 4(m+1)t.
\]
Their gcd is $t$. Hence the gcd over $G$ divides every such $t$ and equals $\gcd\mathcal M_F(P)$. If there is no positive $t$, the inclusion alone gives the assertion. This argument works over $\mathbb Q$ itself, with no number-field factor. In particular the rational models from the matrix-unit option of Theorem~\ref{clk:main} do not have to be specialized or transported to larger fields to compute the gcd.

Now write $e_p=v_p(b)$. For any positive unrestricted success at width $s$, apply Lemma~\ref{cod:symback} and Theorem~\ref{cod:directed} with $q=b^s$. They imply
\[
 e_ps\in\mathcal M_{\mathbb F_p}(P)\qquad(p\mid b).
\]
Thus $D(p)\mid e_ps$ for every such prime. If any $D(p)$ vanishes, no positive width works. Otherwise these conditions say that the lcm in \eqref{cod:composite} divides $s$.

Conversely, take a sufficiently large multiple $s$ of this lcm. For each $p\mid b$ the positive integer $e_ps$ is then a sufficiently large multiple of $D(p)$. The linear width monoid of the \emph{undirected} graph over $\mathbb F_p$ contains all such integers by its gcd, as just proved. Identify a word of length $s$ in base $b$ with a tuple of prime-field words of lengths $e_ps$. The linear codes on the components have lengths $3e_ps$, so their product uses at most $b^{3s}$ values. This proves the formula. Notice that the product here uses a single width $e_ps$ at each prime. Running $e_p$ separate codes at width $s$ would impose a potentially stronger divisibility requirement.
\end{proof}

For example, if $D(2)=6$ and $D(3)=10$ then the eventual divisor in base $12=2^2\cdot3$ is $\operatorname{lcm}(3,10)=30$. In base $4$ it is $3$, whereas for linear codes over $\mathbb F_4$ it is $6$. This difference at a prime power is compatible with the coincidence over prime alphabets. The unrestricted code can use the entire word as a vector over the prime field. The field-linear code must satisfy the width constraint in the original coefficient field.

\section{Matrix equations and symmetric interference over rings}\label{rat:rings}

The next arguments use two changes of graph. The first makes interference symmetric at rate three. The second changes the target rate. We need to know how each construction affects individual widths, even when the coefficient ring has nilpotents. We give the details because reductions of an equation to the residue fields can lose precisely the arithmetic measured by its width.

In this section and the next, $R$ is a nonzero commutative ring with identity. We call it semilocal when it has only finitely many maximal ideals. A fit over $R$ uses free message and broadcast modules and imposes both encoder and decoder identities
\[
 D_iE_i=I_t,\qquad D_iE_j=0\quad(j\in J_i).
\]
Here $E_i:R^t\longrightarrow R^\ell$ is a column block, $D_i$ is a row block in the opposite direction, and $J_i$ comprises the other unknown messages. All edge lists below specify interference. Write $L_R(G,t)$ for the least $\ell$ and
\[
 W_R(G,r)=\{0\}\cup\{t>0:rt\in\mathbb Z,\ L_R(G,t)\le rt\}.
\]
Padding the broadcast allows us to work at length exactly $rt$ for positive members. The application will always have lower bound $rt$. In discussing the role of coefficient rings, compare the capacity results for network coding in \cite{RATCZ}. Here the finite block size is part of the invariant.

We use the following elementary facts throughout. A square matrix over $R$ with a one-sided inverse is invertible by determinants. An element is a unit if and only if it survives in every residue field at a maximal ideal. If $R$ is semilocal, a finite projective module of constant rank $d$ is free. Indeed, use the Chinese remainder theorem to choose $d$ elements inducing bases at all maximal ideals. The resulting map from $R^d$ is surjective by Nakayama's lemma applied locally to its cokernel. It splits by projectivity. Its kernel is finitely generated and has zero fiber at each maximal ideal, hence is zero. In particular any split column block in $R^{3t}$ can be completed to a basis over a semilocal ring. A column block is split if it has a left inverse.

\subsection{A directed diagram at the original width}

\begin{proposition}[Exact matrix diagram]\label{rat:diagram}
For every finite system $\mathcal E$ of noncommutative polynomial equations over the integers there is an effective directed single-unicast instance $D$ with the following properties over every semilocal $R$.
\begin{enumerate}
\item $L_R(D,s)\ge 3s$, and $s>0$ belongs to $W_R(D,3)$ exactly when $\mathcal E$ has a solution in $M_s(R)$ with unit $I_s$.
\item Evaluate all arithmetic operations exactly and allow a discrepancy only at each final comparison of two outputs. If each such discrepancy factors through a single free coordinate, then $L_R(D,s)\le 3s+1$.
\end{enumerate}
The reverse construction in the first assertion recovers an encoded solution up to simultaneous similarity.
\end{proposition}

\begin{proof}
We adapt the incidence construction of \cite[Section 3]{GanzG}. In a fit at length $3s$ call the image of a split block a point. A separate occurrence of a point is provided for every test. The occurrence has its own decoder and is linked to the other occurrences by equality tests. We first detail what these statements mean in terms of receivers.

\paragraph{Identifying occurrences.}
For occurrences $P,Q$ introduce fresh demands $A,B$ with
\[
 J_A=\{P,Q\},\qquad J_B=\{A,P,Q\}.
\]
The columns of $P,A,B$ form a basis, since the stacked decoders multiply them to a block triangular matrix with identity diagonal. The same holds for $Q,A,B$. In these bases the joint kernel of the last two rows is exactly $P$ and exactly $Q$. Conversely, if the points agree choose complementary blocks and dual rows. Joining the occurrences in a chain therefore implements equality without changing their own requests.

\paragraph{Basis and span tests.}
For a basis test on $P,Q,S$ put $J_Q=\{P\}$ and $J_S=\{P,Q\}$. The same triangular argument works, and the dual rows give the converse. For a span test on $P,Q,S$ add a private demand missing all three. Whenever $P,Q$ together extend to a basis, the test forces $S\subseteq P+Q$. To see this, the private row kills $P+Q$ and maps onto $R^s$. Its induced square matrix on the remaining block is invertible, so its kernel equals $P+Q$. Conversely a complementary block works. All unused demands have empty interference lists. The basis test also proves the length lower bound by reducing to a residue field.

\paragraph{Coordinates.}
Require the following triples to be bases,
\[
 (H,V,O),\quad(H,V,I),\quad(H,V,J),\quad(I,O,V),\quad(J,O,H),
\]
and impose $I\subset H+O$, $J\subset V+O$. Take the first triple as coordinates. The other tests make both allowed components of $I$ and both allowed components of $J$ invertible. Choosing bases gives
\[
 H=(1,0,0),\quad V=(0,1,0),\quad O=(0,0,1),\quad
 I=(1,0,1),\quad J=(0,1,1).
\]
Triples here denote vertically stacked blocks, with $1=I_s$. A point in $H+O$ completing $H,V$ to a basis is uniquely of the form $X(A)=(A,0,1)$ as a column image. The remaining changes of frame preserving all five marked points are simultaneous changes of basis on the three coordinates. Indeed a block diagonal change preserving $I,J$ has all three diagonal blocks equal.

\paragraph{Arithmetic.}
Require a new point to lie in each of the two sums indicated at the corresponding line below. Each intersection is exactly the displayed column image. We use fresh occurrences, including when a summand happens to agree with a previously used wire.
\[
\begin{aligned}
 D_*&=(H+V)\cap(I+J)=(1,-1,0),\\
 Y(B)&=(X(B)+D_*)\cap(O+V)=(0,B,1),\\
 F_*&=(X(A)+V)\cap(Y(B)+H)=(A,B,1),\\
 X(A+B)&=(F_*+D_*)\cap(O+H),\\
 D_A&=(J+X(A))\cap(H+V)=(A,-1,0),\\
 X(AB)&=(Y(B)+D_A)\cap(O+H).
\end{aligned}
\]
In the first and fifth lines the last component vanishes, so the two input coefficients sum to zero. In the second line the first component vanishes, fixing the coefficient of $D_*$ to be minus $B$ applied to the last component. The third line fixes both upper components from the last. For the fourth line, a coefficient $z$ at $F_*$ requires coefficient $Bz$ at $D_*$ to cancel the middle component. The last line similarly uses $Bz$ at $D_A$, giving $ABz$ in the first coordinate. Thus the order of the two factors is fixed.

All pairs in these sums extend to bases. For instance $J,X(A)$ project invertibly to the second and third coordinates, and the same pair of coordinates works for $Y(B),D_A$. For $X(A),V$ use the second and third, and for $Y(B),H$ the first and third. The pairs with $D_*$ and a wire having last component $1$ project invertibly to the last two coordinates. The remaining pairs are coordinate pairs or $I,J$, which project invertibly to the first two coordinates. A split point contained in one of the displayed intersections must fill it, by the one-sided inverse criterion applied to its coefficient in the displayed block.

Use $O,I$ for the constants zero and one. Subtraction is imposed by reversing addition. Compare $X(A)$ with $X(B)$ by requesting $X(B)\subseteq X(A)+V$, which says $A=B$. These operations give all integer polynomial equations. Conversely every solution supplies all the displayed points and the required rows, with independent choices for private completions.

\paragraph{One spare coordinate.}
First omit the final comparisons but keep all their occurrence links. At a comparison with $B-A=uv$ for a column $u$ and a row $v$, assign the private demand the column $H$. Give the compared occurrence of $X(B)$ the extra row $v$ in the enlarged ambient module, and give the private demand decoder
\[
 (1,\ 0,\ -A,\ -u).
\]
It kills $V,X(A)$ and the modified $X(B)$, and decodes $H$. Put zero in the extra coordinate of every other column except the designated occurrences at the other comparisons. All earlier rows, including those checking equality of occurrences, are extended by zero. Occurrences in different comparisons are disjoint, so one common coordinate suffices.
\end{proof}

\subsection{Symmetric interference without increasing the width}

\begin{theorem}[Uniform symmetrization]\label{rat:sym}
Let $D$ be a directed instance with $n\ge1$ messages and $d$ ordered interference pairs. The undirected instance $S(D)$ of \cite[Proposition 18]{NunP}, constructed in \cite[Section 6]{NunT}, has $200n+8d$ vertices. Every vertex belongs to an interference triangle and has at most four interferers. For each semilocal ring $R$,
\[
 W_R(S(D),3)\subseteq W_R(D,3).
\]
If every residue field of $R$ at a maximal ideal has cardinality greater than $6n+3$, then for all $s>0$ and $h\ge0$
\[
 L_R(D,s)\le 3s+h\quad\Longrightarrow\quad
 L_R(S(D),s)\le 3s+3h .
\]
In particular the inclusion is equality under this cardinality hypothesis.
\end{theorem}

The forward assertion uses a size threshold independent of the width, the excess $h$, and the number of maximal ideals. Two choices in the field argument require attention. The common pairing must meet many conditions at once. The private matrices must avoid roots that can occupy a whole small field when the width is large. We handle the latter problem inside a commutative matrix algebra.

\begin{proof}
Use the graph described in Section~\ref{cod:three}, with eleven private vertices for each principal request and then a cycle of positions splitting its incidences. Before splitting there are $12n$ vertices and $19n+d$ edges. The first term in the edge count comes from the nineteen edges per request involving only its own principal and private vertices. For a vertex of degree $d_i$ there are $d_i+1$ positions including the spare one. Thus the final count is $4(12n+2(19n+d))$ and the degrees at $M_k,L_k,P_k,Q_k$ are bounded by $4,3,4,4$, respectively. Every vertex is covered by a triangle.

\paragraph{Undoing the graph at equality.}
In a length-$3s$ fit every triangle has a basis of columns, with the three decoders as its dual. Thus each of $M_k,M_{k+1},L_k$ has image equal to the joint kernel of the rows at $P_k,Q_k$, and decoder kernel equal to the sum of the columns at $P_k,Q_k$. Around the cycle, all representatives of the old vertex have identical images and identical decoder kernels. This yields a fit before the incidence splitting.

Use letters also for the corresponding column images. The triangle $V,B,C$ gives $X_j\subseteq B+C$ by the row of $V$. Likewise $Y_j\subseteq X_j+O_j$ by the row of $Z_j$. Consequently $B+C+O_1+O_2$ contains the triangle $Y_1,Y_2,C$ and spans the ambient module. The row of $U$ kills $C,O_1,O_2$ and is surjective. Its product with the column block of $B$ is therefore a surjective square matrix, hence invertible. Normalize this row as the decoder of $B$. It kills all of $J_B$ and keeps the original principal columns up to choice of bases. This proves the reverse assertion without cardinality conditions.

\paragraph{A common pairing.}
Take a fit of $D$ padded to length $3s+h$. Put $a=s+h$ and add two common free summands of rank $h$ to the broadcast module to obtain $E$ of rank $3a$. For a request let $B^+$ be its demand image plus the first new summand and $P$ the kernel of its old decoder plus the second. Then
\[
 E=P\oplus B^+,\qquad \operatorname{rank}P=2a,\qquad
 \operatorname{rank}B^+=a .
\]
All original interfering columns are in $P$. The modules are free by the preliminary observations.

We seek a common isomorphism $\phi:E\to E^\vee$. Require $\phi(P)$ to pair perfectly with $P$ and set $D_0=\operatorname{ann}(\phi(P))$, where the annihilator consists of the vectors killed by every indicated row. Then $E=P\oplus D_0$. Let $A$ be the projection of $B^+$ to $P$ along $D_0$. Require this projection to identify $B^+$ with a rank-$a$ summand $A$, and require $\phi(B^+)$ to pair perfectly with each of $A,D_0,B^+$. Also require $\phi$ of every original demand image to pair perfectly with that image.

Over a finite residue field of order $q$ sample a uniformly random matrix for $\phi$. A uniform square matrix of any positive size is singular with probability at most $1/(q-1)$, by exposing successive columns and summing the probabilities that the next column lies in the span so far. Apply this first to the full matrix. For one request, in a basis adapted to $P,B^+$, expose the rows of $\phi(P)$. Their restrictions to $P$ form a uniform square matrix. Their restrictions to $B^+$ form an independent rectangular matrix. Require that its first $a$ rows form an invertible square matrix. This ensures $B^+\cap D_0=0$ and gives the desired rank of $A$. The two tests together cost at most $2/(q-1)$ in failure probability. Conditional on these rows, $A,D_0$ are fixed and the rows of $\phi(B^+)$ are still uniform. Each of the three desired pairings gives a uniform square matrix marginally. The original demand image test has failure probability at most $1/(q-1)$ unconditionally. Thus the union bound for all failures is
\[
 \frac{1+6n}{q-1}<1.
\]
No independence between different requests is used.

Over an infinite field the same successive choices show that the conditions for each request define a nonempty open set in the affine space of matrices. Indeed the projections involve only inversion of the pairing on $P$, and for fixed first rows passing both tests the remaining three determinant polynomials are individually nonzero. A product of finitely many nonzero polynomials over an infinite field has a nonvanishing value. This also imposes the original demand tests and invertibility of $\phi$.

Choose the common pairing by lifting the residue matrices simultaneously entry by entry. All the required inversions are then valid over $R$. More explicitly the perfect pairing on $P$ defines the projection along $D_0$, and the projected $a$ columns from $B^+$ pair by a unit determinant with $\phi(B^+)$. In particular $A$ is a free summand,
\[
 P=A\oplus C_0,\qquad C_0=P\cap\operatorname{ann}(\phi(B^+)).
\]
The two projections of a basis of $B^+$ give bases of $A,D_0$. Use coordinates $A,C_0,D_0$. The column of $B^+$ has blocks $(1,0,1)$ and the rows of $\phi(B^+)$ normalize to $(1,0,K)$ with $K,1+K$ invertible, by the two pairings with $D_0$ and $B^+$.

\paragraph{Private parameters over a small residue field.}
We claim that some polynomial $f\in R[z]$ makes $T=f(K)$ satisfy
\begin{equation}\label{rat:avoid}
 T,\qquad T-1,\qquad T+K,\qquad T^2+K
 \quad\text{invertible}.
\end{equation}
In one residue field factor the minimal polynomial of the reduced $K$ into powers of distinct irreducibles. For each distinct factor work in the field obtained by adjoining its root $x$. Choose a value different from $0,1,-x$ and the at most two roots of $z^2=-x$. This is possible by the cardinality assumption. Combine the values modulo the distinct factors by the polynomial Chinese remainder theorem. Each tested polynomial is coprime to the entire minimal polynomial, including its repeated factors, so its evaluation is invertible by B\'ezout's identity. Pad the lists of coefficients at the finitely many maximal ideals with zeros to a common length and lift them to $R$. This proves \eqref{rat:avoid}.

\paragraph{Checking both directions.}
Set $R_1=T$, $R_2=-T^{-1}K$. Use the table of \cite[Section 6.2]{NunT} in the following form, with $S=R_j$ for the last four rows. Column triples are stacked vertically.
\[
\begin{array}{c|c|c}
 &\text{column}&\text{row}\\ \hline
 B^+ &(1,0,1)&(1,0,K)\\
 C   &(0,1,0)&(0,1,0)\\
 U   &(0,0,1)&(0,0,1)\\
 V   &(K,0,-1)&(1,0,-1)\\
 X_j &(1,1,1)&(1,S-1,K)\\
 O_j &(S-1,-1,0)&(S-1,1-S,0)\\
 Y_j &(S,0,1)&(S,0,K)\\
 Z_j &(K,K,-S)&(1,S-1,-S)
\end{array}
\]
All entries commute since they belong to the commutative algebra generated by $K$ and $T^{-1}$. On $X_jO_j$ the two products cancel by $S-1+1-S=0$. On $X_jZ_j$ they vanish by $K+(S-1)K-KS=0$ and $1+S-1-S=0$. On $O_jZ_j$ the first two coordinates cancel, and on $Z_jY_j$ the products reduce to $S-S$ and $SK-KS$. On $Y_1Y_2$ both vanish by $R_1R_2=R_2R_1=-K$. The remaining private edges are coordinate zeros or cancellation of opposite blocks. In the original ambient coordinates the row of $U$ kills $P$ and the column of $U$ is killed by $\phi(P)$. This verifies both directions on each edge to an original interferer, whose assigned rows come from the common $\phi$.

The last four diagonal products are $S+K$, $S(S-1)$, $S^2+K$, $S(S+K)$. For $S=T$ these are units by \eqref{rat:avoid}. For $S=-T^{-1}K$ use
\[
 S-1=-T^{-1}(K+T),\quad S+K=(1-T^{-1})K,\quad
 S^2+K=T^{-2}K(K+T^2).
\]
The first four diagonal products are invertible by construction. Retain the original width-$s$ principal columns and their assigned rows under $\phi$. For each private pair normalize its rows and restrict to $s$ matching basis columns and dual rows. All edge zeros survive.

Finally give $M_k,L_k$ the corresponding old pair. In the free kernel of the normalized decoder choose two disjoint basis blocks of size $s$ for $P_k,Q_k$, and use the associated rows dual to the completed basis. This implements the incidence splitting in the same ambient rank $3s+3h$.
\end{proof}

\section{Changing the rate at every width}\label{rat:sec}

We now prove a transfer that preserves the \emph{entire} set of widths up to the denominator. The rank inequalities and the graph are due to Nunley \cite[Sections 5 and 6.4]{NunT}. The point for us is the exact recovery over the original ring. To see the issue, a matrix with all entries in the maximal ideal of a local ring can have zero residue rank but nonzero image. We use two simultaneous rank calculations before we take any quotient.

\begin{theorem}[Denominator scaling]\label{rat:scale}
Let $r>2$ be rational with reduced denominator $b$. From any nonempty undirected instance $G$ in which every vertex belongs to an interference triangle, one can effectively construct a single undirected instance $H$ satisfying, for every semilocal ring $R$,
\begin{align}
 L_R(H,t)&\ge rt &&(t\ge1),\label{rat:low}\\
 L_R(H,bs)-rbs&\le L_R(G,s)-3s &&(s\ge1),\label{rat:up}\\
 W_R(H,r)&=bW_R(G,3).\label{rat:width}
\end{align}
The lower bound also holds for unrestricted codes over every finite alphabet. In particular if the binary linear rate of $G$ is three then the unrestricted limiting rate of $H$ is $r$.
\end{theorem}

\subsection{Adding whole units}

A vertex interfering in both directions with every other vertex is an isolate in the side-information graph. Adding $h$ such vertices, also interfering with each other, increases the minimum length by $ht$ over $R$. The upper bound sends these messages separately. For the reverse, stack their rows and concatenate their columns. Their product is the identity of size $ht$. The kernel of the stacked rows is a projective module of constant rank $\ell-ht$, so is free. All old columns lie in it, and restricting the old rows recovers a fit in this rank.

For an unrestricted broadcast on an alphabet of size $m$, the ranges obtained by fixing the new messages in different ways are disjoint, because each new receiver knows nothing. Each range supports the old problem. Thus their required total size is at least $m^{ht}$ times the minimum old range size. Separate transmission gives equality. In particular an integer $r\ge3$ needs only $r-3$ added isolates, since the input has an interference triangle.

Otherwise write
\[
 r=h+q,\qquad q=2+a/b,\qquad 0<a<b,\qquad
 e=1/b,\qquad k=a+2 .
\]
First add $a-1$ isolates to $G$, forming $G'$. Every vertex of $G'$ lies in an interference clique of size $k$, called a frame. For each old vertex choose one such frame through it. We construct $H_0$ at rate $q$ and finally add $h$ isolates to get $H$.

\subsection{Rank inequalities with prescribed requests}

We describe a directed list of requests, after which all interference is made symmetric. Write $g$ for an increasing submodular function of sets of vertices with $g(\varnothing)=0$ and singleton values one. Write $g(S\mid T)=g(S\cup T)-g(T)$, using commas for unions. A request at $i$ with interference list $J$ imposes
\[
 g(i\mid J)=1 .
\]
This condition implies all requests with smaller lists by submodularity. Hence a witness for the symmetrized lists is also a witness for the original ones.

For a field fit take normalized dimensions of sums of column images, dividing by the width $t$. A decoder splits off its own image from the interfering sum. For a zero-error broadcast $Y$ on independent uniform messages $X_i$ of alphabet size $m^t$, one may instead use
\[
 g(S)=\frac{\mathsf H(Y\mid X_{S^c})}{t\log m},
\]
where the same logarithm base is used for entropy. Indeed the numerator is the joint entropy of $Y,X_{S^c}$ minus a modular function, so it is submodular in $S$ by complementation. Conditioning gives monotonicity, and the empty value is zero for deterministic broadcasts. Each required increment is the conditional mutual information between $X_i$ and $Y$ given the messages outside $J\cup\{i\}$. The demand is independent of these messages and recovered from them and $Y$, so the increment is one. Singleton values follow by revealing all other messages. In both models $g$ on the full set is at most the ratio of length to width.

\paragraph{Caps.}
Suppose the full rank is $q-\delta$ with $\delta\ge0$. A cap of size $x$ on a nonempty list $S$ uses private vertices to force
\begin{equation}\label{rat:cap}
 g(S)\le1+x-\delta .
\end{equation}
It makes no request on the vertices of $S$. We keep track also of a realization property. Use a frame of $2b+a$ blocks, each of width $s$, with identity diagonal products and all off-diagonal products zero. A vertex will be assigned a set of $b$ blocks, concatenating its columns and stacking its rows in the same order. If the union for $S$ uses at most $b+bx$ blocks, the cap must extend to such assignments with disjoint sets on each new interference edge. All cap sizes used have denominator dividing $b$.

For $x=a/b$ take a single new demand missing $S$. Its increment gives \eqref{rat:cap} and there are at least $b$ unused blocks. For the recursive step suppose $x,y,w$ are available, put $z=\ell w$ for a nonnegative integer $\ell$, and suppose
\[
 v=x+y+z-1,\qquad 0\le v\le\min(x,y).
\]
Introduce $L,R_*$, put caps $x,y$ on $(S,L),(S,R_*)$, respectively, and take a walk of $\ell$ steps from $W_0=L$ through new vertices $W_i$ with a cap $w$ on each consecutive pair. Have $R_*$ miss $W_\ell$. All remaining unassigned requests have empty lists. The rank of $R_*,W_\ell$ is two and the walk adds at most $z$ to $L,R_*$. Hence
\[
 g(L,R_*)\ge2-z,\qquad
 g(S)\le g(S,L)+g(S,R_*)-g(L,R_*)\le 1+v-2\delta .
\]
This implies the required inequality with $v$.

For the realization, measure block counts in units of $b$ blocks. Enlarge the tested union to size $1+v$ and partition it into $Z,X,Y$ of sizes $z,x,y$. Take disjoint extra lists $E_L,E_R$ outside it of sizes $1-z-y$ and $1-z-x$. These sizes are $x-v,y-v$, respectively, and the total size used is $2-z$. Put
\[
 L=Z\cup Y\cup E_L,\qquad R_*=Z\cup X\cup E_R .
\]
The two unions with $S$ have size at most $1+x,1+y$. At every step replace a fresh part of size $w$ of $Z$ by unused blocks outside $L\cup R_*$. The last set is disjoint from $R_*$ and at most two units in all are needed. Each subsidiary cap extends independently, since its new vertices are private.

This recursion reaches $e$. In integer numerators let $c$ be the smallest positive member of the closure starting from $a$. For $x=a$ and $x=c$ choose $m$ largest with $x+mc\le b$. Use arms of numerator $x,c$ and $m$ steps of numerator $c$. The resulting numerator $x+(m+1)c-b$ is positive and at most $c$, so it equals $c$. Thus $c$ divides both $b-a$ and $b-c$, forcing $c=1$. The closure is effective since all numerators are bounded by $a$ and one need only try step totals at most $b$.

\paragraph{Two anchors.}
Take two vertices $U,V$ and set $\mathcal T=\{U,V\}$. From $U$ take two steps of cap $e$ with fresh vertices. Have $V$ miss the final vertex. As in the preceding walk,
\[
 g(\mathcal T)\ge 2-2e .
\]
For each vertex $i$ of $G'$ introduce $A_i,B_i,A'_i,C_i$. Put a path of $b-1$ steps between $A_i,B_i$ and another between $A'_i,C_i$. Internal vertices are private. Each pair of consecutive vertices receives a cap $e$, adjoining $U$ to the first capped list and $V$ to the last. For $b=2$ both anchors belong to the one list. Have $C_i$ miss $A_i$. Have $B_i$ miss $A_j$ for $j$ in the old list $J_i$ of $i$. Each vertex still lacking a request gets an empty list. Complete every directed interference pair to an undirected edge. This defines $H_0$.

Successive capped lists along a path from $X$ to $D$ share a vertex of rank one. Submodularity therefore gives
\[
 g(\mathcal T,X,D)\le1+(b-1)(e-\delta)=2-e-(b-1)\delta.
\]
The pair $A_i,C_i$ has rank two. Consequently
\[
 2\le g(\mathcal T,A_i,C_i)
 \le g(\mathcal T,A_i)+g(\mathcal T,C_i)-g(\mathcal T)
 \le 2-2(b-1)\delta.
\]
This forces $\delta=0$ and proves the lower bound $q$ for every feasible rank function. In case of equality we have
\begin{equation}\label{rat:anchor}
 g(\mathcal T)=2-2e,\qquad
 g(\mathcal T,A_i)=g(\mathcal T,A_i,B_i)=2-e .
\end{equation}
This proves \eqref{rat:low} by the entropy argument, and by passage to any residue field for ring fits.

\subsection{The forward fit}

Start with a width-$s$, length-$l$ fit for $G'$. Add two lists $P=(p_1,\ldots,p_{b-1})$ and $Q=(q_1,\ldots,q_{b-1})$ of exterior rank-$s$ coordinate summands, with their dual rows. Extend the old columns and rows by zero. In each chosen frame the $k$ original blocks together with $P,Q$ supply exactly $2b+a$ blocks with the pairings required above, because interference was symmetric. Distinct frames may share blocks and no common basis across the frames is needed.

Write $x_i$ for the old block of $i$ and $c_i$ for any different block of its frame. Assign
\[
\begin{aligned}
 U&=P\cup\{q_1\}, & V&=Q\cup\{p_{b-1}\},\\
 A_i&=P\cup\{x_i\}, & B_i&=Q\cup\{x_i\},\\
 A'_i&=P\cup\{c_i\}, & C_i&=Q\cup\{c_i\}.
\end{aligned}
\]
In the two steps from $U$ replace $q_1$ and $p_{b-1}$ in succession by two distinct old blocks of one frame. The final list is disjoint from $V$. For either path take $x=x_i$ or $x=c_i$ and at position $j$ use
\[
 \{x\}\cup\{q_1,\ldots,q_j\}\cup\{p_{j+1},\ldots,p_{b-1}\}
 \qquad(0\le j\le b-1).
\]
Consecutive lists use $b+1$ blocks together and include the required anchors at the two ends. Thus each cap extends. The edge $C_iA_i$ uses disjoint sets within a frame. On $B_iA_j$ the exterior lists are disjoint and the old blocks have zero cross products in both directions, even if the two chosen frames differ.

This gives width $bs$ and length $l+2(b-1)s$ on $H_0$. The first $a-1$ isolates cost $(a-1)s$ and the last $h$ cost $hbs$. Since
\[
 (a-1)s+2(b-1)s+hbs=rbs-3s ,
\]
we obtain \eqref{rat:up} and the forward inclusion in \eqref{rat:width}.

\subsection{Reconstruction in the presence of nilpotents}

Suppose $H$ has a fit of length $rt$ and width $t>0$. Removing the last isolates gives a fit of $H_0$ of length $qt$. Integrality implies $t=bs$. Use the same names for vertices and column images and put $T=U+V$. We will split off $T$ and recover width $s$.

\paragraph{Two ranks over an Artinian local ring.}
First let $R$ be Artinian local. For a list $I$ of columns write $E_I$ for their concatenation. Use the two functions
\[
 g_{\rm res}(I)=
 \frac{\operatorname{rank}_{R/\mathfrak m}(\overline E_I)}{t},
 \qquad
 g_{\rm len}(I)=
 \frac{\operatorname{length}_R(\operatorname{im}E_I)}
      {t\,\operatorname{length}_R(R)}.
\]
The first uses reduction of the matrix itself. The second uses the composition length of its actual image. Additivity of length on short exact sequences implies submodularity, since the sum of images from the intersection of two lists lies in the intersection of their sums. The decoder is a retraction on the demanded column and kills its interferers, so the demanded increment is one for both functions. They have full rank at most $q$, hence \eqref{rat:anchor} holds for each of them.

If a matrix has residue rank $j$ and its image has length $j\operatorname{length}_R(R)$, pivot on a unit minor of size $j$. After invertible changes the matrix has the form
\[
 \begin{pmatrix}I_j&0\\0&Z\end{pmatrix}.
\]
Its residual image $\operatorname{im}Z$ has length zero, so $Z=0$. Thus the matrix has a split free image of rank $j$ and its minors of order $j+1$ vanish. In particular $T$ and $T+A_i$ are split of ranks $(2-2e)t$ and $(2-e)t$. Equality of lengths implies $B_i\subseteq T+A_i$.

We need one further matrix. Write $D$ for the row of $B_i$. For any old interferer $j\in J_i$, the row kills $A_j$. Such a $j$ exists by the frame condition. The image $D(T)$ is a quotient of $(T+A_j)/A_j$, hence has length at most $(1-e)t\operatorname{length}_R(R)$. On the other hand $D(T+A_i)$ is the whole target because it contains $D(B_i)$. The additional contribution above $D(T)$ comes from $(T+A_i)/T$ and has length at most $et\operatorname{length}_R(R)$. The bounds agree, so
\[
 \operatorname{length}_R D(T)=(1-e)t\operatorname{length}_R(R).
\]
Applying the argument to the reduced fit gives residue rank $(1-e)t$ for the matrix $D[E_U\ E_V]$. It too has split image. This last step ensures that passing to the quotient by the anchors preserves actual decoding equations.

\paragraph{Descending the minors.}
Only finitely many coefficients occur in the fit. For a general semilocal $R$ let $R_0$ be the subring they generate over the integers. The exact identities hold in $R_0$. This ring is Noetherian, and at every maximal ideal $\mathfrak n$ and every positive integer $m$ the ring
\[
 (R_0)_{\mathfrak n}/\mathfrak n^m(R_0)_{\mathfrak n}
\]
is Artinian local. Apply the preceding argument to the same matrices there. For the matrices spanning $T$, $T+A_i$, $T+A_i+B_i$ and $D(T)$, every minor of order one larger than its specified rank vanishes in every such quotient. By Krull's intersection theorem \cite[Tag 00IP]{RATStacks} each minor vanishes in $(R_0)_{\mathfrak n}$. Since this holds at every maximal ideal the minor vanishes in $R_0$, hence in $R$. This passage avoids any separation assumption for the maximal-ideal filtrations of $R$ itself.

At each maximal ideal of $R$ the residue ranks have the indicated values by the field argument. Pivot locally on a maximal unit minor. The larger minors force the remaining block to vanish. Therefore each matrix has a locally split image of constant rank. Globally its cokernel is finitely presented and locally free, hence projective \cite[Tag 00NX]{RATStacks}, and its image is a summand. These modules are free by semilocality. The inclusion $T+A_i\subseteq T+A_i+B_i$ is equality, since the two summands have identical residue images and Nakayama's lemma applies to the quotient locally.

\paragraph{Recovering the old rows.}
The quotient by $T$ is free of rank
\[
 qt-(2-2e)t=(a+2)s=ks .
\]
The projected module $(T+A_i)/T$ is a summand of rank $s$. The row of $B_i$ induces a map
\[
 R^{qt}/T \longrightarrow R^t/D(T)
\]
which vanishes on all projected $A_j$ for $j\in J_i$. Its restriction to $(T+A_i)/T$ is surjective because $B_i\subseteq T+A_i$. Source and target of this restriction are free of the same rank $s$, so it is an isomorphism. Choose bases in the projected columns, and normalize these induced rows. We have obtained a width-$s$ fit of $G'$ in rank $ks$. Removing the first $a-1$ isolates gives length $3s$ on $G$.

This proves the reverse inclusion in \eqref{rat:width}. Finally, if binary fits approach three on $G$, \eqref{rat:up} gives binary fits approaching $r$ on $H$. For an alphabet of size $m$ one can repeat a binary fit until its width is $u$, inject messages of width $\lfloor u/\log_2 m\rfloor$ into the corresponding binary blocks, and map the binary broadcast of length $l$ into $\lceil l/\log_2 m\rceil$ symbols. The rounding loss vanishes with repetition. This completes the proof of Theorem~\ref{rat:scale}.

\subsection{Classification at all rational thresholds above two}

\begin{theorem}\label{rat:class}
Fix a rational $r>2$ of reduced denominator $b$. Among finite undirected graphs having limiting linear rate $r$ over every field, the functions
\[
 F\longmapsto \gcd W_F(H,r)
\]
which depend only on the characteristic are precisely $F\mapsto bD(\operatorname{char}F)$, for the functions $D$ in Theorem~\ref{clk:main}. Realizations may be chosen to have unrestricted limiting rate $r$ over every finite alphabet. They can have bounded excess over $rt$ uniformly in the width, field and finite alphabet, and are effective from the data specified in that theorem.
\end{theorem}

\begin{proof}
Every positive width under consideration is a multiple of $b$ by integrality of length. At prime $p$ enumerate finite lists of fits over $\mathbb F_p$ at widths $bs$ and lengths $rbs$. The gcd of the corresponding parameters $s$ divides $j>0$ for some nonempty list precisely when the normalized eventual divisor divides $j$. Indeed the subgroup generated by any set of integers is already generated by a finite subset. This gives the required enumeration. If the characteristic-zero gcd is positive, a finite list of rational fits realizes that gcd. Clearing denominators preserves the fits modulo all but finitely many primes, giving the second condition of Theorem~\ref{clk:main}.

Conversely, choose the undirected graph in Theorem~\ref{cod:main}. Its interference triangles cover all vertices, as is also clear from the incidence construction of Theorem~\ref{rat:sym}. Apply Theorem~\ref{rat:scale}. Equality \eqref{rat:width} gives the prescribed gcd, including the case of no positive success. Inequalities \eqref{rat:low} and \eqref{rat:up} give the limiting rates, with binary fits supplying the unrestricted upper bound. For the uniform estimate let $C$ bound the linear excess of the graph at three over all fields, as supplied by Theorem~\ref{cod:main}. At width $bs$ the excess remains at most $C$. At any other width round the input up to the next multiple of $b$ and append zeros, then retain only the required output coordinates. This increases the bound to $C+r(b-1)$. For an arbitrary alphabet of size $m$, identify a letter with a tuple of $v_p(m)$ prime-field symbols for each $p\mid m$. Use one width-$t$ fit for each such coordinate, padding the broadcasts to their common maximum length. Combining the outputs back into letters gives the same estimate.
\end{proof}

\begin{remark}
The qualification about dependence on characteristic concerns the numerical gcd. Over a field extension of finite degree $j$ one has
\[
 W_F(H,r)\subseteq W_{F'}(H,r),\qquad
 jW_{F'}(H,r)\subseteq W_F(H,r),
\]
by extending and restricting scalars. The two operations need not preserve the first attaining width. For example, if the positive widths over $F$ are precisely the multiples of $m$ and $\gcd(m,j)=1$, the inclusions imply equality of the two sets. If only the gcd $m$ is known, the same argument gives equality of gcds under the coprimality assumption. For $r$ nonintegral, the preceding theorem classifies linear widths. The unrestricted assertion concerns a limit and uses no converse for indivisible nonlinear alphabet sizes.
\end{remark}

\section{Characteristic powers and local equations of fits}\label{rat:local}

The denominator theorem also allows the coefficient ring to vary while the graph and the limiting rate stay fixed. In this section we first give an example where the exact widths detect the full characteristic of an Artinian ring. We then explain what part of the matrix equations survives in the local rings of the fit space.

\subsection{Characteristic in the eventual divisor}

\begin{theorem}\label{rat:weyl}
For every rational $r>2$ of reduced denominator $b$ there are one undirected graph $H$ and constants $C,Q$ such that over every semilocal $R$
\[
 rt\le L_R(H,t)\le rt+C\quad(t>0),\qquad
 \gcd W_R(H,r)=b\,\operatorname{char}R .
\]
If every residue field at a maximal ideal has more than $Q$ elements, the whole monoid $W_R(H,r)$ is $b(\operatorname{char}R)\mathbb N_0$, with the convention $0\mathbb N_0=\{0\}$.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{rat:diagram} to the Weyl relation
\[
 AB-BA=I_s .
\]
The trace identity over a commutative ring forces $s\cdot 1_R=0$. For the converse use the free module with basis $1,x,\ldots,x^{s-1}$. Take $A$ to be formal differentiation on this basis, and $B$ to be multiplication by $x$ with $Bx^{s-1}=0$. The commutator acts by one on degrees below $s-1$ and by $-(s-1)$ on the last basis vector. Thus the discrepancy from the identity factors through the last coordinate and vanishes when $s\cdot 1_R=0$. Use the comparison $AB=BA+I_s$, so only its last equality can have an error. In characteristic zero no $s>0$ solves the equation.

Let $D$ be this directed diagram and $Q=6|V(D)|+3$. Pass to $S(D)$ by Theorem~\ref{rat:sym} and then to $H$ by Theorem~\ref{rat:scale}. The converses give the divisibility assertion independently of the residue fields. Under the cardinality hypothesis every positive multiple of $b\,\operatorname{char}R$ is attained, and at all widths $bs$ the length is at most $rbs+3$.

To remove the cardinality hypothesis, choose any integer $m$ with $2^m>Q$. At each maximal ideal prescribe a monic polynomial of degree $m$ over the residue field. At finite residue fields choose an irreducible of degree $m$, and at infinite ones choose $z^m$. Lift all coefficients simultaneously to a monic polynomial $f$ over $R$. The algebra $R'=R[z]/(f)$ is free of rank $m$ with the same characteristic as $R$. It is semilocal, since the extension is integral and the fiber at each maximal ideal has just one maximal ideal. Its residue fields have more than $Q$ elements. Any fit over $R'$ restricts to one over $R$ upon replacing each free coordinate by $m$ free coordinates using the displayed monomial basis.

If $\operatorname{char}R=n>0$, applying restriction at width $bn$ for each sufficiently large $m$ gives every sufficiently large multiple of $bn$. This proves the gcd formula. Fix one such extension degree $m$ depending only on $Q$, also in characteristic zero. At width $bms$ restriction gives excess at most $3m$. For any $t>0$ round up to the nearest multiple of $bm$, extend each input by zero and project the decoder outputs onto their first $t$ coordinates. The excess is bounded by $3m+rbm$.
\end{proof}

For example, the rings $\mathbb Z/p^j\mathbb Z$ have identical residue field and give the same limiting rate on this graph. The successive eventual divisors are $bp,bp^2,bp^3,\ldots$. Reducing every fit to its residue field would lose the distinction even for two consecutive terms. Another example is a product of two finite local rings. The characteristic of the product is the least common multiple of their characteristics. Here the least common multiple law on eventual divisors follows directly from taking the two fits coordinatewise at a common width.

\subsection{Recovering equations in local rings}

For an instance $H$ let $\mathcal F_{t,\ell}(H)$ be the affine scheme over $\mathbb Z$ defined by the entries of
\[
 D_iE_i-I_t,\qquad D_iE_j\quad(j\in J_i)
\]
in the independent entries of all row and column blocks of the indicated sizes. We retain the bases. This scheme parametrizes actual matrices and has no quotient by a group action.

\begin{theorem}[Retraction on germs]\label{rat:germ}
Fix $r>2$ rational of reduced denominator $b$. For any affine scheme $X$ of finite type over $\mathbb Z$ there are an undirected graph $H$ and a constant $Q$ with the following property. For every $K$-point $x$ of $X$ whose image has residue field of cardinality greater than $Q$ there is a $K$-point $y$ of $\mathcal F_{b,rb}(H)$ and there are maps of pointed Zariski germs over $\mathbb Z$
\[
 (X,x)\ \xrightarrow{\ \sigma\ }\ (\mathcal F_{b,rb}(H),y)\
 \xrightarrow{\ \rho\ }\ (X,x),\qquad \rho\sigma=\operatorname{id}.
\]
Here at a field-valued point the neighborhoods are taken around its image in the underlying scheme, and the maps respect the specified field-valued points. After base change to a field $K$ of size greater than $Q$ the retraction holds at every $K$-rational point of $X_K$.
\end{theorem}

\begin{proof}
Present $X$ by finitely many polynomial equations. Choose any ordering of the factors in each monomial and use the resulting noncommutative equations in Proposition~\ref{rat:diagram}. At scalar width the equations over commutative rings are precisely the defining equations of $X$. Apply Theorem~\ref{rat:sym} and then Theorem~\ref{rat:scale} to this diagram. Set $Q=6|V(D)|+3$ for the directed diagram $D$.

Use the coordinate functions in the local ring of $X$ at the image of $x$. The forward constructions there apply by the residue cardinality hypothesis. In the diagram choose the normalized frame and the specified arithmetic points. Choose the private completions and the common pairing as above. For the change of rate use the given block assignments and the two exterior lists. The resulting matrices define a morphism $\sigma$ on a neighborhood of the image of $x$. Indeed all their entries belong to a localization, and all finitely many polynomial identities in them hold after clearing finitely many denominators on some common neighborhood. Write $y=\sigma(x)$.

In the local ring of the fit scheme at the image of $y$ take its universal fit. Apply the reverse construction in Theorem~\ref{rat:scale}, undo the incidence splitting and the private tests in Theorem~\ref{rat:sym}, and read out the normalized frame of Proposition~\ref{rat:diagram}. This gives scalar entries satisfying the equations of $X$. These too give a morphism $\rho$ on a neighborhood. All chosen decompositions used in this procedure are split over the local ring, so their identities remain valid after evaluation at $y$.

We verify the composite before passing to residue fields. The forward construction adds to a fit of the directed diagram at scalar width a symmetric fit whose principal columns on the unsplit graph are exactly the given lines. Each cycle used in incidence splitting repeats those lines. When the rate is changed, the two anchors in the forward assignments together span precisely the two exterior lists. Quotienting by them leaves from $A_i$ the old column of $i$. Removing the added isolates discards only their separate coordinate summands in the forward model. For integral rates the last observation alone suffices. These identifications hold in the entire local ring, as the recovery uses sums, quotients and bases of the displayed split modules. In particular they hold after evaluating at $y$, proving that $\rho(y)=x$ and that the maps induce maps of the indicated pointed germs.

Now pull the reverse choices back along $\sigma$. The same identifications recover the input configuration over the local ring of $X$ up to an ambient basis change and changes of the generators of the individual lines. The normalization using $H,V,O,I,J$ removes this ambiguity at scalar width, since the remaining common conjugation is by a scalar unit. The recovered coordinates are therefore the original coordinate functions in the local ring, including any nilpotent parts. Shrinking neighborhoods makes these finitely many identities hold for the composite morphism. This proves the retraction. The argument over $K$ uses the same defining equations over $K$ and the local ring at the rational point, whose residue field is $K$.
\end{proof}

As an illustration fix any prime $p$ and $N\ge1$. Construct the diagram for the single equation $p^N=0$, followed by symmetrization and the change of rate. Choose $m$ so that $p^m$ exceeds the threshold for this diagram, and let $f$ be a monic integral polynomial of degree $m$ irreducible modulo $p$. Perform the forward construction over $(\mathbb Z/p^N\mathbb Z)[z]/(f)$. The resulting fitted point modulo $p$ lifts over $(\mathbb Z/p^j\mathbb Z)[z]/(f)$ for $1\le j\le N$ and has no lift for $j=N+1$. Indeed the reverse implications would force $p^N=0$ there, which fails by freeness over $\mathbb Z/p^{N+1}\mathbb Z$.

\section{Prescribing divisors and delaying attainment simultaneously}\label{main:delay}

Theorem~\ref{rat:class} classifies divisors. Corollary~\ref{clk:undirectedgap} controls first widths for a particular divisor. Can one impose both requirements without changing the profile? The difficulty is that a prime may now have many possible report times. A fit minimizing dimension over the smaller field could select a different report from the one minimizing dimension over the larger field.

For a graph $G$, rate $r$ and field $K$ admitting a positive width let
\[
 \mu_K(G,r)=\min(W_K(G,r)\setminus\{0\}).
\]
The following result gives one distinction between the roles of characteristic zero and positive characteristic.

\begin{theorem}\label{main:joint}
Let $D$ be admissible, and let $r>2$ be rational with reduced denominator $b$.
\begin{enumerate}
\item If $D(0)=0$, let $H$ and $B$ be any total computable positive integer functions of a prime. The graph of Theorem~\ref{main:b} can be chosen with its prescribed divisors $bD$ so that at every prime with $D(p)>0$, simultaneously for $1\le h\le H(p)$,
\[
 \mu_{\mathbb F_{p^h}}(G,r)
   > B(p)\,\mu_{\overline{\mathbb F}_p}(G,r).
\]
At three the same graph has the simultaneous properties of Theorem~\ref{main:a}.
\item If $D(0)>0$, every realizing graph has a finite constant bounding the first widths over all positive-characteristic fields admitting a success. This constant can depend on the graph.
\end{enumerate}
\end{theorem}

\begin{proof}
Start from the program enumerating the relation in condition (i). Before offering \emph{any} report at $p$, insert a delay of at least
\[
                    p^{H(p)B(p)}
\]
steps. One can save the characteristic as in Lemma~\ref{clk:programmable}, search for the completed computations of $H(p),B(p)$ and count to the indicated integer. Start the enumeration from its beginning after this delay. All accepted reports are preserved. Their times change, but the proof of Theorem~\ref{clk:main} makes the divisor independent of those times. Since $D(0)=0$, no additional rational summand is used.

For a reporting prime put
\[
 a_p=\min\{2^{T+1}j:(t_*,j,T)\in\mathcal H_p\}.
\]
By Theorem~\ref{clk:exact} this is the first positive dimension over $\overline{\mathbb F}_p$. In \eqref{clk:formula} over $\mathbb F_{p^h}$, every contributing triple must use an extension degree $d$ with
\[
 p^{hd}-1>T\ge p^{H(p)B(p)} .
\]
Consequently $d>B(p)$ whenever $h\le H(p)$. Every generator of the dimension monoid over this field is at least $(B(p)+1)a_p$, since its own factor $2^{T+1}j$ is at least $a_p$. The inequality survives finite nonempty sums. This comparison does not require that the two minimizing reports agree.

All dimensions in question are at least three. Theorem~\ref{cod:directed} transfers the dimension monoids exactly to the directed graph. Theorem~\ref{rat:sym} keeps the first width $a_p$ over the algebraic closure and cannot introduce earlier successes over smaller fields. Proposition~\ref{cod:uniform} preserves nonemptiness and the eventual divisor there. Applying Theorem~\ref{rat:scale} multiplies both first widths and both divisors by $b$. This proves the first assertion, with the unrestricted conclusion at three following from Theorem~\ref{cod:main} on the same system.

For the second assertion take one rational fit of some positive width $t$. It specializes outside a finite set of primes and then extends to every field in each such characteristic. At each exceptional prime with $D(p)>0$ take a single positive prime-field fit and extend it. Taking the maximum of these finitely many widths and $t$ gives the asserted constant. The assumption that the divisor depends only on characteristic ensures that an exceptional prime with $D(p)=0$ contributes no further field to consider.
\end{proof}

\begin{corollary}
Suppose infinitely many primes have $D(p)>0$. There exists a graph as in Theorem~\ref{main:b} with unbounded ratios of first widths over prime fields to first widths over their algebraic closures if and only if $D(0)=0$.
\end{corollary}
\begin{proof}
Take $H(p)=1$, $B(p)=p$ in the first case of Theorem~\ref{main:joint}. In the other case its uniform bound applies to the numerator and the denominator is at least one.
\end{proof}

The restriction to a finite range of $h$ at each prime is necessary. Given a fit over the algebraic closure, its finitely many coefficients generate a finite extension. At that extension, and every extension containing it, the minimum width is already the one over the algebraic closure. Theorem~\ref{main:joint} prescribes how long this can be postponed while keeping the entire eventual divisor profile unchanged.

\section{Comparing two graphs across the primes}\label{main:logic}

Suppose that the rates and the sets of attaining primes have both been supplied. Given two graphs with these data, can one test whether they agree eventually at every prime? We prove precise bounds even under the promise that every prime admits a positive success on both graphs. We then allow a finite set of exceptional primes. The order of the quantifiers changes the answer.

\subsection{The comparison problems}

Fix rational $r>2$ with reduced denominator $b$. Associate to a finite undirected graph $G$ the integer
\[
 d_G(p)=b^{-1}\delta(W_{\mathbb F_p}(G,r)).
\]
We require integrality of $rt$ when testing feasibility, so this is an integer even for graphs whose optimum differs from $r$. We can therefore state an upper bound on a set of ordinary finite inputs, without having to detect the promise. At $r=3$ we will also use the unrestricted prime-alphabet version, defined by $W^{\rm all}_p$ instead.

Say that two graphs agree at $p$ when their width sets at this budget coincide above some threshold depending on $p$. By Lemma~\ref{main:gcd} this is equivalent to $d_G(p)=d_H(p)$. One direction is immediate from eventual divisibility. For the other, if one monoid has a positive member then so does the other. Two consecutive large multiples of either divisor belong to the other monoid, so each divisor divides the other. If both monoids are trivial they agree.

Use the arithmetical hierarchy with total decidable predicates and computable many-one reductions \cite{Soare}. A $\Pi^0_2$ condition has a universal block followed by an existential block, and a $\Sigma^0_3$ condition has an existential block followed by such a $\Pi^0_2$ condition. Natural numbers can encode finite tuples. We write $p_i$ for the $i$th prime, starting at $i=0$.

\begin{theorem}\label{main:hier}
For every fixed rational $r>2$, agreement at every prime is $\Pi^0_2$-complete. Agreement at all but finitely many primes is $\Sigma^0_3$-complete. Both hardness assertions hold with one of the two graphs fixed and subject to all the following promises on both graphs.
\begin{enumerate}
\item The limiting linear rate over every field and unrestricted rate over every finite alphabet is $r$. The length excess above $rt$ is bounded by a constant depending only on the graph and $r$.
\item At every prime the linear optimum is attained at some width. It is never attained in characteristic zero. All linear eventual divisors depend only on the characteristic.
\item At every prime the normalized divisor is either $p$ or $p^2$.
\end{enumerate}
At rate three one can impose a maximum of four interferers, and the same reductions give both completeness results for unrestricted codes over prime alphabets.
\end{theorem}

\begin{proof}
There is a decidable predicate $C(G,p,j,s)$ saying that by stage $s$ of the search in Proposition~\ref{main:necessary} one has found a certificate that $d_G(p)\mid j$. Take $j>0$. For unrestricted codes at three we use finite tables of functions in place of matrices. All searches are finite at a fixed width even though their costs can be large. Use a schedule that eventually reaches every finite list and retains all certificates.

Equality of the two divisors is equality of the two sets of positive multiples, including the empty set for zero. Thus one of the two implications to check for agreement at every prime is
\[
 \forall i,j\ge 0\ \forall s\ \exists u\quad
 \big(\neg C(G,p_i,j+1,s)\ \lor\ C(H,p_i,j+1,u)\big).
\]
Use also the reverse implication. These conditions together are $\Pi^0_2$. For agreement away from finitely many primes, prefix a single existential cutoff $n$ and restrict $i$ to $i\ge n$. This proves the upper bounds.

For a computably enumerable set $A\subseteq\mathbb N_0$, use the prescription
\begin{equation}\label{main:hard}
 D_A(0)=0,\qquad D_A(p_i)=
 \begin{cases}
 p_i &i\in A,\\
 p_i^2 &i\notin A.
 \end{cases}
\end{equation}
Enumerate all multiples of $p_i^2$ at once by interleaving the primes. As soon as $i$ enters $A$, also enumerate all multiples of $p_i$. By Theorems~\ref{clk:main}, \ref{cod:main} and~\ref{rat:class} this gives a graph $G_A$ effectively from an enumeration program. All promises hold. Compare $G_A$ with the fixed graph $G_{\mathbb N_0}$. Agreement occurs precisely at the primes indexed by $A$. For a predicate $\forall i\,\exists j\,R(x,i,j)$ with $R$ decidable, enumerate $i$ on finding such a $j$. This gives the first hardness assertion.

We include a proof of the cofinite version to make explicit the additional quantifier. Given a predicate
\[
 \exists e\ \forall i\ \exists j\ R(x,e,i,j)
\]
define $\lambda_e(s)$ for $e\le s$ as the largest $k\le s$ for which every $i<k$ has a witness $j\le s$. These finite lengths increase weakly. The length for $e$ is unbounded precisely when that $e$ works.

We enumerate $A$ in stages while reserving distinct numbers for markers numbered $0,1,\ldots$. At stage $s$, whenever the length for $e\le s$ increases, put into $A$ all currently reserved numbers with marker index at least $e$ and cancel these reservations. Use previous length zero for a newly introduced $e$. After processing increases, supply each missing marker with index at most $s$ a distinct fresh number larger than $s$ and all previously used numbers. Finally put all nonreserved numbers at most $s$ into $A$. Fresh numbers can also be chosen larger than all numbers already enumerated.

If no $e$ works, then for any marker $k$ only the finitely many indices $e\le k$ can disturb it, each finitely often. Its final reservation is omitted from $A$, so infinitely many numbers are omitted. If some $e$ works, no reservation of index at least $e$ survives forever. A number outside $A$ must be permanently reserved by the time the stage reaches it. There are at most $e$ such numbers. This proves that $A$ is cofinite exactly in the desired case, finishing the second reduction.
\end{proof}

The same proof works for one-sided eventual inclusion, by putting the fixed graph on the left and asking whether its sufficiently large successes are also successes on the right. The width threshold is allowed to depend on the prime. A uniform threshold would describe an additional relation on the finite exceptional parts of the monoids.

\subsection{An effective distinction between support, first width and tail}

There is a useful contrast with the first-success question. For a fixed graph attaining at all primes the first widths are computable functions of the prime. Simply stop the finite searches at the first success. There need be no computable rule telling us when we have enough successes to know their gcd. This phenomenon for even a constant first width is already in \cite[Theorems~2--3]{NunP}. Here is a version keeping the unbounded divisors in \eqref{main:hard}.

\begin{corollary}\label{main:threshold}
For each $r$ in Theorem~\ref{main:hier} there is a single graph satisfying the three promises there with the following property. For every total computable $B$ on primes, there are infinitely many $p$ with a width $t>B(p)$ that is a multiple of the actual divisor but fails. This holds also for unrestricted codes on the same graph at $r=3$.
\end{corollary}
\begin{proof}
Choose an enumerable undecidable $A$ in \eqref{main:hard}. If a given $B$ has only finitely many exceptions, increasing it by a sufficiently large constant deals with them because each individual conductor is finite. Existence of the constant suffices. Above this new bound test a width $bp_i k$ with $k$ coprime to $p_i$. The width exists effectively, and it succeeds if and only if $i\in A$. Finite search decides the test, a contradiction. For the unrestricted statement take $b=1$ and use the same divisors.
\end{proof}

One can quantify the approximation to the divisor that is available. At a fixed prime enumerate positive successful scaled widths and replace a running integer by its gcd with the next width, starting at zero. Once positive it changes by a proper divisor at every strict revision, so after a first value $a$ there are at most $\lfloor\log_2 a\rfloor$ strict changes. The next result shows why no universal constant replaces dependence on the first value. Its proof works for \emph{any} computable strategy for predicting the final divisor, including strategies that inspect the description of the graph.

\begin{theorem}\label{main:changes}
Fix any rational $r>2$. There is a single finite undirected graph with linear optimum $r$ attained in every positive characteristic, and with no characteristic-zero attainment, for which the normalized divisor on primes admits no total computable approximation with a constant bound on the number of changes. More precisely, for every total computable $f(p,s)$ converging to this divisor for each prime, the number of changes of $s\mapsto f(p,s)$ is unbounded in $p$. At rate three this holds for the unrestricted divisors as well.
\end{theorem}

\begin{proof}
Assign primes effectively and bijectively to pairs $(e,k)$ of nonnegative integers, with $e$ an index for a partial computable function in the two arguments $p,s$. At the prime for $(e,k)$ offer the first candidate $2^{k+1}$. Search in order of stages $s$ for equality of the output of program $e$ with the current candidate, waiting for each computation to finish. On equality offer half the current value as the next candidate and continue at the next stage. After offering $1$, make no further changes. This process can wait forever for an output without affecting the processes at other primes. Interleave the enumeration of all positive multiples of every candidate ever offered.

The final candidate exists at each prime because there are at most $k+1$ halvings. Its positive multiples are exactly the union enumerated there. Set $D(0)=0$ to apply Theorem~\ref{main:b}. For any total correct approximation with index $e$, the process at $(e,k)$ must reach $1$. Otherwise the approximation eventually equals the last value, forcing a further halving. Its outputs must therefore visit $2^{k+1},2^k,\ldots,2$ in that order and finally stabilize at $1$. This requires at least $k+1$ changes. The index $e$ can include the graph as a fixed constant. Theorem~\ref{main:a} gives the simultaneous statement at three.
\end{proof}

The construction only enumerates certificates. It never needs a decision as to whether a simulation that is waiting will produce another output. This is why arbitrarily many possible revisions across primes are compatible with one finite graph.

\subsection{A useful equivalent description}

\begin{proposition}\label{main:approx}
A function $D$ on the primes satisfies condition \textup{(i)} precisely when it is the pointwise limit of a total computable array $d_s(p)$ with $d_0(p)=0$ and $d_{s+1}(p)\mid d_s(p)$ for all $p,s$.
\end{proposition}
\begin{proof}
Take the running gcd of the positive second coordinates so far reported at $p$. If $D(p)>0$, that exact number is eventually reported, and all reports are multiples of it. If it is zero no report occurs. In the other direction enumerate the positive multiples of each positive entry. Once a value is positive all later values divide it, hence eventually stabilize. The union of the sets of multiples is exactly the set of multiples of the limit, with zero contributing no positive multiple.
\end{proof}

When the positive value $D(0)=c$ and an exceptional set are supplied, away from that set one can start at $c$ instead of zero by taking the gcd with $c$ throughout. The number of strict revisions there is at most $\lfloor\log_2 c\rfloor$. On the finite exceptional set each input separately has finitely many changes. Thus the example of Theorem~\ref{main:changes} genuinely needs the freedom provided by characteristic-zero nonattainment.

\section{Exact prescriptions over finite local rings}\label{main:local}

At a fixed characteristic, changing the coefficients can still change the divisibility laws. This section proves Theorem~\ref{main:c} and gives examples in which the additive group, residue field, characteristic and size are all fixed. We use multiplication in the coefficient ring explicitly. A ring map always preserves the unit, but a map into a matrix ring need not have central image.

\subsection{Which changes of width are unavoidable?}

For nonzero commutative rings $A,B$ put
\[
 H(A,B)=\{s\ge1:\exists\, A\longrightarrow M_s(B)
                         \text{ a unital ring homomorphism}\}.
\]
If $s\in H(A,B)$ and $u\in H(B,C)$ then $su\in H(A,C)$, by replacing the entries of each matrix in the first representation by blocks from the second. Direct sum shows that $H(A,B)\cup\{0\}$ is an additive monoid. We write $H_{ij}=H(R_i,R_j)$.

\begin{lemma}\label{main:change}
For $s\in H(A,B)$ a fit of width $t$ and length $l$ over $A$ gives a fit of width $st$ and length $sl$ over $B$. If $A$ is finite and $B$ is local, there is a directed instance depending only on $A$ with width one feasible at rate three over $A$ and with positive widths feasible at that budget over $B$ exactly $H(A,B)$.
\end{lemma}
\begin{proof}
In \eqref{main:fit} apply the representation entrywise and flatten the block matrices. Even when the image is noncentral, the order of factors in every product is unchanged. For the second claim introduce variables $X_a$ for $a\in A$ and impose
\[
 X_0=0,\quad X_1=I,\quad X_{a+b}=X_a+X_b,\quad X_{ab}=X_aX_b
 \quad(a,b\in A).
\]
Proposition~\ref{rat:diagram} realizes precisely the desired dimensions over local rings. Over $A$ the scalar representation itself supplies a width-one fit by the explicit forward diagram, which also works over any finite commutative $A$ since it is semilocal.
\end{proof}

In particular there is a converse to the assertion that coefficient changes give width multipliers. If $A$ is finite and $B$ local, a positive integer $s$ works for \emph{all} directed instances at budget three from $A$ to $B$ precisely when $s\in H(A,B)$. It is enough for necessity to test width one on the single graph of Lemma~\ref{main:change}. The arithmetic of the table of the ring is recoverable from this one instance in the sense of its representation sizes.

\subsection{Simultaneous realization by a product of matrix rings}

\begin{proof}[Proof of Theorem~\ref{main:c}]
Necessity follows from Lemma~\ref{main:change}. Suppose $sW_i\subseteq W_j$ for all the indicated triples. By Lemma~\ref{main:gcd} choose finite sets of positive generators $U_i$ of the monoids, allowing an empty set when $W_i=\{0\}$. Form the finite ring
\[
 A=\prod_{i=1}^l\prod_{g\in U_i} M_g(R_i).
\]
Present it by the same table equations as in Lemma~\ref{main:change}. An empty product here simply prescribes $I=0$, hence only the zero dimension. Even when $A$ is noncommutative its table is a system of the required ordered polynomial equations.

Fix a target ring $R_j$ and a representation in size $t$. The central coordinate idempotents of the product have orthogonal images with sum $I_t$. Their images as endomorphisms decompose the free module $R_j^t$ into a direct sum. Each summand is finite projective, hence free over the local ring. Indeed, lift a residue basis to obtain a surjection from a free module by Nakayama's lemma. The surjection splits. Its kernel has zero reduction and is finitely generated as a direct summand of a finite free module, so Nakayama gives zero \cite{AM}.

On the summand for $M_g(R_i)$, the diagonal matrix units give $g$ further summands. The off-diagonal units and their reverses restrict to inverse isomorphisms. Unless the entire summand is zero, these modules have one common positive rank $s$. On the first one the corner $R_i$ acts unitally, so $s\in H_{ij}$. The contribution to the original rank is $gs$. Conversely every such contribution occurs, by applying a size-$s$ representation entrywise to the $g$ by $g$ matrices after projection to the indicated factor. Direct sums allow multiple copies including different representation sizes of the same factor. The dimension monoid is therefore
\[
 \left\langle gs:\ 1\le i\le l,\ g\in U_i,\ s\in H_{ij}\right\rangle .
\]
Each generator belongs to $W_j$ by hypothesis. Taking $i=j$ and the identity representation supplies every member of $U_j$. The directed diagram of Proposition~\ref{rat:diagram} proves exact simultaneous realization.

Let $D$ be this directed graph and $n$ its order. Theorem~\ref{rat:sym} makes $W_{R_j}(S(D),3)$ a submonoid of $W_j$. To compare their gcds, fix any $t>0$ in $W_j$. For every sufficiently large $m$, choose a monic polynomial lifting a degree-$m$ irreducible over the residue field of $R_j$. The quotient of $R_j[z]$ by that polynomial is free of rank $m$ over $R_j$ and local. Indeed the extension of the maximal ideal is nilpotent and the quotient by it is a field. This field has cardinality larger than $6n+3$ for all sufficiently large $m$. Extend the fit to this ring and apply Theorem~\ref{rat:sym} without changing width. The regular representation on the free module of rank $m$ then gives width $mt$ on $S(D)$ over $R_j$.

Thus the symmetric divisor divides both $mt$ and $(m+1)t$, hence divides $t$. Conversely every symmetric success is an original success. Equality of gcds follows, including the case of no success. Lemma~\ref{main:gcd} now gives the finite-omission assertion.
\end{proof}

\begin{corollary}\label{main:ringdiv}
For a finite list of finite local rings the possible tuples of divisors at budget three, even for undirected instances with at most four interferers per receiver, are exactly
\[
 d_j\mid s d_i\quad(1\le i,j\le l,\ s\in H_{ij}).
\]
At rational budget $r>2$ the analogous tuples for undirected instances are obtained by multiplying all entries by the reduced denominator $b$.
\end{corollary}
\begin{proof}
For necessity apply the change of coefficients to a generating list, or directly to a finite list realizing the gcd. All widths at $r$ are multiples of $b$. For sufficiency choose $W_i=d_i\mathbb N_0$ in the proof just given and use Theorem~\ref{rat:scale} on its symmetric graph.
\end{proof}

When $d_i>0$ and $d_j=0$, the condition rules out every map from $R_i$ into a positive matrix size over $R_j$. These zero entries require care. The corollary concerns feasibility at the stated budget. If some $d_i$ vanishes, the conclusion on its own need not identify the infimum there. When $d_i>0$, one success gives the upper bound and the triangle or Theorem~\ref{rat:scale} gives the lower bound, so the budget is optimal.

\subsection{Finite extensions of one prime field}

For finite fields of different characteristics $H(A,B)$ is empty by the image of the unit. For $A=\mathbb F_{p^a}$ and $B=\mathbb F_{p^b}$ one has
\begin{equation}\label{main:ff}
 H(A,B)=\{s\ge1:a\mid bs\}.
\end{equation}
Indeed, a representation gives $B^s$ the structure of an $A$-vector space, so $a$ divides its dimension $bs$ over $\mathbb F_p$. Conversely, in the field with $p^{\operatorname{lcm}(a,b)}$ elements both fields embed. Multiplication by $A$ acts on it as a $B$-space of dimension $a/\gcd(a,b)$. Direct sums give every required size.

Thus, for any finite list of extensions, it is enough to impose one inclusion per ordered pair of exponents $a,b$ at the same prime:
\[
 \frac{a}{\gcd(a,b)}\,W_a\subseteq W_b.
\]
Additivity gives the inclusions for all multiples. For instance, taking exponents $1,2,3,6$ and $W_a=(6/a)\mathbb N_0$ satisfies all conditions. The symmetric graph in Theorem~\ref{main:c} has limiting rate three in all four fields, with respective divisors $6,3,2,1$. It displays variation within a single characteristic, even though the broadcast rate stays constant.

\section{Independent prescriptions on the same additive group}

We construct rings whose change-of-width constraints are weak enough to allow independent assignments from a finite list. The rings are chosen first. Their underlying additive groups are isomorphic, so an unrestricted encoder can transfer in both directions by relabeling at width one. Linear coding is sensitive to their multiplications.

\subsection{An exact multiplier formula}

For $m\ge1$ and a fixed prime $p$ write
\[
 A_m=(\mathbb Z/p^2\mathbb Z)[x]/(px,x^m-p).
\]
These are finite local rings. We compute all unital matrix sizes between them, using a lift by one power of a uniformizer to retain information that would disappear upon reduction to the residue field.

\begin{theorem}\label{main:ram}
For positive integers $m,n$,
\[
 H(A_m,A_n)=
 \begin{cases}
 \varnothing& n<m,\\
 \{s\ge1:m\mid ns\}&n\ge m .
 \end{cases}
\]
In particular the smallest universal multiplier for linear fits at three from $A_m$ to $A_n$ when $n\ge m$ is $m/\gcd(m,n)$.
\end{theorem}
\begin{proof}
Let $\mathcal O=\mathbb Z_p[\pi]$ where $\mathbb Z_p$ denotes the $p$-adic integers and $\pi^n=p$. The polynomial is Eisenstein. The ring is a discrete valuation ring with uniformizer $\pi$ \cite{Serre}. For the valuation statement one can see this directly. The powers $1,\pi,\ldots,\pi^{n-1}$ give an integral basis of this order, and $\pi$ is in every maximal ideal since $\mathcal O$ is finite integral over $\mathbb Z_p$ and $\pi^n=p$. Reduction modulo $\pi$ gives $\mathbb F_p$. The nonzero terms of a power-basis expansion have distinct values $nv_p(a_i)+i$. Removing the smallest power of $\pi$ leaves a unit. This proves the needed valuation properties with $v_\pi(\pi)=1$.

The substitution $x\mapsto\pi$ gives a surjection
\[
 A_n\longrightarrow\mathcal O/(\pi^{n+1}).
\]
Indeed $p\pi=\pi^{n+1}$ and $p^2$ vanishes in the quotient. The target has size $p^{n+1}$ by the successive quotients of the filtration by powers of $\pi$. The source has at most this size since the constant term is taken modulo $p^2$ and the coefficients of the next $n-1$ powers modulo $p$. Thus the map is an isomorphism. The annihilator of $p$ is exactly $(\pi)$ and
\[
 (A_n,+)\cong \mathbb Z/p^2\mathbb Z\ \oplus\
                    (\mathbb Z/p\mathbb Z)^{n-1}.
\]

Suppose a representation of $A_m$ of size $s$ exists over $A_n$. Its value on $x$ is killed by $p$. Lift its entries to a matrix $X$ over $\mathcal O$ with all entries in $(\pi)$. Then
\[
 X^m=\pi^n(I_s+\pi Y)
\]
for a matrix $Y$ over $\mathcal O$. The left side has entries in $(\pi^m)$ while each diagonal entry on the right has value $n$. Therefore $m\le n$. Taking determinants in $\mathcal O$ and observing that $I_s+\pi Y$ has unit determinant gives
\[
 m\,v_\pi(\det X)=ns .
\]
This proves necessity.

Write $d=\gcd(m,n)$ and $u=m/d$. When $n\ge m$ choose $u$ positive integers $c_1,\ldots,c_u$ of sum $n/d$. Send the $i$th standard basis vector to $\pi^{c_i}$ times the next, cyclically. A complete turn multiplies every vector by $\pi^{n/d}$, so the $m$th power is $\pi^n I_u$. Reducing modulo $\pi^{n+1}$ also makes $pX=0$. We obtain the desired representation at the least possible size $u$, and block sums finish the proof by Lemma~\ref{main:change}.
\end{proof}

\begin{example}
With $m=6,n=10$ the multiplier is three. The weights may be $\pi,\pi,\pi^3$, of total exponent five. Two turns give exponent ten. The directed graph representing $pX=0,\ X^6=pI$ succeeds at width one over $A_6$ and exactly at multiples of three over $A_{10}$. There is no reverse universal multiplier.
\end{example}

\subsection{Simultaneous choices from a finite list}

\begin{theorem}\label{main:menu}
Fix a nonempty finite collection $\mathcal U$ of nonzero additive submonoids of $\mathbb N_0$ and $l\ge1$. For every sufficiently large prime $p$ there are $l$ finite commutative local rings of characteristic $p^2$ with the same additive group and residue field $\mathbb F_p$ such that the following holds. For every assignment of a member of $\mathcal U$ to each ring, there is one undirected graph whose exact attainable widths at optimum three over those rings are the assigned monoids. It has at most four interferers at each vertex and can be chosen with order $O_{\mathcal U,l}(1+\log p)$.
\end{theorem}
\begin{proof}
Let $D$ be the lcm of the positive divisors of the monoids in $\mathcal U$. By Lemma~\ref{main:gcd} choose $C$ such that every multiple of $D$ exceeding $C$ belongs to every member. Choose distinct primes $q_i>C$ not dividing $D$, large enough successively that
\[
 m_i=D^{l-i}q_i \qquad(1\le i\le l)
\]
increase strictly. When $i<j$ the smallest representation size from $A_{m_i}$ to $A_{m_j}$ is
\[
 m_i/\gcd(m_i,m_j)=D^{j-i}q_i.
\]
It is divisible by $D$ and exceeds $C$. Every positive width multiplied by this size or any of its positive multiples belongs to every target monoid. There are no representation sizes for the reverse pair. Consequently every assignment satisfies the compatibility condition of Theorem~\ref{main:c}.

We want exact symmetric widths including small widths. The table presentation of a ring in Theorem~\ref{main:c} might require a field-size bound exceeding $p$. Instead present each factor $M_g(A_{m_i})$ in a corner with identity $E$ by matrix units
\[
 E_{ab}E_{cd}=\delta_{bc}E_{ad},\qquad
 \sum_{a=1}^g E_{aa}=E .
\]
Require each unit to be supported in that corner, and take orthogonal corner identities with sum $I$. In the first diagonal block take an additional variable
\[
 X=E_{11}XE_{11},\qquad pX=0,\qquad X^{m_i}=pE_{11}.
\]
All target rings have characteristic $p^2$, so the scalar action of $\mathbb Z/p^2\mathbb Z$ is already defined. These equations present exactly a representation of $A_{m_i}$ on that block. The matrix units extend it to the whole factor by sending an elementary matrix with entry $a$ at $(b,c)$ to $E_{b1}\rho(a)E_{1c}$. Multiplication of these images verifies the assertion even with noncentral coefficient images. The zero block causes no difficulty.

All exponents $m_i$ and the finite generating sets for every possible assignment are fixed before $p$ is chosen. Build the scalar $p$ from the identity by successive doubling and addition along its binary expansion. The directed diagram of Proposition~\ref{rat:diagram} therefore has order $n=O_{\mathcal U,l}(1+\log p)$, uniformly in the assignment. The number of interference pairs is of the same order by the bounded number of incidences per arithmetic operation. For sufficiently large $p$ the bound $p>6n+3$ holds, and Theorem~\ref{rat:sym} preserves every width in both directions over all these rings. Each assigned monoid contains a positive member, and the interference triangles give the matching lower bound three.

Finally let $V_i=\mathbb F_p^{m_l-m_i}$ and replace $A_{m_i}$ by the ring
\[
 B_i=A_{m_i}\oplus V_i,\qquad
 (a,u)(b,v)=(ab,\bar a v+\bar b u)
\]
where bars denote residue classes. The new ideal $V_i$ has square zero. A pair is a unit exactly when its first coordinate is a unit, so the ring is local with unchanged residue field. Inclusion and projection are unital maps. Applying them to \eqref{main:fit} preserves every width in both directions. All $B_i$ have additive group
\[
 \mathbb Z/p^2\mathbb Z\oplus(\mathbb Z/p\mathbb Z)^{m_l-1}.
\]
This last operation is independent of the assignment and of the graph.
\end{proof}

For example prescribe $\mathbb N_0$, $2\mathbb N_0$ and $\langle 6,10,15\rangle$ in any order on three such rings. The first two have distinct divisors. The first and third have equal divisors but distinct initial gaps. Since the underlying alphabets are in bijection, unrestricted widths agree among the three rings on every graph. This isolates the contribution of multiplication to the two kinds of separation.

Applying Theorem~\ref{rat:scale} to the same symmetric graph realizes all the assigned monoids multiplied by $b$ at every chosen rational optimum $r>2$ with reduced denominator $b$, using a new graph for each $r$. The rings remain the same. No bound of four on the number of interferers is needed or asserted in this last transfer.

\section{From three-pair networks to exact width sets}\label{net:section}

The gcd classification allows finitely many omissions at each prime. We now require a prescribed set of positive widths including its initial segment. We can do this for an entire network spectrum, at a common change of scale. The change of scale will depend only on an upper bound for the order of the network. In particular the alphabet is chosen \emph{after} the index graph.

\subsection{The network and the statement}

We use the unit class of Nunley \cite[Section~1]{NunN}. There are three source terminals $S_i$, three destination terminals $T_i$ and two relay layers $V,W$. The edges are undirected, between consecutive layers only. Write
\[
 R_{vi},\quad M_{vw},\quad C_{wi}\qquad
 (i=1,2,3,\ v\in V,\ w\in W)
\]
for the three incidence arrays, with entries zero or one. In this subsection $M_{vw}$ is an incidence, unrelated to an upper bound on generators later in the section. The balance equations at the terminals and relays are
\[
 \sum_v R_{vi}=\sum_w C_{wi}=d_i,\qquad
 \sum_i R_{vi}=\sum_w M_{vw},\qquad
 \sum_v M_{vw}=\sum_i C_{wi}.
\]
At length $u$ source $i$ has $ud_i$ bits for destination $i$. A finite schedule of transmissions is fixed in advance, with the product of the alphabet sizes on each edge in both directions at most $2^u$. Functions of earlier received messages and initial information are allowed, and decoding must be exact on all inputs. Write $\mathcal S$ for the feasible lengths, including zero. Concatenation makes $\mathcal S$ an additive monoid.

We use the three saturated cuts theorem \cite[Theorem~4]{NunN}. Its conclusion, including the converse for interactive protocols, is that $u$ is feasible exactly when a table of nonnegative integers $x_{viw}$ satisfies
\begin{equation}\label{net:margin}
 \sum_w x_{viw}=uR_{vi},\qquad
 \sum_i x_{viw}=uM_{vw},\qquad
 \sum_v x_{viw}=uC_{wi}.
\end{equation}
The forward construction from the table routes $x_{viw}$ bits on $S_i,v,w,T_i$. The content used from the cited converse is that there is such an \emph{integral} table whenever a protocol succeeds at the given length. A fractional table alone would only control a rescaled length.

For a set $A$ of nonnegative integers and a positive integer $c$, write $cA=\{ca:a\in A\}$.

\begin{theorem}[One scale at every prime]\label{net:main}
For each $n\ge6$ there is an integer $k=k(n)=O(\log(2+n))$ with the following property. From a balanced unit network on three pairs with at most $n$ vertices one can construct an undirected index graph $G$ on $O(n)$ vertices with at most four interferers per receiver. Every vertex belongs to an interference triangle. For every prime $p$,
\begin{equation}\label{net:equal}
 W_{\mathbb F_p}(G,3)=W^{\mathrm{all}}_p(G,3)=3k\mathcal S .
\end{equation}
More generally, for every integer $b\ge2$ and $t\ge0$,
\begin{equation}\label{net:all}
 t\in W^{\mathrm{all}}_b(G,3)
 \quad\Longleftrightarrow\quad
 t\,v_p(b)\in 3k\mathcal S\quad\text{for every }p\mid b.
\end{equation}
The limiting rate is three for unrestricted codes over every finite alphabet and for linear codes over every field, including when $\mathcal S=\{0\}$.
\end{theorem}

The order bound concerns vertices. We do not charge the number of arcs recording \emph{known} messages, which may be quadratic. The exact linear assertions in \eqref{net:equal} concern prime fields. Indeed, some of the exact models below over a larger field are deliberately smaller than any model over its prime field.

\subsection{Symmetrization with few different column spaces and kernels}

First consider an exact fit of width $s$ and length $3s$ over a finite field of order $q$. Each demand gives a pair $(B,P)$ in the broadcast space, where $B$ is the image of its column block and $P$ the kernel of its decoder. The two subspaces are complementary of dimensions $s,2s$. The same pair can occur for many demands, even with different lists of interferers.

\begin{lemma}\label{net:pairs}
If the fit has at most $a$ distinct pairs and $q>6a+3$, then the symmetric graph of Theorem~\ref{rat:sym} has a fit of width $s$ and length $3s$ over the same field.
\end{lemma}
\begin{proof}
In the common pairing of Theorem~\ref{rat:sym} take $h=0$. For a fixed pair expose first the rows of the random linear map $\phi$ on $P$. Their restrictions to $P$ and $B$ are independent uniform matrices in adapted bases. Require invertibility of the first and of a fixed $s$-row minor of the second. These two events ensure a complement $D_0=\operatorname{ann}\phi(P)$ of $P$ and an injective projection of $B$ to $P$ along $D_0$ with image $A$. After these rows have been exposed the rows on $B$ are still uniform. Require perfect pairings of $\phi(B)$ with $A,D_0,B$. The last includes the original demand test since $B^+=B$. These requirements depend only on the pair, up to choices of bases made once for that pair.

Each of the five square tests has conditional or marginal failure probability at most $1/(q-1)$, by the successive-column bound. Including invertibility of $\phi$, the probability of any failure is at most $(1+5a)/(q-1)<1$. No independence across different pairs is needed. In the private choices in Theorem~\ref{rat:sym} at most five forbidden elements are excluded in each field factor, independently of how many private choices are made. The given size bound permits all those choices. The remaining edge checks and incidence splitting are unchanged.
\end{proof}

The next observation is what makes this savings useful. Measure wire-system size by the number of wires plus gates, including auxiliary arithmetic for constants. At a particular solution call a wire active if its matrix is nonzero and a gate active if any of its incident wires is active.

\begin{lemma}\label{net:zero}
There is an absolute constant $c_0$ with the following property. Suppose a solution of $P$ on $F^s$, $s\ge3$, has at most $a$ active wires and gates in total. The directed instance $G_P$ of Theorem~\ref{cod:directed} has an exact fit with at most $c_0(1+a)$ distinct pairs. Its order and number of ordered interference pairs are both at most a constant times one plus the full system size.
\end{lemma}
\begin{proof}
Extend the solution by the fixed number of wires in \eqref{cod:enlarge}. Use the explicit broadcast of Section~\ref{cod:forward}. In each difference representing a zero wire use $I-I$. At a gate with all three wires zero the product labels then carry only identities. In the two lists of \eqref{cod:cycle} all entries are identities. The deterministic choices starting with $L_1=0$ fix all auxiliary slopes at such a gate. Every comparison with identical starting slopes can use the same commutator correction. Thus the number of possible local lists of coefficients at all inactive wires and gates together is absolutely bounded. Each active wire or gate introduces at most a constant number of additional lists.

To see that these lists control the pairs, at equality the encoder has just the three sites. For an output the column image is a coordinate block and its decoder is the coordinate projection after subtraction of the known contributions. For an ordinary input the decoder uses the designated projection followed by the inverse of its own coefficient there. Its encoder is given by its two or three incident matrices. For a test the column is a coordinate inclusion and the decoder is the displayed linear form on the observed blocks, with zero on the other sites. In all three cases known messages affect only the subtractions. Changing their names or their number does not affect the broadcast row. This proves the pair count.

The graph has constantly many inputs per wire or gate including all comparisons. An ordinary receiver lacks only some of the three outputs besides its demand. Each test hides a list of bounded size and at most three outputs. Only the three output receivers can lack an unbounded number of inputs. Even counting all inputs at each of those three receivers gives the claimed linear bound on ordered interference pairs.
\end{proof}

\subsection{Encoding the margins by ranks}

We construct a wire system $P_{\mathcal S}$ of size $O(n)$ such that
\begin{equation}\label{net:tablemodel}
 \mathcal M_F(P_{\mathcal S})=3\mathcal S
 \qquad\text{for every field }F .
\end{equation}
Recall two elementary operations. To partition an idempotent $E$ into finitely many blocks, impose mutually orthogonal idempotents with sum $E$. Orthogonality here means both ordered products vanish. An empty partition forces $E=0$. To equate the ranks of two idempotents $A,B$ use new wires $X,Y$ and impose
\[
 X=BXA,\qquad Y=AYB,\qquad YX=A,\qquad XY=B .
\]
The images are isomorphic by restriction, and any isomorphism and its inverse extend by the two projections to such wires. This avoids taking traces in positive characteristic.

Partition the identity into three blocks of equal rank $u$. Use the first block for every margin. Remove table entries incident with any zero margin. For each unit margin take an independent partition of the first block indexed by the remaining entries incident with that margin. For each entry equate the ranks of its three copies. The ranks give \eqref{net:margin}. Conversely choose coordinate partitions for each margin with the prescribed dimensions and arbitrary identifications for the equal ranks. The copies belonging to different partitions need not be the same subspace. This flexibility allows all three systems of margins to use the very same first block.

Each relay has at most three incident middle edges by balance. A middle edge has at most three available commodities. Thus each partition has size at most three, and the numbers of active margins and possible entries are both $O(n)$. In particular pairwise orthogonality inside the partitions has linear total cost. This proves \eqref{net:tablemodel}, also when the only feasible length is zero.

We will run systems on images of idempotents. This means replacing their identity by the indicated idempotent $E$ and imposing $Y=EYE$ on each variable. A compressed system permits the zero summand. Independent systems on complementary idempotents have as their dimension monoid the sum of their two monoids, since their solutions restrict to the two images and conversely can be put on a direct sum. All constants in a compressed system are multiples of its own idempotent.

\subsection{Two summands with the same prime-field dimensions}

The design must accommodate small prime fields, where an exact directed fit need not symmetrize at its original width. We will realize each desired width over those primes by restricting scalars from a field large enough for the pairing argument. The reverse transfer must then forbid the smaller dimensions \emph{over the prime field}. An irreducible polynomial imposes the needed divisibility.

Choose an integer $A\ge1$ to be fixed below and put
\[
 k=\lceil A\log_2(n+2)\rceil .
\]
On the first summand partition its identity into $k$ equivalent blocks and impose $P_{\mathcal S}$ on the first block. This costs $O(n+k^2)$ wires and gates even with all pairwise orthogonality relations. The dimension monoid is $3k\mathcal S$ over every field.

Take
\[
 N_0=C(n+k^2+1)
\]
with a fixed integer $C$ large enough that $N_0$ exceeds $6a+3$ for the bound $a$ on the number of distinct pairs in Lemma~\ref{net:zero} when the first summand is used and the second has dimension zero. Such a choice is possible before specifying the second system. Its identity will be zero in these models, and all its arithmetic wires, including the ones evaluating constants, will be zero. The only additional common equations are those making the two summands complementary. In particular this choice does not have to dominate the \emph{total} size of the second system.

Let $N$ be the product of all primes at most $N_0$. For each such prime choose a monic irreducible polynomial of degree $k$ over its prime field. Lift the coefficients simultaneously by the Chinese remainder theorem to a monic integer polynomial $f$ of degree $k$ whose coefficients below the leading term lie in $[0,N)$. Existence of the irreducibles follows from finite field theory, for example by using the minimal polynomial of a multiplicative generator of the field of order $p^k$.

On the second summand with identity $E$ impose
\[
 NE=0,\qquad f(Z)=0,\qquad Z=EZE ,
\]
evaluating the constant term of $f$ on $E$. Impose $P_{\mathcal S}$ on that entire summand, with all its operators commuting with $Z$. Denote the combined system by $P$.

Over $\mathbb F_p$ with $p>N_0$ the second summand vanishes. For $p\le N_0$ a nonzero second summand is a vector space over
$\mathbb F_p[z]/(f)$, since substitution of $Z$ defines a unital action of this field. The commuting operators are linear over that field. By \eqref{net:tablemodel} the dimension over the extension belongs to $3\mathcal S$, so the dimension over the prime field belongs to $3k\mathcal S$. Conversely any model of $P_{\mathcal S}$ over this degree-$k$ extension gives such a prime-field model by restriction of scalars, using multiplication by the class of $z$ for $Z$. Since $3k\mathcal S$ is closed under addition, we have proved
\begin{equation}\label{net:both}
 \mathcal M_{\mathbb F_p}(P)=3k\mathcal S
 \qquad\text{for every prime }p .
\end{equation}

\paragraph{The cost of the coefficients.}
It is essential to bound the size of the graph after the coefficients have been constructed using only additions and multiplications. The bit length of $N$ is $O(N_0)$. Indeed the product of primes in $(u,2u]$ divides $\binom{2u}{u}\le 2^{2u}$. Summing the corresponding logarithms on dyadic intervals up to the next power of two proves the bound. Put $\ell=\lfloor\log_2N_0\rfloor$. By successive additions form the multiples $jE$ for $0\le j\le 2^\ell$ once. Now use base $2^\ell$ and Horner evaluation to form each needed integer multiple of $E$, including $NE$. Each digit uses one multiplication by $2^\ell E$ and one addition of a stored multiple. This works also where the base is zero in the field, since it is evaluation of an integer identity. The total cost, including evaluation of $f$ and commutation with the table operators, is
\[
 O\left(n+k^2+N_0+(k+1)\left(1+\frac{N_0}{\ell}\right)\right).
\]
In particular inactive coefficients on the zero summand do not require any nonzero intermediate wire.

\paragraph{Fixing the constants without circularity.}
We have $\ell\ge c\log_2(n+2)$ for an absolute $c>0$, and $k\le (A+1)\log_2(n+2)$. Since $\log_2^2(n+2)=O(n)$ for $n\ge6$, the preceding bound is at most $C_1(A+1)^3 n$ for an absolute $C_1$ independent of $A$. By Lemma~\ref{net:zero} the directed order $n'$ is at most $C_2(A+1)^3 n$ with the same independence. We can now fix $A$ so large that
\[
 2^k\ \ge\ (n+2)^A\ >\ 6C_2(A+1)^3 n+3
 \qquad(n\ge6).
\]
For example $(n+2)^A/n\ge8^{A-1}$ in this range. With $A$ fixed, both the order and the number of ordered interference pairs are $O(n)$. Theorem~\ref{rat:sym} gives the same order bound after symmetrization. All constants can be chosen by counting the finite lists of gadgets in the constructions. The use of elementary finite searches for irreducible polynomials suffices here, since the claim concerns the order of the resulting graph.

\begin{proof}[Proof of Theorem~\ref{net:main}]
Take $G=S(G_P)$. By Lemma~\ref{cod:symback}, Theorem~\ref{cod:directed} and \eqref{net:both}, even unrestricted success in base $b$ at width $t>0$ requires $t v_p(b)\in 3k\mathcal S$ for every $p\mid b$. We prove linear sufficiency over each prime field at $3ku$ for any $u>0$ in $\mathcal S$.

For $p>N_0$ use the first summand with the second zero. The dimension is at least three. Lemmas~\ref{net:zero} and \ref{net:pairs} give an exact fit on $G$ at this width. For $p\le N_0$ work over $\mathbb F_{p^k}$ at width $3u$. Use the second summand alone, taking $Z$ equal to a scalar root of $f$ and running the table system over this field. The field order exceeds $6n'+3$ by the choice of $A$. Theorems~\ref{cod:directed} and \ref{rat:sym} therefore give a fit on $G$ at width $3u$. Restricting scalars gives the required width $3ku$.

For composite $b$ take the product of these codes at prime widths $t v_p(b)$, exactly as in the proof of Theorem~\ref{cod:main}. This proves \eqref{net:all} including all finite exceptions, with zero included by convention. The triangle bound and Proposition~\ref{cod:uniform} give the limiting rates, using the componentwise alphabet construction of Theorem~\ref{cod:main}. These bounds did not require a positive solution of the table equations.
\end{proof}

\subsection{Counting the vertices needed to prescribe widths}

\begin{corollary}[Sharp order for a common scale]\label{net:sharp}
There exist integers $c_M=O(\log(2+M))$, $M\ge2$, with the following property. For each monoid $\mathcal S$ generated by a subset of $\{1,\ldots,M\}$, minimize the number of vertices of an undirected rate-three index graph with at most four interferers per receiver satisfying \eqref{net:equal} and \eqref{net:all} with $c_M$ in place of $3k$. The maximum of these minima has order
\[
 \Theta\!\left(\frac{M}{\log(2+M)}\right).
\]
This remains true when the input monoids are required to be cofinite. The lower bound holds for any choice of common positive integer scale.
\end{corollary}
\begin{proof}
By \cite[Theorem~3]{NunN} every such monoid is the feasible length set of a balanced three-pair unit network of order at most $C_3 M/\log(2+M)$, enlarging the absolute constant for small $M$. Use the same integer upper bound $n$ for all networks at this $M$, and put $c_M=3k(n)$ in Theorem~\ref{net:main}.

For the lower bound put $j=\lfloor M/2\rfloor$. Include $j,j+1$ and any subset of $\{j+2,\ldots,2j-1\}$ as generators. For $j\ge3$ these are $2^{j-2}$ different cofinite monoids. Cofiniteness follows from the consecutive generators, and no sum of two positive elements is below $2j$. A fixed scaling preserves the distinctions. In particular their required sets at base two distinguish the graphs. On at most $v$ vertices the number of labeled possibilities is at most
\[
 \sum_{u=1}^v (1+u+u^2+u^3+u^4)^u
 =\exp\bigl(O(v\log(2+v))\bigr)
\]
by listing missing neighbors. Comparing these bounds gives the stated order. The restriction to cofinite monoids is before scaling.
\end{proof}

There is also a direct link with the Boolean windows of \cite[Theorem~1]{NunN}. For a three-CNF formula with $h$ clauses and $r$ designated bits put $B=2^r$. For one graph on $O(h+r+1)$ vertices and a common $c=O(\log(2+h+r))$, width $c(B+i)$ succeeds at every prime exactly when the word $i$ has a satisfying extension, for $0\le i<B$. Both coding models have this property. All widths $cu$ with $u\ge2B$ succeed and every width outside $c\mathbb N_0$ fails at every prime. This follows by applying Theorem~\ref{net:main} to the whole window network once. No new graph has to be selected at a particular word.

\subsection{When the generators already supply the scale}

\begin{proposition}\label{net:unscaled}
There is an absolute constant $A_0$ with the following property. Suppose $\mathcal S$ is generated by a subset of $\{1,\ldots,M\}$, $M\ge2$, in which every selected $g$ has a factorization
\[
 g=d_g h_g,\qquad d_g\ge A_0\log_2(2+M),\qquad h_g\ge3.
\]
Then the conclusions of Theorem~\ref{net:main} hold with $\mathcal S$ in place of $3k\mathcal S$, on a graph of order polynomial in $M$.
\end{proposition}
\begin{proof}
For the first summand allow independent summands for the selected generators. On the one indexed by $g$ partition its identity into $g$ equivalent blocks. The possible dimensions of the whole first summand are exactly $\mathcal S$. For the empty list force the first summand to be zero. The cost is polynomial in $M$. Choose $N_0$ polynomially large enough to cover $6a+3$ in Lemma~\ref{net:pairs} for solutions using only this first summand. Form $N$ as before.

In the second summand again allow one optional summand per generator. On the one with identity $E_g$ require $NE_g=0$ and the action of a root of a monic polynomial of degree $d_g$ irreducible at each prime at most $N_0$, constructed as before. Partition $E_g$ into $h_g$ equivalent blocks, requiring all the partition and identification operators to commute with the root operator. Thus over a small prime field the dimension on this summand must be a multiple of $d_gh_g=g$. At larger primes this summand vanishes. Together with the first summand the prime-field dimension monoid is exactly $\mathcal S$. Even separate binary constructions of all coefficients have polynomial total size. The polynomial bound is independent of $A_0$ since there are at most $M$ generators and $d_g,h_g\le M$.

At a large prime realize each generator by the first summand and use Lemma~\ref{net:pairs}. At a small prime $p$ realize $g$ separately over $\mathbb F_{p^{d_g}}$ at width $h_g$ by making the corresponding root a scalar. Choosing $A_0$ once, the field size exceeds six times the directed order plus three for every $M$. Symmetrize and restrict scalars to obtain width $g$. The extensions may differ between generators, since all the resulting codes over $\mathbb F_p$ use the same graph and concatenate. This proves all positive attainments. The converses, alphabet products and limiting bounds are unchanged.
\end{proof}

\section{What is determined by a width profile?}

The classification gives different answers depending on which data the observer keeps. These distinctions can be stated directly as tests on a graph.

\paragraph{All sufficiently large widths, one characteristic at a time.}
At a fixed rational optimum $r>2$, divide the linear eventual divisor by the reduced denominator. If this number is invariant under extensions within each characteristic, Theorem~\ref{main:b} gives a complete existence test in terms of a uniform enumeration and a finite-exception condition. The test stipulates the existence of an enumerator. It does not supply a procedure deciding a description of an arbitrary numerical function.

\paragraph{A field and its extensions.}
Even equality of all eventual divisors within each characteristic does not force equality of first widths. Theorem~\ref{main:joint} allows an arbitrary computable delay over a prescribed finite range of extensions when $D(0)=0$. If a rational fit exists, reduction modulo primes supplies a uniform upper bound on these first widths for graphs with characteristic-dependent divisors. The distinction can already be detected by looking at the least successful width.

\paragraph{Every width on a finite list of rings.}
Here one must respect all matrix sizes transporting one coefficient ring into another. For directed instances these inclusions suffice without losing a single width. For undirected instances the proof gives eventual equality in general and exact equality under the large-residue-field hypothesis. The rings of Theorem~\ref{main:menu} show why the additive group alone cannot replace the representation sizes.

\paragraph{What remains outside these conclusions.}
The prime-alphabet coincidence at three is obtained on the realizing graphs. It does not identify linear and unrestricted coding on general instances. At nonintegral rates the anchor argument gives a sharp unrestricted limiting lower bound, but recovering exact nonlinear widths from equality would require controlling the actual alphabet structure inside the anchor constraints. Likewise the network construction uses a common scale to obtain all prime alphabets at once. Determining when scale one suffices for arbitrary monoids on bounded-interference undirected graphs is a finer question than determining the eventual divisor.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{10}

\bibitem{Alon}
Noga Alon, Avinatan Hasidim, Eyal Lubetzky, Uri Stav, and Amit Weinstein.
\newblock {Broadcasting with side information}.
\newblock \href{https://arxiv.org/abs/0806.3246}{arXiv:0806.3246}, 2008.

\bibitem{AM}
M.~F. Atiyah and I.~G. Macdonald.
\newblock {\em Introduction to Commutative Algebra}.
\newblock Addison-Wesley, 1969.

\bibitem{BY}
Ziv Bar-Yossef, Yitzhak Birk, T.~S. Jayram, and Tomer Kol.
\newblock Index coding with side information.
\newblock {\em IEEE Transactions on Information Theory}, 57:1479--1494, 2011.
\newblock
  \href{https://doi.org/10.1109/TIT.2010.2103753}{doi:10.1109/TIT.2010.2103753}.

\bibitem{Bauer}
Tomer Bauer, Guy Blachar, and Be'eri Greenfeld.
\newblock {Rank-stability of polynomial equations}.
\newblock \href{https://arxiv.org/abs/2401.04676}{arXiv:2401.04676}, 2024.

\bibitem{BKL}
Anna Blasiak, Robert Kleinberg, and Eyal Lubetzky.
\newblock {Index coding via linear programming}.
\newblock \href{https://arxiv.org/abs/1004.1379}{arXiv:1004.1379}, 2010.

\bibitem{Bukh}
Boris Bukh and Christopher Cox.
\newblock {On a fractional version of Haemers' bound}.
\newblock \href{https://arxiv.org/abs/1802.00476}{arXiv:1802.00476}, 2018.

\bibitem{CZone}
Joseph Connelly and Kenneth Zeger.
\newblock {Linear Network Coding over Rings, Part I: Scalar Codes and
  Commutative Alphabets}.
\newblock \href{https://arxiv.org/abs/1608.01738}{arXiv:1608.01738}, 2016.

\bibitem{CZtwo}
Joseph Connelly and Kenneth Zeger.
\newblock {Linear Network Coding over Rings, Part II: Vector Codes and
  Non-Commutative Alphabets}.
\newblock \href{https://arxiv.org/abs/1608.01737}{arXiv:1608.01737}, 2016.

\bibitem{RATCZ}
Joseph Connelly and Kenneth Zeger.
\newblock Capacity and achievable rate regions for linear network coding over
  ring alphabets, 2018.
\newblock \href{https://arxiv.org/abs/1706.01152}{arXiv:1706.01152}.

\bibitem{DRfirst}
Niladri Das and Brijesh~Kumar Rai.
\newblock {On Achievability of an $(r,l)$ Fractional Linear Network Code}.
\newblock \href{https://arxiv.org/abs/1607.01736}{arXiv:1607.01736}, 2016.

\bibitem{DRfrac}
Niladri Das and Brijesh~Kumar Rai.
\newblock {On Fractional Linear Network Coding Solution of Multiple-Unicast
  Networks}.
\newblock \href{https://arxiv.org/abs/1610.08004}{arXiv:1610.08004}, 2016.

\bibitem{DRdim}
Niladri Das and Brijesh~Kumar Rai.
\newblock {Linear Network Coding: Effects of Varying the Message Dimension on
  the Set of Characteristics}.
\newblock \href{https://arxiv.org/abs/1901.04820}{arXiv:1901.04820}, 2019.

\bibitem{CLKrecursive}
Walter Dean and Alberto Naibo.
\newblock Recursive functions.
\newblock The Stanford Encyclopedia of Philosophy,
  \href{https://plato.stanford.edu/entries/recursive-functions/}{online
  edition}, 2024.
\newblock See Theorem 2.3 on normal form.

\bibitem{DFZ}
Randall Dougherty, Eric Freiling, and Kenneth Zeger.
\newblock Linear network codes and systems of polynomial equations.
\newblock {\em IEEE Transactions on Information Theory}, 54:2303--2316, 2008.
\newblock
  \href{https://doi.org/10.1109/TIT.2008.920209}{doi:10.1109/TIT.2008.920209}.

\bibitem{DFZrank}
Randall Dougherty, Eric Freiling, and Kenneth Zeger.
\newblock {Characteristic-Dependent Linear Rank Inequalities with Applications
  to Network Coding}.
\newblock \href{https://arxiv.org/abs/1401.2507}{arXiv:1401.2507}, 2014.

\bibitem{Effros}
Michelle Effros, Salim El~Rouayheb, and Michael Langberg.
\newblock {An Equivalence between Network Coding and Index Coding}.
\newblock \href{https://arxiv.org/abs/1211.6660}{arXiv:1211.6660}, 2012.

\bibitem{ERS}
Salim~Y. El~Rouayheb, Alex Sprintson, and Costas~N. Georghiades.
\newblock {On the Index Coding Problem and its Relation to Network Coding and
  Matroid Theory}.
\newblock \href{https://arxiv.org/abs/0810.0068}{arXiv:0810.0068}, 2008.

\bibitem{GanzF}
David Ganz.
\newblock {Finite attainment and prime spectra in index coding}.
\newblock \href{https://hexagonmath.org/2612.03101v1}{Hexagon 2612.03101v1},
  2026.

\bibitem{GanzM}
David Ganz.
\newblock {Multilinear characteristic sets of matroids}.
\newblock \href{https://hexagonmath.org/2612.03102v1}{Hexagon 2612.03102v1},
  2026.

\bibitem{GanzG}
David Ganz.
\newblock {One extra symbol in linear index coding}.
\newblock \href{https://hexagonmath.org/2612.03015v1}{Hexagon 2612.03015v1},
  2026.

\bibitem{Jafar}
Syed~A. Jafar.
\newblock {Topological Interference Management through Index Coding}.
\newblock \href{https://arxiv.org/abs/1301.3106}{arXiv:1301.3106}, 2013.

\bibitem{KL}
Prasad Krishnan and V.~Lalitha.
\newblock {A class of index coding problems with rate 1/3}.
\newblock \href{https://arxiv.org/abs/1601.06689}{arXiv:1601.06689}, 2016.

\bibitem{KPY}
Lukas K{\"u}hne, Rudi Pendavingh, and Geva Yashfe.
\newblock {Von Staudt Constructions for Skew-Linear and Multilinear Matroids}.
\newblock \href{https://arxiv.org/abs/2012.07361}{arXiv:2012.07361}, 2020.

\bibitem{KYa}
Lukas K{\"u}hne and Geva Yashfe.
\newblock {Representability of Matroids by c-Arrangements is Undecidable}.
\newblock \href{https://arxiv.org/abs/1912.06123}{arXiv:1912.06123}, 2019.

\bibitem{KY}
Lukas K{\"u}hne and Geva Yashfe.
\newblock {On entropic and almost multilinear representability of matroids}.
\newblock \href{https://arxiv.org/abs/2206.03465}{arXiv:2206.03465}, 2022.

\bibitem{Li}
Cheuk~Ting Li.
\newblock {Undecidability of Network Coding, Conditional Information
  Inequalities, and Conditional Independence Implication}.
\newblock \href{https://arxiv.org/abs/2205.11461}{arXiv:2205.11461}, 2022.

\bibitem{CLKfinite}
Rudolf Lidl and Harald Niederreiter.
\newblock {\em Finite Fields}, volume~20 of {\em Encyclopedia of Mathematics
  and its Applications}.
\newblock Cambridge University Press, second edition, 1997.

\bibitem{LS}
Eyal Lubetzky and Uri Stav.
\newblock {Non-linear index coding outperforming the linear optimum}.
\newblock \href{https://arxiv.org/abs/0806.1919}{arXiv:0806.1919}, 2008.

\bibitem{MCJ}
Hamed Maleki, Viveck~R. Cadambe, and Syed~A. Jafar.
\newblock {Index Coding - An Interference Alignment Perspective}.
\newblock \href{https://arxiv.org/abs/1205.1483}{arXiv:1205.1483}, 2012.

\bibitem{NunN}
Joshua Nunley.
\newblock {Feasible block lengths in three-pair undirected networks}.
\newblock \href{https://hexagonmath.org/2612.05512v1}{Hexagon 2612.05512v1},
  2026.

\bibitem{NunP}
Joshua Nunley.
\newblock {Prime spectra of nonlinear index codes at rate three}.
\newblock \href{https://hexagonmath.org/2612.05482v2}{Hexagon 2612.05482v2},
  2026.

\bibitem{NunT}
Joshua Nunley.
\newblock {The threshold of two for index coding and fractional Haemers
  bounds}.
\newblock \href{https://hexagonmath.org/2612.05480v2}{Hexagon 2612.05480v2},
  2026.

\bibitem{Ong}
Lawrence Ong.
\newblock {Optimal Finite-Length and Asymptotic Index Codes for Five or Fewer
  Receivers}.
\newblock \href{https://arxiv.org/abs/1606.05982}{arXiv:1606.05982}, 2016.

\bibitem{Ros}
J.~C. Rosales and P.~A. Garc{\'i}a-S{\'a}nchez.
\newblock {\em Numerical Semigroups}.
\newblock Springer, 2009.

\bibitem{Serre}
Jean-Pierre Serre.
\newblock {\em Local Fields}.
\newblock Springer, 1979.

\bibitem{Soare}
Robert~I. Soare.
\newblock {\em Recursively Enumerable Sets and Degrees}.
\newblock Springer, 1987.

\bibitem{RATStacks}
{The Stacks Project Authors}.
\newblock The {Stacks Project}.
\newblock \href{https://stacks.math.columbia.edu/tag/00IP}{Tag 00IP} and
  \href{https://stacks.math.columbia.edu/tag/00NX}{Tag 00NX}.

\bibitem{CODcomm}
Robert~C. Thompson.
\newblock Commutators in the special and general linear groups.
\newblock {\em Transactions of the American Mathematical Society}, 101:16--33,
  1961.
\newblock
  \href{https://doi.org/10.1090/S0002-9947-1961-0130917-7}{doi:10.1090/S0002-9947-1961-0130917-7}.

\bibitem{CODthesis}
Robert~Charles Thompson.
\newblock {\em Commutators in the Special and General Linear Groups}.
\newblock PhD thesis, California Institute of Technology, 1960.
\newblock \href{https://doi.org/10.7907/3BQM-3542}{doi:10.7907/3BQM-3542}.

\bibitem{Yash}
Geva Yashfe.
\newblock {On the recognition problem for limits of entropy functions}.
\newblock \href{https://arxiv.org/abs/2509.06302}{arXiv:2509.06302}, 2025.

\end{thebibliography}
\end{document}